\documentclass[12pt]{amsart}
\usepackage{amsmath, amsfonts, amssymb, amsthm,hyperref,mathtools,array}
\hypersetup{hypertexnames=false,urlcolor=black,
	colorlinks=true,
	linkcolor=blue,
	anchorcolor=blue,
	citecolor=blue}
\usepackage{bm}
\allowdisplaybreaks[4]
\def\r{\right}
\def\({\bg(}
\def\){\bg)}

\def\m{\mathfrak m}
\def\Z{\mathbb Z}

\def\Q{\mathbb Q}

\def\p{\mathfrak p}

\def\u{{\bm u}}

\def\pmod #1{\ ({\rm{mod}}\ #1)}

\def\qbinom #1#2#3{{\genfrac{[}{]}{0pt}{}{#1}{#2}}_{#3}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}

\newtheorem{proposition}{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\makeatletter
\@namedef{subjclassname@2020}{%
	\textup{2020} Mathematics Subject Classification}
\makeatother
\vspace{4mm}

\allowdisplaybreaks

\begin{document}
	\medskip
	
	\title[Multilevel Creative Microscoping for Dwork-Type Supercongruences]
	{Multilevel Creative Microscoping for Dwork-Type Supercongruences}
	\author[ H.-X. Ni]{ He-Xia Ni}
	\author[C. Wang]{Chen Wang}
	\author[ H.-L. Wu]{ Hai-Liang Wu*}

	\address{(He-Xia Ni) Department of applied mathematics, Nanjing Audit University, Nanjing 211815, People's Republic of China}
	\email{\tt nihexia@yeah.net}
	
	\address{(Chen Wang) Department of Applied Mathematics, Nanjing Forestry University, Nanjing 210037, People's Republic of China}
	\email{cwang@smail.nju.edu.cn}	
	
	\address {(Hai-Liang Wu) School of Science, Nanjing University of Posts and Telecommunications, Nanjing 210023, People's Republic of China}
	\email{\tt whl.math@smail.nju.edu.cn}

	\keywords{ $q$-supercongruence; Dwork-type congruence; creative microscoping; cyclotomic polynomial; $p$-adic Gamma function; basic hypergeometric series.
		\newline \indent This work is supported by the National Natural Science Foundation of China (grants 12201301, 12371004, 12671009).
		\newline \indent *Corresponding author}
	
	\begin{abstract}
	
In this paper, we establish several Dwork-type $q$-supercongruences related to
Swisher's conjectures.
For the families associated with (A.3) and (D.3), we prove
congruences modulo
\[
[n^r]_q\prod_{j=1}^{r}\Phi_{n^j}(q)^4
\]
for every integer $r\ge1$, where $n>1$ satisfies
$n\equiv1\pmod4$ and $n\equiv1\pmod3$, respectively.
We combine creative microscoping with local expansions at
roots of unity to establish congruences at each level and
compare the corresponding recurrence coefficients.
By assembling these local results, we obtain the stated
congruences across all levels.

Using $p$-adic gamma function expansions, we then deduce
the $p\equiv1\pmod4$ case of Swisher's conjecture (A.3)
modulo $p^{5r}$.
For primes $p\equiv1\pmod3$, we also establish the recurrence
predicted by (D.3) modulo $p^{5r}$, providing a weaker form
of the conjectured congruence modulo $p^{6r}$.
Finally, we obtain additional Dwork-type $q$-supercongruences
related to Swisher's conjectures (B.3) and (H.3).

	\end{abstract}
	\maketitle
	
	\section{Introduction}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}

\subsection{Background and motivation}
In 1914, Ramanujan presented 17 infinite-series formulas for $1/\pi$, two examples being 
\begin{equation}\label{Ramanujan-01}
	\sum_{k=0}^{\infty}
	(-1)^k(4k+1)
	\frac{\left(\frac12\right)_k^5}{(1)_k^5}
	=
	\frac{2}{\Gamma\left(\frac34\right)^4},
	\tag{1.1}
\end{equation}
and
\begin{equation}\label{Ramanujan-02}
	\sum_{k=0}^{\infty}
	(6k+1)
	\frac{\left(\frac13\right)_k^6}{(1)_k^6}
	=
	1.01226\ldots .
	\tag{1.2}
\end{equation}

Here, $\Gamma(x)$ denotes the classical gamma function, while
$
(a)_n=a(a+1)\cdots (a+n-1)
$ for $n\geq 1$ and $(a)_0=1$ 
is the \textit{shifted factorial}, also known as the \textit{Pochhammer symbol}. In 1997,
Van Hamme~\cite{VanHamme1997} introduced several $p$-adic counterparts of
Ramanujan-type series for primes $p$. In particular, he proposed the
following two supercongruences corresponding to \eqref{Ramanujan-01} and
\eqref{Ramanujan-02}, respectively:
\begin{equation} \label{vanhamme-A2}
	\sum_{k=0}^{(p-1)/2}
	(-1)^k(4k+1)
	\frac{\left(\frac12\right)_k^5}{(1)_k^5}
	\equiv
	\begin{cases}
		\displaystyle
		-\frac{p}{\Gamma_p\left(\frac34\right)^4}
		\pmod{p^3},
		& p\equiv 1 \pmod 4, \\[8pt]
		0 \pmod{p^3},
		& p\equiv 3 \pmod 4,
	\end{cases}
\end{equation}
and
\begin{equation}\label{vanhamme-D2}
	\sum_{k=0}^{(p-1)/3}
	(6k+1)
	\frac{\left(\frac13\right)_k^6}{(1)_k^6}
	\equiv
	-p\,\Gamma_p\left(\frac13\right)^9
	\pmod{p^4},
	\qquad
	p\equiv 1 \pmod 6.
\end{equation}
The two identities discussed above are denoted by (A.2) and (D.2), respectively. Throughout this paper, $p$ represents an odd prime, and
$\Gamma_p(x)$ stands for Morita's $p$-adic gamma function.

McCarthy and Osburn~\cite{McCarthyOsburn2008} proved \eqref{vanhamme-A2}.
For $p>5$ with $p\equiv1\pmod4$, Swisher~\cite[Theorem~1.5]{Swisher2015}
strengthened the modulus to $p^5$. For $p>3$ with $p\equiv3\pmod4$,
Liu~\cite[Theorem~1.3]{Liu2019} obtained a refinement modulo $p^4$.
Long and Ramakrishna~\cite[Theorem~2]{LongRamakrishna2016}
proved a stronger version of \eqref{vanhamme-D2} covering both
$p\equiv1\pmod6$ and $p\equiv5\pmod6$.

Building on Long's method~\cite{Long2011}, Swisher~\cite{Swisher2015}
gave new proofs of several of Van Hamme's supercongruences and proposed
Dwork-type extensions. We recall the following cases of her
conjectures (A.3) and (D.3).
\begin{align}	\label{swisher-A3}
	&\sum_{k=0}^{(p^r-1)/2}
	(-1)^k(4k+1)
	\frac{\left(\frac12\right)_k^5}{(1)_k^5}
	\nonumber\\
	&\quad\equiv
	\begin{cases}
		\displaystyle
		-p\Gamma_p\!\left(\frac14\right)^4
		\sum_{k=0}^{(p^{r-1}-1)/2}
		(-1)^k(4k+1)
		\frac{\left(\frac12\right)_k^5}{(1)_k^5}
		\pmod{p^{5r}},
		& p\equiv1\pmod4,\\[3mm]
		\displaystyle
		p^4
		\sum_{k=0}^{(p^{r-2}-1)/2}
		(-1)^k(4k+1)
		\frac{\left(\frac12\right)_k^5}{(1)_k^5}
		\pmod{p^{5r-2}},
		& p\equiv3\pmod4,\quad r\ge2.
	\end{cases}
\end{align}

and  
\begin{align}	\label{swisher-D3}
	&\sum_{k=0}^{(p^r-1)/3}
	(6k+1)
	\frac{\left(\frac13\right)_k^6}{(1)_k^6}
	\nonumber\\
	&\quad\equiv
	-p\Gamma_p\!\left(\frac13\right)^9
	\sum_{k=0}^{(p^{r-1}-1)/3}
	(6k+1)
	\frac{\left(\frac13\right)_k^6}{(1)_k^6}
	\pmod{p^{6r}},
	\qquad p\equiv1\pmod3.
\end{align}

In recent years, considerable attention has been devoted to
$q$-analogues of supercongruences. By applying the creative microscoping
method of Guo and Zudilin~\cite{GuoZudilin2019}, Wang and
Yue~\cite{WangYue2020} and Guo~\cite{Guo2020A2} obtained $q$-analogues
of \eqref{vanhamme-A2} for $p\equiv3\pmod4$ and $p\equiv1\pmod4$,
respectively. Combining creative microscoping with the Chinese
remainder theorem, Wei~\cite[Theorem~1.1]{Wei2023} obtained a stronger
$q$-analogue modulo $[n]\Phi_n(q)^4$ for odd positive integers $n$.

Let $n>1$ be an integer and let $d, r\geq 1$.
Put 
\begin{align}\label{S_r-d-01}
\mathcal{S}_{r,d}(q)=\sum_{k=0}^{(n^r-1)/d}
(-1)^k[4k+1]
\frac{(q;q^2)_k^4(q^2;q^4)_k}
{(q^2;q^2)_k^4(q^4;q^4)_k}
q^k,
\end{align}
and 
\begin{align}\label{T_r-d-01}
\mathcal{T}_{r,d}(q)=\sum_{k=0}^{(n^r-1)/d}
	[6k+1]\,
	\frac{(q;q^3)_k^6}{(q^3;q^3)_k^6}q^{3k},
\end{align}

Recently, Li and Wang~\cite[Theorems~1.1 and~1.4]{LiWang} obtained weaker $q$-analogues of the $p\equiv1\pmod4$ case of (A.3) and the $p\equiv1\pmod3$ case of (D.3), namely: 
\begin{align}\label{Li-Wang-01}
\mathcal{S}_{r,d}(q)	&\equiv
[n]\,	\frac{
	(q^2;q^4)_{(n^r-1)/4}^{\,2}
	(q^{4n};q^{4n})_{(n^{r-1}-1)/4}^{\,2}
}{
	(q^4;q^4)_{(n^r-1)/4}^{\,2}
	(q^{2n};q^{4n})_{(n^{r-1}-1)/4}^{\,2}
}
\nonumber\\
&\quad\times
\left\{
1+[n^r]^2
\left(
\sum_{i=1}^{(n^r-1)/2}
\frac{(-1)^{i+1}q^{2i-n^r}}{[2i]^2}
-
\sum_{i=1}^{(n^{r-1}-1)/2}
\frac{(-1)^{i+1}q^{2ni-n^r}}{[2ni]^2}
\right)
\right\}\nonumber\\
&\quad\times \mathcal{S}_{r-1,d}(q^n)\pmod{[n^r]\Phi_{n^r}(q)^4}, \qquad\text{if $n\equiv 1\pmod{4}$  and $d=1,2$},
\end{align}
and 
\begin{align}\label{Li-Wang-02}
\mathcal{T}_{r,d}(q)	&\equiv [n]\frac{(q^2;q^3)_{(n^r-1)/3}^3
	(q^{3n};q^{3n})_{(n^{r-1}-1)/3}^3}
{(q^3;q^3)_{(n^r-1)/3}^3
	(q^{2n};q^{3n})_{(n^{r-1}-1)/3}^3}
\nonumber\\
&\quad\times
\left\{
1+[n^r]^2(2-q^{n^r})
\left(
\sum_{j=1}^{(n^r-1)/3}
\left(
\frac{q^{3j-1}}{[3j-1]^2}
-\frac{q^{3j}}{[3j]^2}
\right)
\right.\right.
\nonumber\\
&\hspace{6.5cm}\left.\left.
-\sum_{j=1}^{(n^{r-1}-1)/3}
\left(
\frac{q^{3nj-n}}{[3nj-n]^2}
-\frac{q^{3nj}}{[3nj]^2}
\right)
\right)
\right\}\nonumber\\
&\quad\times \mathcal{T}_{r-1,d}(q^n) \pmod{[n^r]\Phi_{n^r}(q)^4}, \qquad\text{if $n\equiv 1\pmod{3}$  and $d=1,3$}.
\end{align}
Furthermore, Li and Wang~\cite[Conjectures~5.2 and~5.4]{LiWang} conjectured that \eqref{Li-Wang-01} and \eqref{Li-Wang-02} also hold modulo
$
[n^r]\prod_{j=1}^r \Phi_{n^j}(q)^4.
$
For related work on $q$-supercongruences, see \cite{GuoZudilin2021,HuWang2025,NiWang2022,Wei2023}.

\subsection{ Notation and standard identities. }	
	
Throughout the paper, we use the standard notation
$$
(a;q)_0=1,
(a;q)_m=\prod_{i=0}^{m-1}(1-aq^i)\quad (m\ge1),
$$
for the $q$-shifted factorial, and abbreviate
$
(a_1,\ldots,a_s;q)_m=\prod_{i=1}^s(a_i;q)_m.
$
The $q$-binomial coefficient is defined by
\begin{align*}
	\qbinom{a}{m}q = \begin{cases} \dfrac{(q^{a-m+1};q)_m}{(q;q)_m} & m\ge 1,\\[6pt] 1 & m=0, \\[6pt] 0 & m<0,\end{cases}
\end{align*}
We write $\Phi_m(q)$ for the $m$-th cyclotomic polynomial,
$
\Phi_m(q)=\prod_{\zeta\in\mu_m^{\mathrm{prim}}}(q-\zeta),
$
where $\mu_m^{\mathrm{prim}}$ is the set of primitive $m$-th roots of unity, and use
$
[n]=[n]_q=\frac{1-q^n}{1-q}
$
for the usual $q$-integer.	
	
The first main result of this paper is to establish a $q$-analogue of Swisher's conjecture (A.3). This $q$-congruence was originally conjectured by Li and Wang \cite[Conjecture~5.2]{LiWang}.

\begin{theorem}\label{thm:intro-quartic-q}
	Let $n>1$, $n\equiv1\pmod4$, $r\ge1$, and $d\in\{1,2\}$.  Then
	\begin{equation}\label{eq:intro-quartic-q-01}
		\mathcal{S}_{r,d}(q)\equiv \alpha_{r,d}(q)\mathcal{S}_{r-1,d}(q^n)
		\pmod{[n^r]\prod_{j=1}^r\Phi_{n^j}(q)^4},
	\end{equation}
	where 
\begin{align*}
	\alpha_{r,d}(q)&=[n]\,	\frac{
		(q^2;q^4)_{(n^r-1)/4}^{\,2}
		(q^{4n};q^{4n})_{(n^{r-1}-1)/4}^{\,2}
	}{
		(q^4;q^4)_{(n^r-1)/4}^{\,2}
		(q^{2n};q^{4n})_{(n^{r-1}-1)/4}^{\,2}
	}
	\nonumber\\
	&\quad\times
	\left\{
	1+[n^r]^2
	\left(
	\sum_{i=1}^{(n^r-1)/2}
	\frac{(-1)^{i+1}q^{2i-n^r}}{[2i]^2}
	-
	\sum_{i=1}^{(n^{r-1}-1)/2}
	\frac{(-1)^{i+1}q^{2ni-n^r}}{[2ni]^2}
	\right)
	\right\}.
	\end{align*}	
\end{theorem}

The $p$-adic specialization of \eqref{eq:intro-quartic-q-01} proves the main classical result of the paper.

\begin{theorem}[Swisher (A.3), $p\equiv1\pmod4$]\label{thm:intro-A3-01}
	Let $p\ge5$ be a prime with $p\equiv1\pmod4$ and let $r\ge1$.  Then the $p\equiv1\pmod4$ case of \eqref{swisher-A3} holds.  The same recurrence modulo $p^{5r}$ holds for the companion truncation with upper limit $p^r-1$.
\end{theorem}

Moreover, we establish a $q$-analogue of Swisher's conjecture (D.3) for $p\equiv 1\pmod{3}$, which was originally conjectured by Li and Wang \cite[Conjecture~5.4]{LiWang}.

\begin{theorem}\label{thm:intro-cubic-q}
	Let $n>1$, $n\equiv1\pmod3$, $r\ge1$, and $d\in\{1,3\}$.  Then
	\begin{equation}\label{eq:intro-cubic-q}
	\mathcal{T}_{r,d}(q)\equiv \beta_{r,d}(q)\mathcal{T}_{r-1,d}(q^n)
		\pmod{[n^r]\prod_{j=1}^r\Phi_{n^j}(q)^4},
	\end{equation}

where 
\begin{align*}
\beta_{r,d}(q)&=[n]\frac{(q^2;q^3)_{(n^r-1)/3}^3
	(q^{3n};q^{3n})_{(n^{r-1}-1)/3}^3}
{(q^3;q^3)_{(n^r-1)/3}^3
	(q^{2n};q^{3n})_{(n^{r-1}-1)/3}^3}
\nonumber\\
&\quad\times
\left\{
1+[n^r]^2(2-q^{n^r})
\left(
\sum_{j=1}^{(n^r-1)/3}
\left(
\frac{q^{3j-1}}{[3j-1]^2}
-\frac{q^{3j}}{[3j]^2}
\right)
\right.\right.
\nonumber\\
&\hspace{6.5cm}\left.\left.
-\sum_{j=1}^{(n^{r-1}-1)/3}
\left(
\frac{q^{3nj-n}}{[3nj-n]^2}
-\frac{q^{3nj}}{[3nj]^2}
\right)
\right)
\right\}.
\end{align*}
\end{theorem}

When $n=p$ and $q\to1$, the modulus in \eqref{eq:intro-cubic-q} becomes $p^{5r}$. By means of calculations involving the $p$-adic Gamma function, we obtain the following congruence.
\begin{theorem}\label{thm:intro-D5}
	Let $p\equiv1\pmod3$ be a prime and $r\ge1$.  For $d\in\{1,3\}$,  we have
	\begin{align}\label{eq:intro-D5}
		&\sum_{k=0}^{(p^r-1)/d}
		(6k+1)
		\frac{\left(\frac13\right)_k^6}{(1)_k^6}
		\nonumber\\
		&\quad\equiv
		-p\Gamma_p\!\left(\frac13\right)^9
		\sum_{k=0}^{(p^{r-1}-1)/d}
		(6k+1)
		\frac{\left(\frac13\right)_k^6}{(1)_k^6}
		\pmod{p^{5r}}.
	\end{align}
\end{theorem}

The recursive cases of Swisher's conjecture~\cite[(B.3)]{Swisher2015}
can be stated as follows:
\begin{align}\label{Swisher-B3}
	&\sum_{k=0}^{(p^r-1)/2}
	(-1)^k(4k+1)\frac{\left(\frac12\right)_k^3}{k!^3}
	\notag\\
	&\quad\equiv
	\begin{cases}
		\displaystyle
		p\left(\frac{-1}{p}\right)
		\sum_{k=0}^{(p^{r-1}-1)/2}
		(-1)^k(4k+1)\frac{\left(\frac12\right)_k^3}{k!^3}
		\pmod{p^{3r}},
		& \text{if } p\equiv1\pmod4,
		\\[12pt]
		\displaystyle
		p^2\sum_{k=0}^{(p^{r-2}-1)/2}
		(-1)^k(4k+1)\frac{\left(\frac12\right)_k^3}{k!^3}
		\pmod{p^{3r-2}},
		& \text{if } p\equiv3\pmod4,\ r\geq2.
	\end{cases}
\end{align}
Guo and Zudilin \cite[Theorem~3.3]{GuoZudilin2021} obtained a $q$-analogue of
\eqref{Swisher-B3}. Below, we present a new $q$-analogue of
\eqref{Swisher-B3}, conjectured for $r>1$ by Guo and Zudilin
\cite[Conjecture 4.2]{GuoZudilin2021}.
\begin{theorem}\label{thm:intro-B3-q-congruence}
	Let $n>1$ be an odd integer and let $r\geq 1$, and let
	$d\in\{1,2\}$. Then modulo
	$
	[n^r]\prod_{j=1}^{r}\Phi_{n^j}(q)^2,
	$
	we have
	\begin{align}\label{eq:intro-B3-q-congruence}
			&\sum_{k=0}^{(n^r-1)/d}
			(-1)^k[4k+1]
			\frac{(q^2;q^4)_k^3}{(q^4;q^4)_k^3}\,q^k
			\notag\\
			&\quad\equiv
			\frac{
				[n]_{q^2}
				(-q^3;q^4)_{(n^r-1)/2}
				(-q^{5n};q^{4n})_{(n^{r-1}-1)/2}
			}{
				(-q^5;q^4)_{(n^r-1)/2}
				(-q^{3n};q^{4n})_{(n^{r-1}-1)/2}
			}
			(-q)^{(1-n)/2}
			\notag\\
			&\quad\quad\times
			\sum_{k=0}^{(n^{r-1}-1)/d}
			(-1)^k[4k+1]_{q^n}
			\frac{(q^{2n};q^{4n})_k^3}{(q^{4n};q^{4n})_k^3}\,q^{nk}.
	\end{align}
\end{theorem}

For $r=1$, the reduction of \eqref{eq:intro-B3-q-congruence} modulo
$\Phi_n(q)^3$ follows from Guo and Zudilin~\cite[Theorem~2.1]{GuoZudilin2020}
by taking $\ell=0$ and replacing $q$ by $-q$.
The following partial $q$-analogue of Swisher's (H.3) supercongruence
\cite[(H.3)]{Swisher2015} was proposed for $r>1$ by Guo and
Zudilin~\cite[Conjecture~4.3]{GuoZudilin2021}.

\begin{theorem}\label{thm:intro-H3-q-congruence}
	Suppose that $n>1$ is an integer satisfying
	$n\equiv1\pmod{4}$. For every positive integer $r$ and
	each $d\in\{1,2\}$, we have, modulo $\prod_{j=1}^{r}\Phi_{n^j}(q)^2$,
	
	\begin{align}\label{eq:intro-H3-q-congruence}
		&\sum_{k=0}^{(n^r-1)/d}
		\frac{
			(1+q^{4k+1})(q^2;q^4)_k^3
		}{
			(1+q)(q^4;q^4)_k^3
		}\,q^k
		\notag\\
		&\quad\equiv
		\frac{
			[n]_{q^2}
			(q^3;q^4)_{(n^r-1)/2}
			(q^{5n};q^{4n})_{(n^{r-1}-1)/2}
		}{
			(q^5;q^4)_{(n^r-1)/2}
			(q^{3n};q^{4n})_{(n^{r-1}-1)/2}
		}
		q^{(1-n)/2}
		\notag\\
		&\quad\quad\times
		\sum_{k=0}^{(n^{r-1}-1)/d}
		\frac{
			(1+q^{(4k+1)n})(q^{2n};q^{4n})_k^3
		}{
			(1+q^n)(q^{4n};q^{4n})_k^3
		}\,q^{nk}.
	\end{align}

\end{theorem}

The paper is organized as follows.  Section 2 collects rational-function congruences, local root parameters, uniform analytic estimates, and the $p$-adic Gamma tools.  Sections 3 to 5 prove Theorem \ref{thm:intro-quartic-q}.  Sections 6 to 8 prove Theorem \ref{thm:intro-cubic-q}.  The $p$-adic specialization of the quartic coefficient is carried out in section 9, giving Theorem \ref{thm:intro-A3-01}.  Section 10 proves the parallel cubic coefficient formula and Theorem \ref{thm:intro-D5}, then records the exact remaining step toward \eqref{swisher-D3}.  Two appendices spell out the terminating summation matchings and the high-order $p$-adic estimates.

\section{ Analytic preliminaries}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}
\subsection{Local parameters at primitive roots}	
	
Let $E\ge2$, let $\zeta$ be a primitive $E$-th root of unity, and put
\begin{equation}\label{eq:local-q}
	q(t)=\zeta\exp(t/E).
\end{equation}
Then
\begin{equation}\label{eq:local-equivalence}
	q(t)^E=e^t,\qquad q(t)-\zeta=\frac{\zeta}{E}t+O(t^2).
\end{equation}
Since
$
\frac{\zeta}{E}\neq 0,
$
the first nonzero term in the expansion of $q(t)-\zeta$ is linear in $t$.
Equivalently, $t$ and $q-\zeta$ differ only by a nonzero constant factor to
first order.

More precisely, by the local inverse function theorem, the relation can be
inverted near $t=0$ to give
\begin{equation*}
	t=\frac{E}{\zeta}(q-\zeta)
	+
	O\bigl((q-\zeta)^2\bigr).
\end{equation*}
Consequently,
$$
t=O\bigl(q-\zeta\bigr),
\qquad
q-\zeta=O(t),
$$
ie. 
\begin{align}\label{q-t-equiv-01}
q-\zeta\asymp t.
\end{align}
Thus $t$ and $q-\zeta$ are equivalent first-order local parameters.

\begin{lemma}\label{lem:local-to-cyclo}
	Let $H(q)\in\Q(q)$ be regular at every primitive $E$-th root of unity.  Suppose that for every such root $\zeta$,
	\[
	H(q(t))=O(t^m)
	\]
	with $q(t)$ as in \eqref{eq:local-q}.  Then
	\[
	H(q)\equiv0\pmod{\Phi_E(q)^m}.
	\]
\end{lemma}

\begin{proof}
	
Since $q-\zeta\asymp t$, the function $H$ has a zero of multiplicity at least $m$ at every primitive $E$-th root of unity. On the other hand, since
$$
\Phi_E(q)=\prod_{\zeta\in\mu_E^{\mathrm{prim}}}(q-\zeta),
$$
and the reduced denominator of $H$ does not vanish at any of these roots, the product of the $m$-th powers of the corresponding linear factors is precisely
$
\Phi_E(q)^m.
$

\end{proof}

\subsection{Derivation of the Cauchy derivative estimate}

We will differentiate remainders with respect to a  parameter.  The following elementary analytic facts keep this step rigorous.

\begin{lemma}[Cauchy derivative estimate]\label{lem:Cauchy}
	If $h$ is analytic on a neighborhood of the closed disk $|z-1|\le\rho$, then
	$$
	|h^{(k)}(1)|\le \frac{k!}{\rho^k}\max_{|z-1|=\rho}|h(z)|.
	$$
	Consequently, if $R(a,t)=O(t^m)$ uniformly for $a$ in a fixed neighborhood of $1$, then each fixed $a$-derivative of $R$ is also $O(t^m)$ on every smaller fixed neighborhood.
\end{lemma}

\begin{proof}
	Cauchy's formula gives
	$$
	h^{(k)}(1)=\frac{k!}{2\pi i}\int_{|z-1|=\rho}\frac{h(z)}{(z-1)^{k+1}}\,\mathrm{d}z.
	$$
Taking absolute values on both sides, we obtain
\begin{align*}
	|h^{(k)}(1)|
	&=
	\left|
	\frac{k!}{2\pi i}
	\int_{|z-1|=\rho}
	\frac{h(z)}{(z-1)^{k+1}}\,dz
	\right|  \\
	&=
	\frac{k!}{2\pi}
	\left|
	\int_{|z-1|=\rho}
	\frac{h(z)}{(z-1)^{k+1}}\,dz
	\right|,
\end{align*}
since $|i|=1$ and hence
$$
\left|\frac{1}{2\pi i}\right|=\frac{1}{2\pi}.
$$

We now apply the standard $ML$ estimate for complex line integrals,
$$
\left|
\int_{\gamma} f(z)\,dz
\right|
\leq
\int_{\gamma}|f(z)|\,|dz|.
$$
It follows that
\begin{align*}
	|h^{(k)}(1)|
	&\leq
	\frac{k!}{2\pi}
	\int_{|z-1|=\rho}
	\frac{|h(z)|}{|z-1|^{k+1}}\,|dz|.
\end{align*}
On the circle $|z-1|=\rho$, we have
$$
|z-1|^{k+1}=\rho^{k+1}.
$$
Therefore,
\begin{equation}\label{cauchy-estimate-step}
	|h^{(k)}(1)|
	\leq
	\frac{k!}{2\pi \rho^{k+1}}
	\int_{|z-1|=\rho}|h(z)|\,|dz|.
\end{equation}

Let
$$
M:=\max_{|z-1|=\rho}|h(z)|.
$$
Since $h$ is continuous on the compact circle $|z-1|=\rho$, this maximum
exists. Moreover,
$$
|h(z)|\leq M
\qquad
\text{for all } |z-1|=\rho.
$$
Hence,
\begin{align*}
	\int_{|z-1|=\rho}|h(z)|\,|dz|
	&\leq
	M\int_{|z-1|=\rho}|dz|.
\end{align*}
The integral
$$
\int_{|z-1|=\rho}|dz|
$$
is simply the length of the circle of radius $\rho$, namely
$$
2\pi\rho.
$$
Substituting this into \eqref{cauchy-estimate-step}, we obtain
\begin{align*}
	|h^{(k)}(1)|
	&\leq
	\frac{k!}{2\pi\rho^{k+1}}
	\,M(2\pi\rho) \\
	&=
	\frac{k!}{\rho^k}M.
\end{align*}
Therefore,
\begin{equation}\label{cauchy-derivative-estimate}
		|h^{(k)}(1)|
		\leq
		\frac{k!}{\rho^k}
		\max_{|z-1|=\rho}|h(z)|.
\end{equation}
	 The uniform remainder statement follows by applying the estimate to $a\mapsto R(a,t)$.
\end{proof}

\begin{lemma}[Uniform cubic Taylor expansion]
	\label{lem:uniform-Taylor}
	Let $\delta>0$ and $x_0>0$, and set
	\[
	D=\bigl\{(a,x):|a-1|\le\delta,\ |x|\le x_0\bigr\}.
	\]
	Suppose that $g(a,x)$ is jointly analytic on an open neighborhood of $D$,
	and that $\partial_a^u\partial_x^4g$ is bounded on $D$ for $u=0,1,2$.
	Define
	\[
	M_u=\sup_{(a,t)\in D}
	\bigl|\partial_a^u\partial_x^4g(a,t)\bigr|<\infty,
	\qquad u=0,1,2,
	\]
	where $\partial_a^0$ denotes the identity operator, so that no
	differentiation with respect to $a$ is performed when $u=0$.
	
	Then, for every $(a,x)\in D$,
	\begin{equation}
		\label{eq:expansion}
		g(a,x)=g(a,0)+\partial_xg(a,0)x
		+\frac{\partial_x^2g(a,0)}{2}x^2
		+\frac{\partial_x^3g(a,0)}{6}x^3+R(a,x),
	\end{equation}
	and the remainder satisfies
	\begin{equation}
		\label{eq:bound}
		\bigl|\partial_a^uR(a,x)\bigr|
		\le \frac{M_u}{24}|x|^4,
		\qquad u=0,1,2.
	\end{equation}
	In particular, as $x\to0$,
	\[
	R(a,x)=O(x^4),\qquad
	\partial_aR(a,x)=O(x^4),\qquad
	\partial_a^2R(a,x)=O(x^4),
	\]
	uniformly for $|a-1|\le\delta$. That is, the constants in these
	big-$O$ estimates can be chosen independently of both $a$ and $x$.
\end{lemma}

\begin{proof}

Firstly, we temporarily regard $a$ as a constant. Applying Taylor's formula with an
	integral remainder to the one-variable function $x\mapsto g(a,x)$ at
	$x=0$ gives
	\[
	g(a,x)=\sum_{k=0}^3
	\frac{\partial_x^kg(a,0)}{k!}x^k+R(a,x),
	\]
	where
	\[
	R(a,x)=\frac{1}{3!}\int_0^x
	(x-t)^3\partial_x^4g(a,t)\,\mathrm{d} t.
	\]
	For $x\ne0$, the substitution $t=sx$ yields
	\begin{equation}
		\label{eq:integral-remainder}
		R(a,x)=\frac{x^4}{3!}\int_0^1
		(1-s)^3\partial_x^4g(a,sx)\,\mathrm{d} s.
	\end{equation}
	For $x=0$, both sides vanish, so the same formula remains valid.
	This representation puts the integral over the fixed interval $[0,1]$
	and makes the factor $x^4$ explicit.
	
In the second step, we use	 the \emph{differentiation theorem for parameter-dependent integrals}
	(the fixed-limit form of Leibniz's rule). It states that if $F(a,s)$ and
	$\partial_aF(a,s)$ are jointly continuous on $I\times[0,1]$, where $I$
	is an open interval, then
	\[
	\frac{\mathrm d}{\mathrm da}\int_0^1F(a,s)\,\mathrm{d} s
	=\int_0^1\partial_aF(a,s)\,\mathrm{d} s.
	\]
	If $\partial_a^2F$ is also jointly continuous, the theorem can be applied
	again to differentiate twice under the integral sign.
	
	To apply this theorem, keep $x$ fixed and set
	\[
	F_x(a,s)=(1-s)^3\partial_x^4g(a,sx).
	\]
	Joint analyticity of $g$ ensures that all the required mixed partial
	derivatives exist and are continuous. In particular,
	\[
	\partial_a^uF_x(a,s)
	=(1-s)^3\partial_a^u\partial_x^4g(a,sx),
	\qquad u=1,2,
	\]
	are jointly continuous in $(a,s)$ on a neighborhood of the relevant
	parameter range. Thus the theorem applies twice. The assumption that
	$g$ is defined on an open neighborhood of $D$ also allows this argument
	at the endpoints of the prescribed range of $a$.
	
	Because $x$ is held fixed when taking a partial derivative with respect
	to $a$, the factor $x^4/3!$ is constant for this differentiation.
	Consequently, for $u=0,1,2$,
	\begin{equation}
		\label{eq:derivative-remainder}
		\partial_a^uR(a,x)=\frac{x^4}{3!}\int_0^1
		(1-s)^3\partial_a^u\partial_x^4g(a,sx)\,\mathrm{d} s.
	\end{equation}
	The case $u=0$ is simply the original integral formula; the cases
	$u=1,2$ give the first and second partial derivatives with respect to $a$.
		
	Moreover, if $(a,x)\in D$ and $0\le s\le1$, then
	\[
	|a-1|\le\delta,\qquad |sx|\le|x|\le x_0.
	\]
	Hence $(a,sx)\in D$. By the definition of $M_u$,
	\[
	\bigl|\partial_a^u\partial_x^4g(a,sx)\bigr|\le M_u.
	\]
	Using this bound in \eqref{eq:derivative-remainder}, we obtain
	\begin{align*}
		\bigl|\partial_a^uR(a,x)\bigr|
		&\le \frac{|x|^4}{3!}\int_0^1(1-s)^3
		\bigl|\partial_a^u\partial_x^4g(a,sx)\bigr|\,\mathrm{d} s\\
		&\le \frac{M_u|x|^4}{3!}\int_0^1(1-s)^3\,\mathrm{d} s\\
		&=\frac{M_u|x|^4}{6}\cdot\frac14
		=\frac{M_u}{24}|x|^4.
	\end{align*}
	This proves \eqref{eq:bound}.
		
	Each $M_u$ is a supremum over the entire fixed set $D$, so it does not
	depend on the particular values of $a$ and $x$. Therefore, for each
	$u=0,1,2$, the same constant $M_u/24$ controls
	$|\partial_a^uR(a,x)|/|x|^4$ for every $(a,x)\in D$ with $x\ne0$.
	The bound also holds at $x=0$, where the remainder and its indicated
	partial derivatives vanish.
	
	If one constant is desired for all three estimates, take
	\[
	C=\frac1{24}\max\{M_0,M_1,M_2\}.
	\]
	Then
	\[
	\bigl|\partial_a^uR(a,x)\bigr|\le C|x|^4
	\qquad\text{for all }(a,x)\in D\text{ and }u=0,1,2.
	\]
	This is precisely the asserted uniform $O(x^4)$ estimate.
\end{proof}

\subsection{Morita's \texorpdfstring{$p$}{p}-adic Gamma function}

Let $p$ be an odd prime.  Morita's function~\cite{Morita1975} is characterized on positive integers by
\[
\Gamma_p(m)=(-1)^m\prod_{\substack{1\le k<m\\p\nmid k}}k
\]
and extends continuously, in fact locally analytically, to $\Z_p$.  We use
\begin{equation}\label{eq:Gamma-functional}
	\frac{\Gamma_p(x+1)}{\Gamma_p(x)}=
	\begin{cases}
		-x,&x\in\Z_p^\times,\\
		-1,&x\in p\Z_p,
	\end{cases}
\end{equation}
and the reflection formula 
\begin{equation}\label{eq:Gamma-reflection}
	\Gamma_p(x)\Gamma_p(1-x)=(-1)^{a_0(x)},
\end{equation}
where $a_0(x)\in\{1,\ldots,p\}$ is congruent to $x$ modulo $p$.

Set
\[
G_k(a)=\frac{\Gamma_p^{(k)}(a)}{\Gamma_p(a)},\qquad
L(a)=G_2(a)-G_1(a)^2=(\log\Gamma_p)''(a)=G_1'(a).
\]
On a fixed residue disk the sign in \eqref{eq:Gamma-reflection} is constant, so differentiation gives
\begin{equation}\label{eq:L-reflection}
	L(x)+L(1-x)=0,\qquad L'(x)=L'(1-x).
\end{equation}
When $x\in\mathbb Z_p^\times$, the recurrence relation is
\begin{align}\label{recurre-01}
\Gamma_p(x+1)=-x\Gamma_p(x).
\end{align}
Differentiating both sides, we apply the chain rule to the left-hand side:
\[
\frac{\mathrm d}{\mathrm dx}\Gamma_p(x+1)
=\Gamma_p'(x+1)\cdot 1
=\Gamma_p'(x+1).
\]
On the right-hand side, the product rule gives
\[
\begin{aligned}
	\frac{\mathrm d}{\mathrm dx}\bigl[-x\Gamma_p(x)\bigr]
	&=(-x)'\Gamma_p(x)+(-x)\Gamma_p'(x)\\
	&=-\Gamma_p(x)-x\Gamma_p'(x).
\end{aligned}
\]
Hence,
\[
\Gamma_p'(x+1)
=-\Gamma_p(x)-x\Gamma_p'(x).
\]
Combining this identity with~\eqref{recurre-01}, we obtain
\[
\begin{aligned}
	\frac{\Gamma_p'(x+1)}{\Gamma_p(x+1)}
	&=\frac{-\Gamma_p(x)-x\Gamma_p'(x)}
	{-x\Gamma_p(x)}\\
	&=\frac{-\Gamma_p(x)}{-x\Gamma_p(x)}
	+\frac{-x\Gamma_p'(x)}{-x\Gamma_p(x)}\\
	&=\frac1x+\frac{\Gamma_p'(x)}{\Gamma_p(x)}.
\end{aligned}
\]
Since $x\in\mathbb Z_p^\times$, we have $x\neq 0$, so division by $x$
is valid. Moreover, $\Gamma_p(x)$ is nonzero.
Writing
\[
G_1(x):=\frac{\Gamma_p'(x)}{\Gamma_p(x)},
\]
we obtain
\[
G_1(x+1)=\frac1x+G_1(x),
\]
or equivalently,
\begin{align}\label{recurre-02}
G_1(x+1)-G_1(x)=\frac1x.
\end{align}
Differentiating~\eqref{recurre-02} once more, we have
$$
	L(x+1)-L(x)=-x^{-2},
	\qquad x\in\mathbb Z_p^\times.
$$

When $x\in p\mathbb Z_p$, the recurrence relation is
\begin{align}\label{recurre-03}
\Gamma_p(x+1)=-\Gamma_p(x).
\end{align}
Differentiating both sides yields
\[
\Gamma_p'(x+1)=-\Gamma_p'(x).
\]
Combining this identity with~\eqref{recurre-03}, we obtain
\[
\begin{aligned}
	\frac{\Gamma_p'(x+1)}{\Gamma_p(x+1)}
	=\frac{\Gamma_p'(x)}{\Gamma_p(x)}.
\end{aligned}
\]
Thus,
\[
G_1(x+1)-G_1(x)=0.
\]
Differentiating once more gives
\[
G_1'(x+1)\cdot 1-G_1'(x)=0.
\]
i.e,
$$
	L(x+1)-L(x)=0,
	\qquad x\in p\mathbb Z_p.
$$

The functional equation gives
\begin{equation}\label{eq:L-functional}
	L(x+1)-L(x)=
	\begin{cases}
		-x^{-2},&x\in\Z_p^\times,\\
		0,&x\in p\Z_p.
	\end{cases}
\end{equation}
In particular $L(0)=L(1)=L(1/2)=0$.

Let $\log_p$ denote the Iwasawa $p$-adic logarithm~\cite{Robert2000}.
By Cohen \cite[Proposition~11.5.13(4)]{Cohen2007},
Morita's $p$-adic log-gamma function satisfies the distribution formula 
\begin{equation}\label{eq:morita-distribution}
	\sum_{j=0}^{n-1}
	\operatorname{log}_p\Gamma_p
	\!\left(\frac{x+j}{n}\right)
	=
	\operatorname{log}_p\Gamma_p(x)
	-
	\left(x-\left\lceil\frac{x}{p}\right\rceil\right)
	\log_p(n),
	\qquad x\in\mathbb Z_p,\quad n\geq 1,\quad p\nmid n,
\end{equation}
where $n$ is an integer.
Here $\left\lceil x/p\right\rceil$ denotes Dwork's shift map:
if $x_m\in\mathbb Z_{\geq 0}$ and $x_m\to x$ $p$-adically, then
$$
\left\lceil\frac{x}{p}\right\rceil
=
\lim_{m\to\infty}
\left\lceil\frac{x_m}{p}\right\rceil,
$$
with the usual ceiling function used on the right-hand side.
Equivalently,
$$
\left\lceil\frac{x}{p}\right\rceil
=\frac{x+t_p(x)}{p},
\qquad
t_p(x)\in\{0,1,\ldots,p-1\},
\qquad
x+t_p(x)\equiv 0\pmod p.
$$

Throughout, let $p \ge 5$ be a prime. We write $v_p$ for the
$p$-adic valuation, normalized by $v_p(p)=1$, $v_p(0)=+\infty$ and use
$|x|_p := p^{-v_p(x)}$ for the associated $p$-adic absolute value. The following lemma provides uniform bounds for the normalized Taylor coefficients of the 
$p$-adic Gamma function. For local analyticity, see
Morita~\cite{Morita1975} and Barsky~\cite{Barsky1981}. For the
valuation estimate at zero and the expansion at rational $p$-adic
integers, see Long and Ramakrishna~\cite[Lemma~11 and Proposition~13]{LongRamakrishna2016}.

\begin{lemma}
	\label{lem:gamma-coefficient-bounds}
	Let $p \ge 5$ be a prime.
	For $a\in\mathbb Z_p$ and $k\ge0$, define
	$$g_k(a)=\frac{G_k(a)}{k!}, \qquad h_p=\frac1p+\frac1{p-1}<\frac{1}{2}.$$
	Then
	\begin{equation}\label{eq:Gk-uniform-bound}
		v_p\bigl(G_k(a)\bigr)
		\ge -\left\lfloor\frac{k}{p}\right\rfloor
		\qquad
		(a\in\mathbb Z_p,\ k\ge0).
	\end{equation}
	Consequently,
	\begin{equation}\label{eq:gk-refined-bound}
		v_p\bigl(g_k(a)\bigr)
		\ge
		-\left\lfloor\frac{k}{p}\right\rfloor-v_p(k!)
		\ge
		-kh_p.
	\end{equation}
	In particular,
	\begin{align}\label{g_k(a)-01}
	g_k(a)\in\mathbb Z_p
	\qquad
	(a\in\mathbb Z_p,\ 0\le k<p).
	\end{align}
	All these estimates are uniform in $a\in\mathbb Z_p$.
\end{lemma}
	
\begin{proof}
At $a=0$ the first bound follows from
\cite[Lemma~11]{LongRamakrishna2016}. For $u\in\mathbb Z_{\ge0}$,
the functional equation \eqref{eq:Gamma-functional} gives, for $z\in p\mathbb Z_p$,
\[
 \frac{\Gamma_p(u+z)}{\Gamma_p(u)}
 =\frac{\Gamma_p(z)}{\Gamma_p(0)}
 \prod_{\substack{0\le i<u\\p\nmid i}}(1+z/i).
\]
The finite product has coefficients in $\mathbb Z_p$. Differentiating
$k$ times at zero expresses $G_k(u)$ as a $\mathbb Z_p$-linear
combination of $G_i(0)$ for $0\le i\le k$. The same bound holds
at every $a\in\mathbb Z_p$ by density and continuity. Dividing by
$k!$ and using $v_p(k!)\le k/(p-1)$ gives the remaining assertions.
\end{proof}

\begin{lemma}[Symmetric $p$-adic Gamma expansion]\label{lem:symmetric-gamma}
	Let $p\ge 5$ be a prime, let $a\in \mathbb Z_p$, and let
	$z\in p^r\mathbb Z_p$ with $r\ge 1$. 
	Then
	\begin{equation}\label{eq:symmetric-gamma}
		\frac{\Gamma_p(a+z)\Gamma_p(a-z)}{\Gamma_p(a)^2}
		\equiv
		1+L(a)z^2
		\pmod{p^{4r}}.
	\end{equation}
\end{lemma}

\begin{proof}
	Since $z\in p^r\mathbb Z_p\subseteq p\mathbb Z_p$ and
	$\Gamma_p$ is locally analytic on $\mathbb Z_p$, we may expand
	$\Gamma_p(a+z)$ around $a$.  Write
	\[
	A(z):=\frac{\Gamma_p(a+z)}{\Gamma_p(a)}
	=1+g_1z+g_2z^2+g_3z^3+g_4z^4+\cdots .
	\]
	By Taylor's formula,
	\[
	g_k=\frac{1}{k!}\frac{\Gamma_p^{(k)}(a)}{\Gamma_p(a)}
	=\frac{G_k(a)}{k!}.
	\]
	In particular,
	\begin{equation}\label{eq:g1g2}
		g_1=G_1(a),
		\qquad
		2g_2=G_2(a).
	\end{equation}
	
	Replacing $z$ by $-z$ gives
	\[
	A(-z)
	=
	1-g_1z+g_2z^2-g_3z^3+g_4z^4-\cdots .
	\]
Since $A(z)A(-z)$ is an even power series, all coefficients of odd powers of $z$ vanish.  Thus we may write
	\begin{equation}\label{eq:sym-prod}
		A(z)A(-z)
		=
		1+C_2z^2+C_4z^4+\sum_{\substack{N\ge 6\\ N\ {\rm even}}}C_Nz^N .
	\end{equation}
	
	We first determine the quadratic coefficient.  The coefficient of
	$z^2$ in $A(z)A(-z)$ is
	\[
	C_2
	=
	g_2+g_2-g_1^2
	=
	2g_2-g_1^2.
	\]
	Using \eqref{eq:g1g2}, we obtain
	\[
	C_2
	=
	G_2(a)-G_1(a)^2
	=
	L(a).
	\]
	Hence
	\begin{equation}\label{eq:sym-prod2}
		A(z)A(-z)
		=
		1+L(a)z^2+C_4z^4
		+\sum_{\substack{N\ge 6\\ N\ {\rm even}}}C_Nz^N.
	\end{equation}
	
	We next consider the quartic term.  A direct multiplication gives
	\[
	C_4=2g_4-2g_1g_3+g_2^2.
	\]
	By the $p$-integrality estimate established in \eqref{g_k(a)-01},
	\begin{equation}\label{eq:C4integral}
		C_4\in\mathbb Z_p.
	\end{equation}
	We emphasize that this also holds for the boundary case $p=5$.
	Since $z\in p^r\mathbb Z_p$, we have
	\[
	v_p(z)\ge r,
	\]
	and therefore
	\[
	v_p(C_4z^4)
	=
	v_p(C_4)+4v_p(z)
	\ge 4r.
	\]
	Thus
	\begin{equation}\label{eq:C4vanish}
		C_4z^4\equiv 0\pmod{p^{4r}}.
	\end{equation}
	
	It remains to control the terms of degree at least $6$.
	A contribution of total degree $N$ to the product
	$A(z)A(-z)$ is of the form
	\[
	g_i z^i\,(-1)^j g_jz^j,
	\qquad i+j=N.
	\]
	By the coefficient estimate established previously, after substituting
	$z\in p^r\mathbb Z_p$, every such term has $p$-adic valuation at least
	\begin{equation}\label{eq:high-degree-bound}
		N(r-h_p).
	\end{equation}
	Hence the same lower bound holds for the sum of all contributions of
	total degree $N$, by the non-Archimedean triangle inequality.
	
	We distinguish two cases.
	
	If $r=1$, then for every $N\ge 6$ the previously established estimate
	gives
	\[
	N(1-h_p)\geq 6\left(1-\left(\frac{1}{p}+\frac{1}{p-1}\right)\right)>3.
	\]
	Since the relevant $p$-adic valuations are integral, it follows that
	\[
	v_p(C_Nz^N)\ge 4.
	\]
	Thus
	\[
	C_Nz^N\equiv0\pmod{p^4}
	\]
	for every $N\ge6$.
	
	If $r\ge2$, then the same estimate gives directly
	\[
	N(r-h_p)\ge4r
	\qquad (N\ge6),
	\]
	and hence
	\[
	C_Nz^N\equiv0\pmod{p^{4r}}
	\]
	for every $N\ge6$.
	
	Notice that no term of degree $5$ needs to be considered, since
	$A(z)A(-z)$ is an even power series.  Combining these estimates with
	\eqref{eq:sym-prod2} and \eqref{eq:C4vanish}, we obtain
	\[
	A(z)A(-z)
	\equiv
	1+L(a)z^2
	\pmod{p^{4r}}.
	\]
	Finally, recalling the definition of $A(z)$, we conclude that
	\[
	\frac{\Gamma_p(a+z)\Gamma_p(a-z)}
	{\Gamma_p(a)^2}
	\equiv
	1+L(a)z^2
	\pmod{p^{4r}},
	\]
	as required.
\end{proof}

\begin{lemma}[First-order expansion of $L$]\label{lem:2.6}
	Let $p\ge5$ be a prime, let $r\ge1$ be an integer, and let
	$a\in Z_p$ and $z\in p^rZ_p$. Suppose that
	\[
	L(x)=H\bigl(G_1(x),G_2(x)\bigr)
	\quad\text{for a fixed polynomial }H(U,V)\in Z_p[U,V].
	\]
	Then
	\begin{align}\label{Taylor-expansion}
		L(a+z)\equiv L(a)+zL'(a)\pmod{p^{2r}}.
	\end{align}
	In particular, the conclusion holds for
	\[
	L(x)=G_2(x)-G_1(x)^2
	=\left(\frac{\Gamma_p'(x)}{\Gamma_p(x)}\right)'.
	\]
\end{lemma}

\begin{proof}
	We first establish the required estimates for the gamma function and its
	first two derivatives, and then pass to $L$.
	
	Applying Lemmas \ref{lem:gamma-coefficient-bounds}--\ref{lem:symmetric-gamma}, we obtain
	$$
	F(t)=\frac{\Gamma_p(a+t)}{\Gamma_p(a)}
	=\sum_{n=0}^{\infty}g_nt^n,
	\qquad g_n=\frac{1}{n!}\frac{\Gamma_p^{(n)}(a)}{\Gamma_p(a)}
	=\frac{G_n(a)}{n!},
	$$
	and
	\begin{equation}
		g_n\in Z_p\quad(0\le n<p),\qquad
		v_p(g_n)\ge-n h_p,
		\qquad h_p=\frac1p+\frac1{p-1}.
	\end{equation}

	Since $h_p\le9/20$ and each nonzero $g_n$ has integer valuation,
	\begin{equation}
		v_p(g_n)\ge-\lfloor n h_p\rfloor
		\ge-\left\lfloor\frac{9n}{20}\right\rfloor.
		\label{eq:floor}
	\end{equation}
	For $k=0,1,2$, the $n$-th term after $k$ differentiations, evaluated at
	$z\in p^rZ_p$, has valuation at least
	\[
	(n-k)r-n h_p=n(r-h_p)-kr\longrightarrow+\infty.
	\]
	The differentiation factors are integers, so they cannot decrease this
	lower bound. The disk $p^rZ_p$ lies strictly inside the convergence region
	guaranteed by \eqref{eq:gk-refined-bound}. Thus termwise differentiation is valid and
	\[
	F'(t)=\sum_{n\ge1}ng_nt^{n-1},\qquad
	F''(t)=\sum_{n\ge2}n(n-1)g_nt^{n-2}.
	\]

We will now prove the following three identities:
	\begin{align}
		F(z)&=1+g_1z+O_p(p^{2r}),\label{eq:F}\\
		F'(z)&=g_1+2g_2z+O_p(p^{2r}),\label{eq:F1}\\
		F''(z)&=2g_2+6g_3z+O_p(p^{2r}).\label{eq:F2}
	\end{align}
	The case $z=0$ is immediate. For $z\ne0$, the following computations
	verify every term of the respective tails.
	
	For \eqref{eq:F}, the terms $g_nz^n$ with $n=2,3,4$ have valuation
	at least $nr\ge2r$. For $n\ge5$, we have
	$\lfloor9n/20\rfloor\le n-2$, and hence
	\[
	v_p(g_nz^n)\ge nr-(n-2)
	=2r+(n-2)(r-1)\ge2r.
	\]
	For \eqref{eq:F1}, the terms $ng_nz^{n-1}$ with $n=3,4$ have valuation
	at least $(n-1)r\ge2r$. For $n\ge5$,
	$\lfloor9n/20\rfloor\le n-3$, so
	\[
	v_p(ng_nz^{n-1})\ge(n-1)r-(n-3)
	=2r+(n-3)(r-1)\ge2r.
	\]
	It remains to verify \eqref{eq:F2}. Write
	\[
	T_n=n(n-1)g_nz^{n-2}\qquad(n\ge4).
	\]
	For $n=4$, integrality of $g_4$ gives
	$v_p(T_4)=v_p(12g_4z^2)\ge2r$.
	For $n=5$ and $p\ge7$, integrality of $c_5$ gives
	$v_p(T_5)\ge3r\ge2r$.
	For the exceptional case $n=p=5$, \eqref{eq:floor} gives
	$v_5(g_5)\ge-2$, while $v_5(5\cdot4)=1$. Consequently,
	\begin{equation}
		v_5(20g_5z^3)\ge1-2+3r=3r-1\ge2r.
		\label{eq:borderline}
	\end{equation}
	This is the boundary estimate: when $r=1$, the factor $20$ contributes
	the additional factor of $5$ needed to reach valuation $2$.
	Finally, for every $n\ge6$,
	\[
	\frac{9n}{20}<n-3,
	\qquad\left\lfloor\frac{9n}{20}\right\rfloor\le n-4,
	\]
	and therefore
	\[
	v_p(T_n)\ge(n-2)r-(n-4)
	=2r+(n-4)(r-1)\ge2r.
	\]
	All three tails converge. Every finite partial sum belongs to
	$p^{2r}Z_p$, and this ideal is closed. Thus their infinite sums also
	belong to $p^{2r}Z_p$, proving \eqref{eq:F}--\eqref{eq:F2}.

	By \eqref{eq:F}, $F(z)\in1+p^rZ_p$, so $F(z)$ is a unit. If
	$u=F(z)-1$, the identity
	\[
	(1+u)^{-1}=1-u+\frac{u^2}{1+u}
	\]
	and $u\in p^rZ_p$ show that
	\[
	F(z)^{-1}=1-g_1z+O_p(p^{2r}).
	\]
	
Using the exact identities
\[
G_1(a+z)=\frac{F'(z)}{F(z)},\qquad
G_2(a+z)=\frac{F''(z)}{F(z)},
\]
we obtain
\begin{align}
	G_1(a+z)&=g_1+(2g_2-g_1^2)z+O_p(p^{2r}),\label{eq:G1}\\
	G_2(a+z)&=2g_2+(6g_3-2g_1g_2)z+O_p(p^{2r}).\label{eq:G2}
\end{align}	
	Every omitted product has either two factors of $z$ or a factor in
	$p^{2r}Z_p$; its other factors are integral. 
	
Set $d_1=2g_2-g_1^2$ and $d_2=6g_3-2g_1g_2$. Both belong to $Z_p$.
	Substitute \eqref{eq:G1}--\eqref{eq:G2} into the fixed polynomial
	$H$. Expanding its monomials, any term containing a remainder belongs
	to $p^{2r}Z_p$, as does any term containing at least two factors of $z$.
	It follows that
	\begin{align*}
		L(a+z)&=H(G_1(a+z),G_2(a+z))\equiv H(G_1(a),G_2(a))\\
		&\quad+z\bigl(H_U(G_1(a),G_2(a))d_1+H_V(G_1(a),G_2(a))d_2\bigr)\pmod{p^{2r}}\\
		&=L(a)+zL'(a)\pmod{p^{2r}},
	\end{align*}
	where the last equality follows from the chain rule. This proves \eqref{Taylor-expansion}.
\end{proof}

\section{ Proof of Theorem \ref{thm:intro-quartic-q}}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}

Assume $n>1$, $n\equiv1\pmod 4$, $1\leq j\leq r$, and $d\in\{1,2\}$.
For brevity, write
\[
u_k(q):=(-1)^k[4k+1]_q q^k
\frac{(q;q^2)_k^4(q^2;q^4)_k}
{(q^2;q^2)_k^4(q^4;q^4)_k},
\qquad
S_{r,d}(q)=\sum_{k=0}^{(n^r-1)/d}u_k(q).
\]

Define
\begin{align}\label{eq:F4ab}
	\mathcal{F}_{r,d}(a,b;q)={}&\sum_{k=0}^{(n^r-1)/d}(-1)^k[4k+1]
	\frac{(aq,q/a,bq,q/b;q^2)_k(q^2;q^4)_k}
	{(aq^2,q^2/a,bq^2,q^2/b;q^2)_k(q^4;q^4)_k}q^k.
\end{align}
For $s\ge1$ set
\begin{equation}\label{eq:Psi4}
	\Psi_{s}(x;q)=
	\frac{(xq^2,q^2/x;q^4)_{\frac{n^s-1}{4}}(xq^{4n},q^{4n}/x;q^{4n})_{\frac{n^{s-1}-1}{4}}}
	{(xq^4,q^4/x;q^4)_{\frac{n^s-1}{4}}(xq^{2n},q^{2n}/x;q^{4n})_{\frac{n^{s-1}-1}{4}}}.
\end{equation}
Finally, put
\begin{equation}\label{eq:Delta4}
	\Delta_j(x)=(1-xq^{n^j})(x-q^{n^j})
\end{equation}
and
\begin{equation}\label{eq:Omega4}
	\Omega_j(a,b)=[n]\frac{-aq^{-n^j}\Delta_j(b)}{(a-b)(1-ab)}.
\end{equation}

Li and Wang~\cite[Theorem~1.1]{LiWang} proved the top-level congruence
\begin{equation}\label{eq:LiWang-top4}
	S_{r,d}(q)\equiv [n]\Psi_r(1,q)
	\left\{
	1+[n^r]^2
	H_{r}(q)\right\}S_{r-1,d}(q^n)
	\pmod{[n^r]\Phi_{n^r}(q)^4}.
\end{equation}

We use the following lemma of Ni and Wang~\cite[Lemma~2.2]{NiWang2022}.

\begin{lemma}\label{lem:qinteger4}
Let $n$ and $l$ be coprime positive integers, let $h\in\mathbb{Z}$, and let $a,b,c$ be indeterminates.
Let $m$ be the unique integer in $\{0,1,\ldots,n-1\}$ such that $n\mid(lm+h)$.
Then the following congruences hold:	
\begin{align*}
	\sum_{k=0}^{m} [2lk+h]\,
	\frac{
		(aq^h,q^h/a,bq^h,q^h/b,q^h/c,q^h;q^l)_k
	}{
		(aq^l,q^l/a,bq^l,q^l/b,cq^l,q^l;q^l)_k
	}
	(cq^{2l-3h})^k
	&\equiv 0 \pmod{[n]}, \\[6pt]
	\sum_{k=0}^{n-1} [2lk+h]\,
	\frac{
		(aq^h,q^h/a,bq^h,q^h/b,q^h/c,q^h;q^l)_k
	}{
		(aq^l,q^l/a,bq^l,q^l/b,cq^l,q^l;q^l)_k
	}
	(cq^{2l-3h})^k
	&\equiv 0 \pmod{[n]},
\end{align*}
where $0\leq m\leq n-1$.	
	
\end{lemma}

\begin{lemma}
	Let $n>1$ be an integer with $n\equiv 1\pmod{4}$ and let $1\leq j\leq r$.
	Then, modulo
	\[
	\Phi_{n^j}(q)(1-aq^{n^j})(a-q^{n^j})(1-bq^{n^j})(b-q^{n^j}),
	\]
we have	
		\begin{align}\label{Lemma-3.7-01}
			&\mathcal{F}_{r,d}(a,b;q)\equiv
			\left\{
			\Omega_j(a,b)\Psi_{j}(b;q)
			+\Omega_j(b,a)\Psi_{j}(a;q)
			\right\}\times \mathcal{F}_{r-1,d}(a,b;q^n)
		\end{align}
where $d \in \{1,2\}$, $\Omega_j$ and $\Psi_{j}$ are defined by \eqref{eq:Psi4}--\eqref{eq:Omega4}.
\end{lemma}
\begin{proof}
Applying Li and Wang~\cite[Theorem~2.1]{LiWang} with $r$ replaced by $j$,
we obtain, modulo $(1-aq^{n^j})(a-q^{n^j})(1-bq^{n^j})(b-q^{n^j})$,
\begin{align}\label{Lemma-3.7-02}
	&\mathcal{F}_{j,d}(a,b;q)\equiv
	\left\{
	\Omega_j(a,b)\Psi_{j}(b;q)
	+\Omega_j(b,a)\Psi_{j}(a;q)
	\right\}\times \mathcal{F}_{j-1,d}(a,b;q^n)
\end{align}	
	At $a=q^{n^j}$ the numerator factor $(q/a;q^2)_k=(q^{1-n^j};q^2)_k$ contains $1-q^0$ once $(n^j-1)/2<k\leq (n^r-1)/2$.  At $a=q^{-n^j}$ the companion factor $(aq;q^2)_k$ has the same effect.  On the lower scale,
	\[
	(q^n/a;q^{2n})_k=(q^{n-n^j};q^{2n})_k=(q^{n(1-n^{j-1})};q^{2n})_k,
	\]
	which terminates at $(n^{j-1}-1)/2$.  The second specialization is symmetric. Thus, modulo
	\[
	(1-aq^{n^j})(a-q^{n^j})(1-bq^{n^j})(b-q^{n^j}),
	\] we have 
\begin{align}	
	\mathcal{F}_{r,d}(a,b;q)&\equiv \mathcal{F}_{j,d}(a,b;q),\label{Lemma-3.7-03}\\
\mathcal{F}_{r-1,d}(a,b;q^n)&\equiv \mathcal{F}_{j-1,d}(a,b;q^n)\label{Lemma-3.7-04}.
\end{align}	
	Substituting \eqref{Lemma-3.7-03} and \eqref{Lemma-3.7-04} into \eqref{Lemma-3.7-02}, we conclude that \eqref{Lemma-3.7-01} holds modulo $(1-aq^{n^j})(a-q^{n^j})(1-bq^{n^j})(b-q^{n^j})$. 
	
It remains to insert one factor $\Phi_{N_j}(q)$.  By Lemma \ref{lem:qinteger4} with $N=N_r$, the left side is $0$ modulo $[n^r]$, hence modulo $\Phi_{n^j}(q)$.  If $j=1$, both interpolation coefficients contain $[n]$, which is divisible by $\Phi_n(q)$.  If $j\ge2$, applying Lemma \ref{lem:qinteger4} to the lower-scale sum gives
\[
\mathcal{F}_{r-1,d}(a,b;q^n)\equiv0\pmod{[n^{r-1}]_{q^n}},
\]
and $\left\{
\Omega_j(a,b)\Psi_{j}(b;q)
+\Omega_j(b,a)\Psi_{j}(a;q)
\right\}[n^{r-1}]_{q^n}$ supplies $\Phi_{n^j}(q)$.  Since $\Phi_{n^j}(q)$ is coprime to the polynomial
$(1-aq^{n^j})(a-q^{n^j})(1-bq^{n^j})(b-q^{n^j})$,
we obtain \eqref{Lemma-3.7-01}.

\end{proof}

For $s\ge1$ set
\begin{equation}\label{eq:c4}
	H_{s}(q)=
	\sum_{i=1}^{(n^{s}-1)/2}
	\frac{(-1)^{i+1}q^{2i-n^s}}{[2i]^2}
	-
	\sum_{i=1}^{(n^{s-1}-1)/2}
	\frac{(-1)^{i+1}q^{2ni-n^s}}{[2ni]^2},
\end{equation}
and
\begin{equation}\label{eq:B4}
	B_{s}(q)=\Psi_s(1,q)
	-\left.\frac{(1-q^{n^s})^2}{2q^{n^s}}\left(a\frac{\partial}{\partial a}\right)^2\Psi_s(a,q)\right|_{a=1}
	=\Psi_s(1,q)
	\left\{
	1+[n^s]^2
	H_{s}(q)
	\right\}.
\end{equation}

\begin{lemma}\label{lem:CRT-limit4}
		For every $1\le j\le r$ and $d\in\{1,2\}$,
	\begin{equation}\label{eq:local5-4}
		\mathcal{S}_{j,d}(q)\equiv [n]B_{j}(q)\mathcal{S}_{j-1,d}(q^n)
		\pmod{\Phi_{n^j}(q)^5},
	\end{equation}
	where $\mathcal{S}_{j,d}(q)$ is defined in \eqref{S_r-d-01}.

\end{lemma}

\begin{proof}
	
Letting $b\to 1$ in \eqref{Lemma-3.7-01}, we obtain: modulo $\Phi_{n^j}(q)^3(1-aq^{n^j})(a-q^{n^j})$,	
	\begin{align}\label{Lemma-3.9-01}
	&\mathcal{F}_{j,d}(a,1;q)\equiv
	\left\{
	\Omega_j(a,1)\Psi_{j}(1;q)
	+\Omega_j(1,a)\Psi_{j}(a;q)
	\right\}\times \mathcal{F}_{j-1,d}(a,1;q^n).
\end{align}

	By the L'H\^{o}pital rule, we have
\begin{align*}
	&\lim_{a\to 1}\Omega_j(a,1)\Psi_{j}(1;q)
	+\Omega_j(1,a)\Psi_{j}(a;q)\\
	&\quad=[n]\left(\Psi_j(1,q)
	-\frac{(1-q^{n^j})^2}{2q^{n^j}}\left.\left(a\frac{\partial}{\partial a}\right)^2\right|_{a=1}\Psi_j(a,q)\right)\\
	&\quad=[n]\Psi_j(1,q)
	\left\{
	1+[n^j]^2
	\left(
	\sum_{i=1}^{(n^{j}-1)/2}
	\frac{(-1)^{i+1}q^{2i-n^j}}{[2i]^2}
	-
	\sum_{i=1}^{(n^{j-1}-1)/2}
	\frac{(-1)^{i+1}q^{2ni-n^j}}{[2ni]^2}
	\right)
	\right\}\\
	&\quad=[n]B_{j}(q).
\end{align*}

The $q$-congruence \eqref{eq:local5-4} follows by taking the limit as $a\to 1$ in \eqref{Lemma-3.9-01} and applying the preceding limit formula.

\end{proof}

Fix a primitive $n^j$th root of unity $\zeta$, and introduce the local
parameter
\begin{equation}\label{lem33ins:local}
	q=q(t):=\zeta e^{t/{n^j}},\qquad Q:=q(t)^{n^j}=e^t.
\end{equation}
Since $q(t)-\zeta=\zeta t/{n^j}+O(t^2)$, an $O(t^5)$ estimate for a rational
function regular at $q=\zeta$ is equivalent to divisibility by
$\Phi_{n^j}(q)^5$ at that root.

We use the following specialization of the terminating $q$-Whipple
identity~\cite[Eq.~(II.18)]{GasperRahman}, as in \cite{LiWang}.
\begin{align}\label{lem33ins:whipple}
	&\sum_{s=0}^{\frac{n^j-1}{2}}(-1)^s[4s+1]_q q^s
	\frac{(q^{1+n^j},q^{1-n^j},bq,q/b;q^2)_s(q^2;q^4)_s}
	{(q^{2+n^j},q^{2-n^j},bq^2,q^2/b;q^2)_s(q^4;q^4)_s}\notag\\
	&\hspace{34mm}=[n^j]_q
	\frac{(bq^2,q^2/b;q^4)_{\frac{n^j-1}{4}}}{(bq^4,q^4/b;q^4)_{\frac{n^j-1}{4}}}.
\end{align}

\begin{lemma}\label{lem33ins:short-block}
	At every primitive $n^j$th root,
	\begin{equation}\label{lem33ins:short-approx}
		S_{j,d}(q(t))=[n^j]_qM_{n^j}(q)\left(1+\frac{(1-q^{n^j})^2}{q^{n^j}}\sum_{a=1}^{\frac{n^j-1}{2}}(-1)^{a+1}\frac{q^{2a}}{(1-q^{2a})^2}\right)+O(t^5),
	\end{equation}
	where $M_{n^j}(q)=
	\dfrac{(q^2,q^2;q^4)_{\frac{n^j-1}{4}}}{(q^4,q^4;q^4)_{\frac{n^j-1}{4}}}$.
\end{lemma}

\begin{proof}
	
Let $n^j=4m+1>1$, let $h=(n^j-1)/2=2m$, and fix a primitive
$n^j$th root of unity $\zeta$. 
In the given finite summation identity (3.15), take
$b=e^{\mathrm{i}t}$, where $\mathrm{i}^2=-1$. Denote its $s$th
summand by $\widetilde u_s(t)$ and its product side by $C_0(t)$.
Thus $\sum_{s=0}^{h}\widetilde u_s(t)=C_0(t)$ exactly.

The four multipliers $e^t,e^{-t},e^{\mathrm{i}t},e^{-\mathrm{i}t}$ are $e^{\delta t}$ for
$\delta$ in $\Delta=\{1,-1,\mathrm{i},-\mathrm{i}\}$. For
$0\le \nu<s\le h$ put $a_\nu=1+2\nu$ and $c_\nu=2+2\nu$.
At position $\nu$ the original numerator contains four copies of
$1-q^{a_\nu}$, which become the four factors
$1-q^{a_\nu}e^{\delta t}$. The denominator changes in the same way
with $a_\nu$ replaced by $c_\nu$. In particular, define
\[
D_k(t)=
\frac{\prod_{\delta\in\Delta}(1-q^k e^{\delta t})}{(1-q^k)^4},
\qquad
R_s(t)=\prod_{\nu=0}^{s-1}\frac{D_{a_\nu}(t)}{D_{c_\nu}(t)} .
\]
All indices $k$ used here lie between $1$ and $n^j-1$. Hence $1-\zeta^k$
is nonzero, and each $D_k$ is analytic with $D_k(0)=1$. The unchanged
factors give the exact identity
$\widetilde u_s(t)=u_s(q(t))R_s(t)$. It holds even when
$[4s+1]_\zeta=0$, since $R_s$ was formed using only the changed
product factors.

 With the logarithm of
$D_k$ chosen to vanish at zero,
\[
\log D_k(t)=\sum_{\delta\in\Delta}
\bigl(\log(1-\zeta^{k}e^{(\frac{k}{n^j}+\delta)t})-\log(1-\zeta^{k}e^{\frac{k}{n^j}t})\bigr).
\]
For $p_\ell=\sum_{\delta\in\Delta}\delta^\ell$, direct calculation gives
\[
p_1=1-1+\mathrm{i}-\mathrm{i}=0,\quad
p_2=1+1-1-1=0,\quad p_3=1-1-\mathrm{i}+\mathrm{i}=0,\quad p_4=4 .
\]
Take a local branch
$F_{\zeta}(y)=\log(1-\zeta^{k} e^{y})$ near $y=0$. By the binomial theorem the factor multiplying
$F_{\zeta}^{(r)}(0)t^r/r!$ in this expansion is
\[
\sum_{\delta\in\Delta}(c+\delta)^r-4c^r
=\sum_{\ell=1}^r\binom r\ell c^{r-\ell}p_\ell.
\]
It vanishes for $r=1,2,3$ and equals $p_4$ for $r=4$.
To compute the remaining derivative, set $x=\zeta^{k} e^y$. Starting from
$F_{\zeta}'(y)=-x/(1-x)$ and applying $d/dy=x\,d/dx$, we obtain
\[
F_{\zeta}''(y)=-\frac{x}{(1-x)^2},\qquad
F_{\zeta}'''(y)=-\frac{x(1+x)}{(1-x)^3},
\]
and hence
\[
F_{\zeta}^{(4)}(0)=-K_4({\zeta}^k),\quad
K_4(x)=\frac{x(1+4x+x^2)}{(1-x)^4}.
\]
Consequently $\log D_k(t)=-p_4 K_4(\zeta^k)t^4/24+O(t^5)$.
Adding the numerator contributions and subtracting the denominator
contributions gives
\[
\log R_s(t)=-\frac{p_4}{24}\mathcal K_s t^4+O(t^5),\qquad
\mathcal K_s=\sum_{\nu=0}^{s-1}
\bigl(K_4(\zeta^{a_\nu})-K_4(\zeta^{c_\nu})\bigr).
\]

Exponentiation gives the same fourth-order coefficient in $R_s(t)-1$,
since $(\log R_s(t))^2=O(t^8)$. To recover the difference of the
summands, multiply by $u_s(q(t))$. All its denominators are nonzero at
$t=0$: their factors have the form $1-\zeta^{2a}$ or $1-\zeta^{4a}$
with $1\le a\le h<E$, and $E$ is odd. Thus
$u_s(q(t))=u_s(\zeta)+O(t)$ and
\[
\begin{aligned}
	\widetilde u_s(t)-u_s(q(t))
	&=u_s(q(t))\bigl(R_s(t)-1\bigr)\\
	&=\bigl(u_s(\zeta)+O(t)\bigr)
	\left(-\frac{p_4}{24}\mathcal K_s t^4+O(t^5)\right)\\
	&=-\frac{p_4}{24}u_s(\zeta)\mathcal K_s t^4+O(t^5).
\end{aligned}
\]
This multiplication explains the factor $u_s(\zeta)$. Every
positive-order term of $u_s(q(t))$ contributes only at order five or
higher.

Write $d_\nu=K_4(\zeta^{a_\nu})-K_4(\zeta^{c_\nu})$.
Substitution in the formula for $K_4$ gives $K_4(x^{-1})=K_4(x)$
for $x\ne0,1$. The indices in the reversed list satisfy
\[
a_{\frac{n^j-1}{2}-1-\nu}=n^j-c_\nu,\qquad c_{\frac{n^j-1}{2}-1-\nu}=n^j-a_\nu.
\]
The two roots are therefore inverted and exchanged, so
$d_{\frac{n^j-1}{2}-1-\nu}=-d_\nu$. In particular $\mathcal K_{\frac{n^j-1}{2}}=0$. Removing the
last $s$ entries and reversing them yields
\begin{align}\label{K_reversing}
\mathcal K_{\frac{n^j-1}{2}-s}
=\mathcal K_{\frac{n^j-1}{2}}-\sum_{\nu=\frac{n^j-1}{2}-s}^{\frac{n^j-1}{2}-1}d_\nu
=-\sum_{\nu=0}^{s-1}d_{\frac{n^j-1}{2}-1-\nu}
=\mathcal K_s .
\end{align}

We next compute the sign of $u_{\frac{n^j-1}{2}-s}(\zeta)$. Define
\[
f_k(w)=\frac{(w;w^2)_k}{(w^2;w^2)_k}
=\prod_{\nu=0}^{k-1}\frac{1-w^{2\nu+1}}{1-w^{2\nu+2}}.
\]
For either
$w=\zeta$ or $w=\zeta^2$, reversing the denominators in $f_{\frac{n^j-1}{2}}(w)$ gives
\[
f_{\frac{n^j-1}{2}}(w)=\prod_{\nu=0}^{\frac{n^j-1}{2}-1}
\frac{1-w^{2\nu+1}}{1-w^{2\nu+2}}=\prod_{\nu=0}^{\frac{n^j-1}{2}-1}
\frac{1-w^{2\nu+1}}{1-w^{-(2\nu+1)}}
=(-1)^{\frac{n^j-1}{2}} w^{(\frac{n^j-1)^2}{4}},
\]
because the first $\frac{n^j-1}{2}$ positive odd integers sum to $\frac{(n^j-1)^2}{4}$. Removing
the last $s$ factors of $f_{\frac{n^j-1}{2}}(w)$ now gives
\[
\frac{f_{\frac{n^j-1}{2}-s}(w)}{f_{\frac{n^j-1}{2}}(w)}
=\prod_{\nu=0}^{s-1}
\frac{1-w^{-(2\nu+1)}}{1-w^{-(2\nu+2)}}
= w^s f_s(w).
\]
Also $4(\frac{n^j-1}{2}-s)+1=2n^j-(4s+1)$, whence
$[4(\frac{n^j-1}{2}-s)+1]_\zeta=-\zeta^{-(4s+1)}[4s+1]_\zeta$.
Substituting these identities directly into the summand gives
\[
\begin{aligned}
	u_{\frac{n^j-1}{2}-s}(\zeta)
	&=-(-1)^{\frac{n^j-1}{2}-s}\zeta^{\frac{n^j-1}{2}-s-(4s+1)}
	[4s+1]_\zeta\,
	f_{\frac{n^j-1}{2}}(\zeta)^4 f_{\frac{n^j-1}{2}}(\zeta^2)\,
	\zeta^{6s} f_s(\zeta)^4 f_s(\zeta^2)\\
	&=-\zeta^{\frac{3(n^j-1)^2}{2}+\frac{n^j-1}{2}-1}u_s(\zeta)=-u_s(\zeta),
\end{aligned}
\]
since $\frac{3(n^j-1)^2}{2}+\frac{n^j-1}{2}-1=n^j\frac{3n^j-5}{2}$ and $\zeta^{n^j}=1$.

For a reflected pair $s,\frac{n^j-1}{2}-s$, the fourth-order coefficients cancel:
\[
u_s(\zeta)\mathcal K_s+
u_{\frac{n^j-1}{2}-s}(\zeta)\mathcal K_{\frac{n^j-1}{2}-s}=0 .
\]
At the fixed index $s=\frac{n^j-1}{4}$, the factor $[4s+1]_\zeta=[n^j]_\zeta$
vanishes. Thus the difference of the two middle summands is already
$O(t^5)$, because $u_s(q(t))=O(t)$ and $R_s(t)-1=O(t^4)$.
There are only $\frac{n^j+1}{2}$ summands. Adding the differences and using
the product evaluation \eqref{lem33ins:whipple} gives 
\begin{align}\label{S_C_transfer}
S_{j,d}(q(t))=C_0(t)+O(t^5).
\end{align}

Put
\[
\psi_{n^j}(b;q)=\frac{(bq^2,q^2/b;q^4)_{\frac{n^j-1}{4}}}{(bq^4,q^4/b;q^4)_{\frac{n^j-1}{4}}},
\qquad M_{n^j}(q)=\psi_{n^j}(1;q).
\]
The right-hand side of \eqref{lem33ins:whipple} is $C_0(t)=[n^j]_q\psi_E(e^{\mathrm{i}t};q)$.
For a factor with $x=q^{2a}$, the elementary identity
\[
\frac{(1-xe^y)(1-xe^{-y})}{(1-x)^2}
=1-\frac{x}{(1-x)^2}\bigl(e^y+e^{-y}-2\bigr)
=1-\frac{x}{(1-x)^2}y^2+O(y^4)
\]
applies uniformly for $q$ near $\zeta$. The numerator of $\psi_E$
uses odd $a$ between $1$ and $\frac{n^j-1}{2}$ and the denominator uses even $a$.
Multiplying the expansions and setting $y=\mathrm{i}t$ yields
\[
\frac{\psi_{n^j}(e^{\mathrm{i}t};q)}{M_{n^j}(q)}
=1+t^2\sum_{a=1}^{\frac{n^j-1}{2}}(-1)^{a+1}\frac{q^{2a}}{(1-q^{2a})^2}+O(t^4).
\]
Since $(1-e^t)^2/e^t=e^t+e^{-t}-2=t^2+O(t^4)$ and
$[n^j]_q=(1-e^t)/(1-q)=O(t)$, multiplication by $[n^j]_q M_{n^j}(q)$ gives
\[
C_0(t)=[n^j]_qM_{n^j}(q)\left(1+\frac{(1-e^t)^2}{e^t}\sum_{a=1}^{\frac{n^j-1}{2}}(-1)^{a+1}\frac{q^{2a}}{(1-q^{2a})^2}\right)+O(t^5).
\]
Combining this estimate with \eqref{S_C_transfer} yields
$$S_{j,d}(q(t))=[n^j]_qM_{n^j}(q)\left(1+\frac{(1-q^{n^j})^2}{q^{n^j}}\sum_{a=1}^{\frac{n^j-1}{2}}(-1)^{a+1}\frac{q^{2a}}{(1-q^{2a})^2}\right)+O(t^5),$$
as asserted.

\end{proof}

For an integer $L\geq0$ and $0\leq s\leq \frac{n^j-1}{2}$, 
splitting each finite product at $Ln^j$ gives
\begin{equation}\label{eq:V}
	V_{L,s}(t):=\frac{u_{Ln^j+s}(q(t))}{u_{Ln^j}(q(t))}
	=\frac{1-q^{4Ln^j+4s+1}}{1-q^{4Ln^j+1}}
	\frac{(q^{2Ln^j+1};q^2)_s^5(-q^{2Ln^j+1};q^2)_s}{(q^{2Ln^j+2};q^2)_s^5(-q^{2Ln^j+2};q^2)_s}(-q)^s.
\end{equation}
For non-integral $L$, the right-hand side of \eqref{eq:V} is taken as the
definition of $V_{L,s}(t).$  Let
\[
S_L(t):=\sum_{s=0}^{\frac{n^j-1}{2}}V_{L,s}(t).
\]

Define the terminating $q$--Watson summand by
\begin{align}\label{eq:Jterm}
	J_{L,s}(t):={}&\frac{1-q^{4Ln^j+4s+1}}{1-q^{4Ln^j+1}}(-q)^s\notag\\
	&\times\frac{(qe^{4Lt},q,qe^{2Lt},qe^{-t},qe^{(4L+1)t},-qe^{2Lt};q^2)_s}
	{(q^2,q^2e^{4Lt},q^2e^{2Lt},q^2e^{(4L+1)t},q^2e^{-t},-q^2e^{2Lt};q^2)_s},
\end{align}
and set $J_L(t)=\sum_{s=0}^{\frac{n^j-1}{2}}J_{L,s}(t)$.  Terminating $q$--Watson
summation (see \cite{GasperRahman}) gives
\begin{equation}\label{eq:Jproduct}
	J_L(t)=\frac{(q^3e^{4Lt};q^2)_{\frac{n^j-1}{2}}}{(q;q^2)_{\frac{n^j-1}{2}}}
	\left\{\frac{(q^2;q^4)_{\frac{n^j-1}{4}}}{(q^4e^{4Lt};q^4)_{\frac{n^j-1}{4}}}\right\}^{\!2},
	\qquad J_0(t)=[n^j]_qM_{n^j}(q).
\end{equation}

The five positive Watson parameters have, relative to the five positive
$P$-factors in \eqref{eq:V}, the deviations
\begin{equation}\label{eq:deviations}
	2L,\quad -2L,\quad 0,\quad -(2L+1),\quad 2L+1.
\end{equation}
Their first and third power sums vanish and their second power sum is
$(4L+1)^2+1$.  Hence the two special values
\begin{equation}\label{eq:anchors}
	L_+=\frac{-1+\mathrm{i}}{4},\qquad L_-=\frac{-1-\mathrm{i}}{4}
\end{equation}
make the first three power sums zero; the fourth power sum is $-1$.

\begin{lemma}\label{lem:Watson-anchors}
	For $\epsilon\in\{+,-\}$,
	\begin{equation}\label{eq:Watson-anchor}
		S_{L_\epsilon}(t)=J_{L_\epsilon}(t)+O(t^5).
	\end{equation}
\end{lemma}

\begin{proof}
		The logarithmic Taylor expansion with the deviations in
	\eqref{eq:deviations} gives
	\begin{equation}\label{lem33ins:watson-fourth}
		J_{L_{\epsilon},s}(t)-V_{L_{\epsilon},s}(t)
		=
		-\frac{p_4}{24}V_{L_{\epsilon},s}(0)\mathcal K_s\,t^4+O(t^5),
	\end{equation}
	where
	\[
	\mathcal K_s=
	\sum_{\nu=0}^{s-1}
	\left\{K_4(\zeta^{1+2\nu})-K_4(\zeta^{2+2\nu})\right\}.
	\]

For $0\leq s\leq \frac{n^j-1}{2}$, division of the defining formula for $V_{L,\frac{n^j-1}{2}-s}$ by
the one for $V_{L,\frac{n^j-1}{2}}$ gives
\begin{align}
	\frac{V_{L,\frac{n^j-1}{2}-s}(t)}{V_{L,\frac{n^j-1}{2}}(t)}
	={}&\frac{1-q^{4Ln^j+4(\frac{n^j-1}{2}-s)+1}}{1-q^{4Ln^j+2n^j-1}}
	\frac{(q^{2Ln^j+2(\frac{n^j-1}{2}-s+1)};q^2)_s^5(-q^{2Ln^j+2(\frac{n^j-1}{2}-s+1)};q^2)_s}
	{(q^{2Ln^j+2(\frac{n^j-1}{2}-s)+1};q^2)_s^5(-q^{2Ln^j+2(\frac{n^j-1}{2}-s)+1};q^2)_s}(-q)^{-s}.
	\label{eq:V-tail-quotient}
\end{align}
Indeed, this is just the tail-factorization
\[
(a;q^2)_{\frac{n^j-1}{2}}=(a;q^2)_{\frac{n^j-1}{2}-s}(aq^{n^j-1-2s};q^2)_s
\]
applied separately to every finite $q$-Pochhammer symbol.
By a straightforward calculation, we obtain
	\begin{equation}\label{eq:V-reversal}
		V_{L,\frac{n^j-1}{2}-s}(t)=V_{L,\frac{n^j-1}{2}}(t)V_{-L-\tfrac12,s}(t).
	\end{equation}
	At $t=0$, all powers of $e^t$ are one, and therefore
	\[
	V_{L',s}(0)=V_{L,s}(0),\qquad V_{L,\frac{n^j-1}{2}}(0)=-1.
	\]
	Thus $V_{L,\frac{n^j-1}{2}-s}(0)=-V_{L,s}(0)$, whereas
	$\mathcal K_{\frac{n^j-1}{2}-s}=\mathcal K_s$ by \eqref{K_reversing}.  The
	fourth-order terms cancel pairwise.  The middle term vanishes because it
	contains $[n^j]_\zeta$, and finite summation proves \eqref{eq:Watson-anchor}.
\end{proof}

For integral $L\geq0$, define
\begin{equation}\label{W_L_t}
W_L(t):=\frac{u_{LE}(q(t))}{u_L(e^t)}.
\end{equation}
The root-one factors have to be cancelled before any Taylor expansion.  This
gives
\begin{equation}\label{eq:head-factor}
	W_L(t)=
	\frac{1-qe^{4Lt}}{1-q}\frac{1-e^t}{1-e^{(4L+1)t}}N_L,
\end{equation}
where every factor of
\begin{align}\label{N_L_define}
N_L=Z_L(q)^4Z_L(q^2),\qquad
Z_L(x)=\prod_{v=0}^{L-1}
\frac{\displaystyle\prod_{\substack{0\leq a<n^j\\a\ne \frac{n^j-1}{2}}}
	(1-x^{2vn^j+2a+1})}
{\displaystyle\prod_{a=0}^{n^j-2}(1-x^{2vn^j+2a+2})}
\end{align}
is nonzero at $t=0$.  Combining \eqref{eq:head-factor} with
\eqref{eq:Jproduct}, all zero factors cancel in
\begin{equation}\label{eq:unit-product}
	U_L=\frac{W_LJ_L}{J_0}
	=N_L\prod_{\substack{1\le p<E\\p\ \mathrm{odd}}}
	\frac{1-q^pe^{4Lt}}{1-q^p}
	\prod_{v=1}^{m}\left(\frac{1-q^{4v}}{1-q^{4v}e^{4Lt}}\right)^2.
\end{equation}
Consequently,
\begin{equation}\label{repair:head-constant}
	N_L(0)=1,\qquad W_L(0)=\frac1{4L+1}.
\end{equation}
We shall therefore construct a finite-order continuation of the normalized
factor $(4L+1)W_L$, rather than a coefficientwise polynomial continuation
of $W_L$ itself.

\begin{lemma}\label{lem:unit-anchor}
	For $\epsilon\in\{+,-\}$,
	\begin{equation}\label{eq:unit-anchor}
		U_{L_\epsilon}(t)=
		\frac{(q^2e^{\mathrm{i}t},q^2e^{-\mathrm{i}t};q^4)_{\frac{n^j-1}{4}}}{(q^4e^{\mathrm{i}t},q^4e^{-\mathrm{i}t};q^4)_{\frac{n^j-1}{4}}}
		\frac{(q^4;q^4)_{\frac{n^j-1}{4}}^2}{(q^2;q^4)_{\frac{n^j-1}{4}}^2}+O(t^4)
		=\frac{C_0(t)}{J_0(t)}+O(t^4).
	\end{equation}
\end{lemma}

\begin{proof}
	For $\xi\ne1$, define
	\[
	\Lambda_\nu(\xi):=
	\left.\frac{d^\nu}{dy^\nu}\log(1-\xi e^y)\right|_{y=0}.
	\]
	Thus, for every complex number $\lambda$ and for $t$ sufficiently close to
	$0$,
	\begin{equation}\label{eq:detailed-log-expansion}
		\log(1-\xi e^{\lambda t})
		=\log(1-\xi)+\sum_{\nu\ge1}
		\frac{\Lambda_\nu(\xi)}{\nu!}\lambda^\nu t^\nu.
	\end{equation}
	In particular, a factor $1-q^ae^{bt}$ has root value $\zeta^a$ and slope
	$a/n^j+b$, since
	\[
	1-q^ae^{bt}=1-\zeta^a e^{(a/n^j+b)t}.
	\]
	
	Fix $1\le r<E$, and put
	\[
	x=\frac rE,\qquad
	\tau=\begin{cases}
		0,& r\ \text{even},\\
		1,& r\ \text{odd}.
	\end{cases}
	\]
	We now collect all factors whose root value is $\zeta^r$.  Recall that
	\[
	Z_L(x):=
	\prod_{j=0}^{L-1}
	\frac{\displaystyle\prod_{\substack{0\le a<n^j\\a\ne \frac{n^j-1}{2}}}
		(1-x^{2jn^j+2a+1})}
	{\displaystyle\prod_{a=0}^{n^j-2}(1-x^{2jn^j+2a+2})}.
	\]
	
	First consider one copy of $Z_L(q)$.  If $r=2s$ is even
	($1\le s\le2m$), then the congruences
	\[
	2a+1\equiv r\pmod E,\qquad 2a+2\equiv r\pmod E
	\]
	have, in the numerator and denominator ranges defining $Z_L$, respectively,
	the solutions
	\[
	a=2m+s,\qquad a=s-1.
	\]
	Consequently, the two relevant exponents are
	\[
	2jE+2(2m+s)+1=(2j+1)E+r,
	\qquad
	2jE+2(s-1)+2=2jE+r.
	\]
	Their slopes are therefore $x+2j+1$ and $x+2j$, respectively.
	
	If $r=2s+1$ is odd ($0\le s\le2m-1$), the corresponding solutions are
	\[
	a=s\quad\text{in the numerator},
	\qquad a=2m+s\quad\text{in the denominator},
	\]
	and the relevant exponents are $2jE+r$ and $(2j+1)E+r$.  Thus the
	numerator and denominator are interchanged relative to the even case.  Both
	cases are summarized by
	\begin{align}
		\left.\log Z_L(q)\right|_{\zeta^r}
		={}&(-1)^r\sum_{j=0}^{L-1}
		\bigl[\log(1-\zeta^r e^{(x+2j+1)t})\notag\\
		&\hspace{40mm}-\log(1-\zeta^r e^{(x+2j)t})\bigr].
		\label{eq:detailed-Zq-log}
	\end{align}
	Indeed, $(-1)^r=1$ for even $r$, whereas $(-1)^r=-1$ reverses the
	displayed difference for odd $r$.
	
	Applying \eqref{eq:detailed-log-expansion} to the two logarithms in each
	summand gives the actual Taylor computation
	\begin{align*}
		&\log(1-\zeta^r e^{(x+2j+1)t})
		-\log(1-\zeta^r e^{(x+2j)t})\\
		&\qquad=
		\sum_{\nu\ge1}\frac{\Lambda_\nu(\zeta^r)}{\nu!}
		\bigl((x+2j+1)^\nu-(x+2j)^\nu\bigr)t^\nu.
	\end{align*}
	The constant terms cancel.  Hence
	\begin{align}
		\left.\log Z_L(q)\right|_{\zeta^r}
		={}&\sum_{\nu\ge1}\frac{\Lambda_\nu(\zeta^r)}{\nu!}
		(-1)^r\sum_{j=0}^{L-1}
		\bigl((x+2j+1)^\nu-(x+2j)^\nu\bigr)t^\nu.
		\label{eq:detailed-Zq-taylor}
	\end{align}
	Define $P_\nu$ by
	\begin{equation}\label{eq:detailed-P-definition}
		LP_\nu(y):=\sum_{j=0}^{L-1}
		\bigl((y+2j+1)^\nu-(y+2j)^\nu\bigr).
	\end{equation}
	Thus one copy of $Z_L(q)$ contributes $(-1)^rLP_\nu(x)$ to the
	coefficient of $\Lambda_\nu(\zeta^r)$.
	
	For completeness, the first three polynomials follow directly from finite
	sums.  With $u_j=y+2j$,
	\begin{align*}
		LP_1(y)&=\sum_{j=0}^{L-1}\bigl((u_j+1)-u_j\bigr)=L,\\
		LP_2(y)&=\sum_{j=0}^{L-1}(2y+4j+1)
		=L(2L+2y-1),\\
		LP_3(y)&=\sum_{j=0}^{L-1}(3u_j^2+3u_j+1)\\
		&=L\bigl(4L^2+(6y-3)L+3y^2-3y\bigr),
	\end{align*}
	where $\sum_{j=0}^{L-1}j=L(L-1)/2$ and
	$\sum_{j=0}^{L-1}j^2=L(L-1)(2L-1)/6$ were used.  Hence
	\[
	P_1(y)=1,\qquad P_2(y)=2L+2y-1,
	\qquad P_3(y)=4L^2+(6y-3)L+3y^2-3y.
	\]
	Since $Z_L(q)^4$ consists of four identical copies, its total contribution is
	\begin{equation}\label{eq:detailed-first-term}
		4(-1)^rLP_\nu(x).
	\end{equation}

	Let
	\[
	q^2=\zeta^2 e^{2t/E}.
	\]
	To obtain the root value $\zeta^r$, choose the unique integer $r'$ with
	$1\le r'<E$ satisfying $2r'\equiv r\pmod E$.  It is
	\[
	r'=\frac{r+\tau E}{2},\qquad
	y=\frac{r'}E=\frac{x+\tau}{2}.
	\]
	The calculation leading to \eqref{eq:detailed-Zq-log}, now with
	$(\zeta,r,t,x)$ replaced by $(\zeta^2,r',t',y)$, yields
	\begin{align}
		\left.\log Z_L(q^2)\right|_{\zeta^r}
		={}&(-1)^{r'}\sum_{j=0}^{L-1}
		\bigl[\log(1-\zeta^r e^{2(y+2j+1)t})\notag\\
		&\hspace{40mm}-\log(1-\zeta^r e^{2(y+2j)t})\bigr].
		\label{eq:detailed-Zq2-log}
	\end{align}
	The Taylor expansion of one difference in \eqref{eq:detailed-Zq2-log} is
	\begin{align*}
		&\log(1-\zeta^r e^{2(y+2j+1)t})
		-\log(1-\zeta^r e^{2(y+2j)t})\\
		&\quad=\sum_{\nu\ge1}\frac{\Lambda_\nu(\zeta^r)}{\nu!}
		\left([2(y+2j+1)]^\nu-[2(y+2j)]^\nu\right)t^\nu\\
		&\quad=\sum_{\nu\ge1}\frac{\Lambda_\nu(\zeta^r)}{\nu!}\,2^\nu
		\bigl((y+2j+1)^\nu-(y+2j)^\nu\bigr)t^\nu.
	\end{align*}
	It follows from \eqref{eq:detailed-P-definition} that the coefficient of
	$\Lambda_\nu(\zeta^r)$ is
	\[
	2^\nu(-1)^{r'}LP_\nu(y).
	\]
	Moreover,
	\[
	\begin{array}{c|cccc}
		r\pmod4&0&1&2&3\\ \hline
		r'\pmod2&0&1&1&0\\
		(-1)^{r'}&1&-1&-1&1
	\end{array}
	\]
	so that $(-1)^{r'}=\varepsilon_r$.  Therefore the second contribution is
	\begin{equation}\label{eq:detailed-second-term}
		2^\nu\varepsilon_rLP_\nu\!\left(\frac{x+\tau}{2}\right).
	\end{equation}

	Write the remaining factor as $A(t)B(t)$, where
	\[
	A(t)=\prod_{\substack{1\le p<n^j\\p\ \mathrm{odd}}}
	\frac{1-q^pe^{4Lt}}{1-q^p},
	\qquad
	B(t)=\prod_{v=1}^{\frac{n^j-1}{4}}
	\left(\frac{1-q^{4v}}{1-q^{4v}e^{4Lt}}\right)^2.
	\]
	In $A(t)$, the root $\zeta^r$ occurs if and only if $r$ is odd,
	in which case the corresponding factor is
	\[
	\frac{1-q^re^{4Lt}}{1-q^r}
	=\frac{1-\zeta^r e^{(x+4L)t}}{1-\zeta^r e^{xt}}.
	\]
	Its logarithmic Taylor expansion is
	\begin{equation}\label{eq:detailed-A-expansion}
		\log\frac{1-\zeta^r e^{(x+4L)t}}{1-\zeta^r e^{xt}}
		=\sum_{\nu\ge1}\frac{\Lambda_\nu(\zeta^r)}{\nu!}
		\bigl((x+4L)^\nu-x^\nu\bigr)t^\nu.
	\end{equation}
	
	In $B(t)$, the powers $4v$ are exactly $4,8,\ldots,n^j-1$.
	Thus $\zeta^r$ occurs precisely for $r\equiv0\pmod4$, and then the
	relevant factor is
	\[
	\left(\frac{1-\zeta^r e^{xt}}
	{1-\zeta^r e^{(x+4L)t}}\right)^2.
	\]
	Therefore
	\begin{equation}\label{eq:detailed-B-expansion}
		2\log\frac{1-\zeta^r e^{xt}}
		{1-\zeta^r e^{(x+4L)t}}
		=-2\sum_{\nu\ge1}\frac{\Lambda_\nu(\zeta^r)}{\nu!}
		\bigl((x+4L)^\nu-x^\nu\bigr)t^\nu.
	\end{equation}
	The sign in \eqref{eq:detailed-B-expansion} is caused by the reversed
	numerator--denominator order, while the coefficient $-2$ also records the
	square.  Hence the endpoint weights are
	\[
	\begin{array}{c|cccc}
		r\pmod4&0&1&2&3\\ \hline
		\chi_r&-2&1&0&1,
	\end{array}
	\]
	and the third contribution is
	\begin{equation}\label{eq:detailed-third-term}
		\chi_r\bigl((x+4L)^\nu-x^\nu\bigr).
	\end{equation}
	
	Combining \eqref{eq:detailed-first-term}, \eqref{eq:detailed-second-term},
	and \eqref{eq:detailed-third-term}, we obtain
	\begin{align}\label{eq:Dnu}
		D_\nu=4(-1)^rLP_\nu(x)
		+2^\nu\varepsilon_rLP_\nu\!\left(\frac{x+\tau}{2}\right)
		+\chi_r\bigl((x+4L)^\nu-x^\nu\bigr),
	\end{align}
	which is the coefficient of $\Lambda_\nu(\zeta^r)$.

	For reference, the first two coefficients obtained from \eqref{eq:Dnu} are
	\[
	\begin{array}{c|cc}
		r\pmod4&D_1&D_2\\ \hline
		0&-2L&-4L(4L+x+2)\\
		1&-2L&-4L(x-1)\\
		2& 2L& 4Lx\\
		3& 2L& 4L(4L+x+1).
	\end{array}
	\]
	The same direct expansion of \eqref{eq:Dnu} for $\nu=3$ is used below;
	writing it in the compact form \eqref{eq:Dnu} avoids four unilluminating
	cubic polynomials.

	Fix $1\le r<n^j$.  Since $\zeta^{n^j}=1$,
	\[
	\zeta^{n^j-r}=\zeta^{-r}.
	\]
	As $n^j$ is odd, exactly one of $r$ and $n^j-r$ is even.  We therefore
	use the even member as the representative of the pair.  Thus
	\[
	r\equiv0\pmod4\quad\text{or}\quad r\equiv2\pmod4,
	\qquad
	x'=\frac{n^j-r}{n^j}=1-x.
	\]
	In particular, $r\equiv0\pmod4$ is paired with $n^j-r\equiv1\pmod4$,
	whereas $r\equiv2\pmod4$ is paired with $E-r\equiv3\pmod4$.
	
	For $\zeta^{r}\ne1$, write
	\[
	\Lambda_\nu(\xi)=
	\left.\frac{d^\nu}{dy^\nu}\log(1-\xi e^y)\right|_{y=0}.
	\]
	The elementary factorization
	\[
	1-\xi^{-1}e^y=-\zeta^{-r}e^y(1-\zeta^{r} e^{-y})
	\]
	gives, after taking a local logarithm and differentiating at $y=0$,
	\begin{equation}\label{eq:root-pair-reflection}
		\Lambda_1(\zeta^{-r})=1-\Lambda_1(\zeta^{r}),
		\qquad
		\Lambda_\nu(\zeta^{-r})=(-1)^\nu\Lambda_\nu(\zeta^{r})\quad(\nu\ge2).
	\end{equation}
	Consequently,
	\[
	\Lambda_2(\zeta^{-r})=\Lambda_2(\zeta^{r}),
	\qquad
	\Lambda_3(\zeta^{-r})=-\Lambda_3(\zeta^{r}).
	\]
	
	For reference, the first two coefficient rows are
	\begin{equation}\label{eq:root-pair-D12}
		\begin{array}{c|cccc}
			r\pmod4&0&1&2&3\\ \hline
			D_1(r)&-2L&-2L&2L&2L\\[2pt]
			D_2(r)&-4L(4L+x+2)&-4L(x-1)&4Lx&4L(4L+x+1).
		\end{array}
	\end{equation}
	At either special value $L=L_\pm$, we have
	\begin{equation}\label{eq:root-pair-L-relation}
		(4L+1)^2=-1,
		\qquad
		8L^2+4L+1=0,
		\qquad
		L(2L+1)=-\frac14.
	\end{equation}
	
	The first-order contribution of the pair is not the sum of the two
	coefficients.  By \eqref{eq:root-pair-reflection},
	\begin{align*}
		&D_1(r)\Lambda_1(\zeta^{r})+D_1(E-r)\Lambda_1(\zeta^{-r})\\
		&\qquad=\left(D_1(r)-D_1(n^j-r)\right)\Lambda_1(\zeta^{r})+D_1(n^j-r).
	\end{align*}
	The nonconstant paired coefficient is zero in both cases:
	\[
	(-2L)-(-2L)=0\quad(r\equiv0\bmod4),
	\qquad
	(2L)-(2L)=0\quad(r\equiv2\bmod4).
	\]
	The remaining term $D_1(n^j-r)$ is the constant correction.
	
	For the second order, the coefficients add.  If $r\equiv0\pmod4$, then
	\begin{align*}
		D_2(r)+D_2(n^j-r)
		&=-4L(4L+x+2)-4L\bigl((1-x)-1\bigr)\\
		&=-4L(4L+x+2)+4Lx\\
		&=-8L(2L+1)=2.
	\end{align*}
	If $r\equiv2\pmod4$, then
	\begin{align*}
		D_2(r)+D_2(n^j-r)
		&=4Lx+4L\bigl(4L+(1-x)+1\bigr)\\
		&=8L(2L+1)=-2.
	\end{align*}
	
	For the third order, the coefficients subtract.  Put
	\[
	P_3(y)=4L^2+(6y-3)L+3y^2-3y.
	\]
	For $r\equiv0\pmod4$, the coefficient formula gives
	\begin{align*}
		D_3(r)
		&=4LP_3(x)+8LP_3(x/2)-2\bigl((x+4L)^3-x^3\bigr)\\
		&=-80L^3-(48x+36)L^2-6Lx^2-24Lx,
	\end{align*}
	whereas the paired index satisfies $n^j-r\equiv1\pmod4$ and yields
	\begin{align*}
		D_3(n^j-r)
		={}&-4LP_3(1-x)-8LP_3\!\left(1-\frac{x}{2}\right)\\
		&+\bigl((1-x+4L)^3-(1-x)^3\bigr)\\
		={}&16L^3+12L^2-6Lx^2+12L.
	\end{align*}
	Hence
	\begin{align*}
		D_3(r)-D_3(n^j-r)
		&=-12L(8L^2+4L+1)-24L(2L+1)x=6x.
	\end{align*}
	Similarly, for $r\equiv2\pmod4$,
	\begin{align*}
		D_3(r)&=4LP_3(x)-8LP_3(x/2)
		=-16L^3+12L^2+6Lx^2,\\
		D_3(n^j-r)
		={}&-4LP_3(1-x)+8LP_3\!\left(1-\frac{x}{2}\right)\\
		&+\bigl((1-x+4L)^3-(1-x)^3\bigr)\\
		={}&80L^3+(60-48x)L^2+6Lx^2-24Lx+12L,
	\end{align*}
	and therefore
	\begin{align*}
		D_3(r)-D_3(n^j-r)
		&=-12L(8L^2+4L+1)+24L(2L+1)x=-6x.
	\end{align*}
	We have thus obtained
	\begin{equation}\label{eq:root-pair-moments}
		\begin{array}{c|cc}
			r\pmod4&\text{second paired moment}&\text{third paired moment}\\ \hline
			0&2&6x\\
			2&-2&-6x.
		\end{array}
	\end{equation}
	
	Finally, the corresponding contribution of $\dfrac{C_0(t)}{J_0(t)}$ is
	\[
	\kappa_r\bigl((x+i)^\nu+(x-i)^\nu-2x^\nu\bigr),
	\qquad
	\kappa_r=
	\begin{cases}
		-1,&r\equiv0\pmod4,\\
		0,&r\equiv1\pmod4,\\
		1,&r\equiv2\pmod4,\\
		0,&r\equiv3\pmod4.
	\end{cases}
	\]
	Indeed,
	\begin{align*}
		(x+i)+(x-i)-2x&=0,\\
		(x+i)^2+(x-i)^2-2x^2&=-2,\\
		(x+i)^3+(x-i)^3-2x^3&=-6x.
	\end{align*}
	After multiplication by $\kappa_r$, these values are respectively
	\[
	\begin{array}{c|ccc}
		r\pmod4&\nu=1&\nu=2&\nu=3\\ \hline
		0&0&2&6x\\
		2&0&-2&-6x,
	\end{array}
	\]
	which agrees exactly with \eqref{eq:root-pair-moments}.  Thus the original
	product and the target product have the same paired contributions through
	degree three.

\end{proof}

\begin{lemma}[Fifth-order quartic block transfer]\label{lem33ins:block-transfer}
	For every integer $L\geq0$,
	\begin{equation}\label{lem33ins:one-block}
		\sum_{s=0}^{\frac{n^j-1}{2}}u_{Ln^j+s}(q(t))
		=u_L(e^t)\sum_{s=0}^{n^j-1}u_s(q)+O(t^5).
	\end{equation}
	Equivalently,
	\begin{equation}\label{lem33ins:full-block}
		\sum_{s=0}^{n^j-1}u_{Ln^j+s}(q)
		\equiv u_L(q^{n^j})\sum_{s=0}^{n^j-1}u_s(q)
		\pmod{\Phi_{n^j}(q)^5}.
	\end{equation}
\end{lemma}

\begin{proof}

For integers $L\ge0$ and $0\le s\le \frac{n^j-1}{2}$, finite-product splitting gives the exact identities
\begin{equation}\label{repair:block-identity}
	V_{L,s}(t)=\frac{u_{Ln^j+s}(q(t))}{u_{Ln^j}(q(t))},\qquad
	\sum_{s=0}^h u_{Ln^j+s}(q(t))
	=u_L(e^t)W_L(t)\mathcal S_L(t).
\end{equation}

We use the following previously established inputs. The short-block
comparison is
\begin{equation}\label{repair:short-block-input}
	S_{0}(t)=C_0(t)+O(t^5),\qquad
	C_0(t)=[n^j]_q
	\frac{(q^2e^{it},q^2e^{-it};q^4)_{\frac{n^j-1}{4}}}{(q^4e^{it},q^4e^{-it};q^4)_{\frac{n^j-1}{4}}}.
\end{equation}
We also use the fixed-length reversal identity
\begin{equation}\label{repair:V-reversal-input}
	V_{L,\frac{n^j-1}{2}-s}(t)=V_{L,\frac{n^j-1}{2}}(t)V_{-L-1/2,s}(t)
	\qquad(0\le s\le \frac{n^j-1}{2}).
\end{equation}
We shall now prove that
\begin{equation}\label{repair:Watson-inputs}
	\widehat W_{L_\epsilon}(t)S_{L_\epsilon}(t)
	=C_0(t)+O(t^5),
\end{equation}
where $\widehat W_L$ is the finite-order factor constructed in
\eqref{repair:W-hat-definition} below. Thus the parameter comparisons are
used with a specified continuation: their nonzero-product Taylor
coefficients are those in \eqref{repair:n-coefficients}. The argument
that follows establishes the block transfer from
\eqref{repair:short-block-input}, \eqref{repair:V-reversal-input}, and
\eqref{repair:Watson-inputs}.

The product defining $C_0$ has a simple zero at $t=0$. To see this, set
\[
M_{n^j}(\zeta)=
\left\{\frac{(\zeta^2;\zeta^4)_m}
{(\zeta^4;\zeta^4)_m}\right\}^2.
\]
All exponents occurring in this quotient lie strictly between $0$ and
$n^j$, so $M_{n^j}(\zeta)\ne0$. Moreover,
\[
[n^j]_q=\frac{1-e^t}{1-\zeta e^{t/n^j}}
=\frac{t}{\zeta-1}+O(t^2).
\]
Hence
\begin{equation}\label{repair:C0-simple-zero}
	C_0(t)=tD(t),\qquad
	D(0)=\frac{M_{n^j}(\zeta)}{\zeta-1}\ne0.
\end{equation}

For $z\ne1$, define
\[
\Lambda_\nu(z)=
\left.\frac{d^\nu}{dy^\nu}
\log\frac{1-ze^y}{1-z}\right|_{y=0}.
\]
The logarithm is taken locally at a quotient with constant term $1$.
Explicitly,
\begin{equation}\label{repair:Lambda-functions}
	\Lambda_1(z)=-\frac{z}{1-z},\qquad
	\Lambda_2(z)=-\frac{z}{(1-z)^2},\qquad
	\Lambda_3(z)=-\frac{z(1+z)}{(1-z)^3}.
\end{equation}
For $1\le r<E$, put
\[
x_r=\frac rE,\qquad
\tau_r=\begin{cases}0,&r\text{ even},\\1,&r\text{ odd},\end{cases}
\qquad
\varepsilon_r=
\begin{cases}
	1,&r\equiv0,3\pmod4,\\
	-1,&r\equiv1,2\pmod4.
\end{cases}
\]
Arguing as in the proof of Lemma~\ref{lem:unit-anchor} and using \eqref{eq:detailed-log-expansion},
\eqref{eq:detailed-first-term} and \eqref{eq:detailed-second-term}, we obtain, for integral $L\ge0$,
\[
\log N_L(t)=\sum_{\nu=1}^3\frac{n_\nu(L)}{\nu!}t^\nu+O(t^4),
\]
where
\begin{equation}\label{repair:n-coefficients}
	n_\nu(L)=
	\sum_{r=1}^{E-1}\Lambda_\nu(\zeta^r)
	\left[
	4(-1)^rLP_\nu(x)
	+2^\nu\varepsilon_r
	LP_\nu(\frac{x_r+\tau_r}{2})
	\right].
\end{equation}

The sums in \eqref{repair:n-coefficients} have fixed length, and thus
define polynomials in arbitrary complex $L$, with $\deg n_\nu\le\nu$.
Define
\begin{equation}\label{repair:N-hat}
	\widehat N_L(t)=
	\exp\left(n_1(L)t+\frac{n_2(L)}2t^2+\frac{n_3(L)}6t^3\right).
\end{equation}
For every integer $L\ge0$, this construction satisfies
\begin{equation}\label{repair:N-approximation}
	\widehat N_L(t)=N_L(t)+O(t^4).
\end{equation}
Only a finite-order agreement is asserted or needed. Expanding the
exponential gives
\begin{equation}\label{repair:N-hat-01}
	\widehat N_L(t)
	=1+n_1t+\frac{n_2+n_1^2}{2}t^2
	+\frac{n_3+3n_1n_2+n_1^3}{6}t^3+O(t^4).
\end{equation}
Its coefficient of $t^\nu$ therefore has degree at most $\nu$ in $L$
for $0\le\nu\le3$.

Set $a=4L+1$ and define
\[
A_L(t)=\frac{1-qe^{4Lt}}{1-q},\qquad
B_L(t)=a\frac{1-e^t}{1-e^{at}}
=\frac{e^t-1}{t}\frac{at}{e^{at}-1},
\]
with removable singularities filled in. In particular, $B_L$ is
well-defined at $a=0$, and $B_L(0)=1$.
Now put
\begin{equation}\label{repair:W-tilde-definition}
	\widetilde W_L(t)=A_L(t)B_L(t)\widehat N_L(t).
\end{equation}
This notation denotes the constructed finite-order approximation.
For the original integral blocks,
\begin{equation}\label{repair:W-approximation}
	\widetilde W_L(t)=(4L+1)W_L(t)+O(t^4).
\end{equation}

Since
\[
A_L(t)=\frac{1-\zeta e^{(4L+1/E)t}}{1-\zeta e^{t/E}},
\]
its denominator has a nonzero constant term independent of $L$, and
its coefficient of $t^\nu$ has degree at most $\nu$ in $L$.
Furthermore,
\begin{equation}\label{repair:B-expansion}
	B_L(t)=1-2Lt+\frac{4L^2-L}{3}t^2
	+\frac{2L^2}{3}t^3+O(t^4).
\end{equation}
Combining these facts with \eqref{repair:N-hat}, and observing that
degrees add when coefficients are multiplied, we obtain
\begin{equation}\label{repair:W-degree}
	\widetilde W_L(t)=\sum_{\nu=0}^3b_\nu(L)t^\nu+O(t^4),
	\qquad \deg b_\nu\le\nu,\qquad b_0=1.
\end{equation}

We next determine how the Taylor coefficients of
$\mathcal S_L(t)$ depend on $L$.  Write 
$q=q(t)=\zeta e^{t/n^j}$, where $\zeta$ is a primitive $n^j$th root of unity.
For the block sum in \eqref{repair:block-identity}, we use the
finite-product expression for $V_{L,s}(t)$ in \eqref{eq:V}.
Since $q^{n^j}=e^t$, the shifts $q^{2Ln^j}$ and $q^{4Ln^j}$ are $e^{2Lt}$
and $e^{4Lt}$, respectively, when $L$ is a nonnegative integer.
For arbitrary complex $L$, we use these exponentials to define the
shifted factors.  Thus, for $0\le s\le h$,
\[
\begin{aligned}
	V_{L,s}(t)
	&=(-q)^s\frac{1-q^{4s+1}e^{4Lt}}{1-qe^{4Lt}}\\
	&\quad{}\times
	\prod_{r=1}^{s}
	\left(\frac{1-q^{2r-1}e^{2Lt}}{1-q^{2r}e^{2Lt}}\right)^{\!5}
	\frac{1+q^{2r-1}e^{2Lt}}{1+q^{2r}e^{2Lt}} .
\end{aligned}
\]
Here and below an empty product is understood to be $1$.

We first verify that all the denominator factors are nonzero at
$t=0$.  Since $q(0)=\zeta$ and $e^{2L\cdot 0}=e^{4L\cdot 0}=1$,
their constant terms are
\[
1-\zeta,\qquad
1-\zeta^{2r},\qquad
1+\zeta^{2r}\qquad (1\le r\le s),
\]
all of which are independent of $L$.  The first two are nonzero
because $\zeta$ has order $n^j>1$ and $2\le 2r\le 2s\le n^j-1$.
If $\zeta^{2r}=-1$, then raising both sides to the $n^j$th power
would give $1=(-1)^{n^j}=-1$, since $n^j$ is odd.  Hence
$1+\zeta^{2r}\ne0$ as well.  It follows that, for each fixed $L$,
every summand is analytic in a neighborhood of $t=0$.

We now show that the coefficient of $t^k$ in each summand is a
polynomial in $L$ of degree at most $k$.  For integers $b$ and $c$, we have
\[
q^b e^{cLt}=\zeta^b e^{(cL+b/n^j)t}.
\]
Thus each numerator or denominator factor has the form
$1+\varepsilon\zeta^b e^{(cL+b/n^j)t}$, where
$\varepsilon\in\{1,-1\}$, $\zeta^b$, $c$, and $b/n^j$
are independent of $L$.  Expanding the exponential gives
\[
1+\varepsilon\zeta^b e^{(cL+b/n^j)t}
=1+\varepsilon\zeta^b
+\sum_{k=1}^{\infty}
\frac{\varepsilon\zeta^b(cL+b/n^j)^k}{k!}\,t^k .
\]
By the binomial theorem, the coefficient of $t^k$ has degree at most
$k$ in $L$.  The prefactor $(-q)^s=(-\zeta)^s e^{st/n^j}$ also has
this property, since all its Taylor coefficients are independent of $L$.

To see that the same degree bound holds upon taking reciprocals,
let
\[
D_L(t)=\sum_{k\ge0}d_k(L)t^k,\qquad
\frac{1}{D_L(t)}=\sum_{k\ge0}e_k(L)t^k,
\]
where $d_k(L)$ is a polynomial in $L$ of degree at most $k$ for
each $k\ge0$, and $d_0$ is a nonzero constant independent of $L$.
Multiplying the two series and comparing coefficients in
\[
1=\sum_{k\ge0}
\left(\sum_{i=0}^k d_i(L)e_{k-i}(L)\right)t^k
\]
gives $d_0e_0=1$ and, for $k\ge1$,
\[
d_0e_k(L)+\sum_{i=1}^k d_i(L)e_{k-i}(L)=0.
\]
Thus
\[
e_0=d_0^{-1},\qquad
e_k(L)=-d_0^{-1}\sum_{i=1}^k d_i(L)e_{k-i}(L)
\quad(k\ge1).
\]
We proceed by induction on $k$.  The assertion holds for $k=0$
because $e_0$ is constant.  Suppose that $e_j(L)$ is a polynomial
of degree at most $j$ for every $0\le j<k$.  For $1\le i\le k$,
we have $k-i<k$, so the induction hypothesis gives
\[
\deg_L\!\bigl(d_i(L)e_{k-i}(L)\bigr)
\le \deg_L d_i(L)+\deg_L e_{k-i}(L)
\le i+(k-i)=k.
\]
The recurrence now shows that $e_k(L)$ is a polynomial of degree
at most $k$, since division by $d_0$ does not affect this bound.

The degree bound is also preserved under multiplication.  Indeed,
if $f_i(L)$ and $g_i(L)$ are polynomials of degree at most $i$
for every $i\ge0$, then the coefficient of $t^k$ in
\[
\left(\sum_{i\ge0}f_i(L)t^i\right)
\left(\sum_{j\ge0}g_j(L)t^j\right)
\]
is $\sum_{i=0}^k f_i(L)g_{k-i}(L)$.  Each term in this sum has
degree at most $i+(k-i)=k$.  Repeated application of this argument
covers all the finite products above, including the fifth powers.

It follows that, for each $0\le s\le h$, we may write
\[
V_{L,s}(t)=\sum_{k\ge0}v_{s,k}(L)t^k,
\qquad \deg_L v_{s,k}\le k.
\]
Since the upper limit $\frac{n^j-1}{2}$ is independent of $L$, the coefficient
of $t^k$ in $S_L(t)=\sum_{s=0}^{\frac{n^j-1}{2}} V_{L,s}(t)$ is the
finite sum
\[
a_k(L)=\sum_{s=0}^{\frac{n^j-1}{2}} v_{s,k}(L),
\]
which is again a polynomial in $L$ of degree at most $k$.
In particular, truncating the Taylor expansion after the term of
degree four in $t$, we obtain
\begin{equation}\label{repair:S-coefficients}
	S_L(t)=\sum_{k=0}^4 a_k(L)t^k+O(t^5),
	\qquad \deg_L a_k\le k.
\end{equation}

At $t=0$, all the exponential factors involving $L$ are equal to $1$.
Thus $V_{L,s}(0)$ is independent of $L$. By
\eqref{repair:short-block-input} and \eqref{repair:C0-simple-zero},
\begin{equation}\label{repair:S-t-zero}
	S_L(0)= S_0(0)=0,\qquad a_0(L)=0.
\end{equation}

Next consider the fixed point $L_*=-1/4$ of the reversal
$L\mapsto-L-1/2$. Since
\[
(qe^{-t/2})^2=q^2e^{-t}=q^{2-n^j}.
\]
Reversing the denominator factors gives
\[
(q^2e^{-\frac{t}{2}};q^2)_{\frac{n^j-1}{2}}
=\prod_{r=0}^{\frac{n^j-1}{2}-1}\bigl(1-(q^{1+2r}e^{-t/2})^{-1}\bigr).
\]
Using $1-z^{-1}=-z^{-1}(1-z)$, and then the analogous identity with
a plus sign, yields
\[
\frac{(qe^{-t/2};q^2)_{\frac{n^j-1}{2}}}{(q^2e^{-t/2};q^2)_{\frac{n^j-1}{2}}}
=(-1)^{\frac{n^j-1}{2}}q^{\frac{(n^j-1)^2}{4}}e^{-\frac{n^j-1}{4}t},\qquad
\frac{(-qe^{-t/2};q^2)_{\frac{n^j-1}{2}}}{(-q^2e^{-t/2};q^2)_{\frac{n^j-1}{2}}}
=q^{\frac{(n^j-1)^2}{4}}e^{-\frac{n^j-1}{4}t}.
\]
The head factor at this parameter is
\[
\frac{1-q^{n^j-1}}{1-q^{1-n^j}}=-q^{n^j-1}.
\]
As $\frac{n^j-1}{2}$ is even, substitution into \eqref{eq:V} gives
\begin{equation}\label{repair:fixed-endpoint}
	\begin{aligned}
		V_{-1/4,\frac{n^j-1}{2}}(t)
		&=(-q^{n^j-1})q^{\frac{n^j-1}{2}} (qe^{-t/2})^{3(n^j-1)}q^{\frac{3}{2}(n^j-1)(n^j-3)}=-1.
	\end{aligned}
\end{equation}
The fixed-length reversal \eqref{repair:V-reversal-input} now implies
\[
V_{-1/4,\frac{n^j-1}{2}-s}(t)=-V_{-1/4,s}(t).
\]
Summing over $s=0,\ldots,h$ proves
\begin{equation}\label{repair:S-fixed-point}
	S_{-1/4}(t)\equiv0.
\end{equation}
In particular, the middle term also vanishes.

Comparing the Taylor coefficients in \eqref{repair:S-fixed-point},
we have $a_k(-1/4)=0$. By the factor theorem,
\[
a_k(L)=(4L+1)c_{k-1}(L),\qquad
\deg c_{k-1}\le k-1\qquad(k\ge1).
\]
Together with \eqref{repair:S-t-zero}, this gives
\begin{equation}\label{repair:Q-definition}
	\frac{ S_L(t)}{(4L+1)t}
	=\sum_{\nu=0}^3c_\nu(L)t^\nu+O(t^4),\qquad
	\deg c_\nu\le\nu.
\end{equation}
The quotient is interpreted by removable continuation at the indicated
zeros. Equivalently, its finite-order coefficients are obtained by the
divisions just proved. Joint local analyticity follows as well: first
factor $L+1/4$ using \eqref{repair:S-fixed-point}, and then factor $t$
using \eqref{repair:S-t-zero}.

Define
\begin{equation}\label{repair:R-definition}
	\mathcal R_L(t)=\frac{\widetilde W_L(t)\frac{ S_L(t)}{(4L+1)t}}{D(t)},
	\qquad D(t)=\frac{C_0(t)}t.
\end{equation}
By \eqref{repair:W-degree} and \eqref{repair:Q-definition}, the coefficient
of $t^\nu$ in the numerator is
\[
p_\nu(L)=\sum_{i=0}^{\nu}b_i(L)c_{\nu-i}(L),
\qquad \deg p_\nu\le\nu.
\]
Write $D(t)=d_0+d_1t+d_2t^2+d_3t^3+O(t^4)$, with $d_0\ne0$.
Successive division gives
\[
\begin{aligned}
	r_0&=p_0/d_0,\\
	r_1&=(p_1-d_1r_0)/d_0,\\
	r_2&=(p_2-d_1r_1-d_2r_0)/d_0,\\
	r_3&=(p_3-d_1r_2-d_2r_1-d_3r_0)/d_0.
\end{aligned}
\]
The quantities $d_i$ are independent of $L$. Therefore
\begin{equation}\label{repair:R-degree}
	\mathcal R_L(t)=r_0(L)+r_1(L)t+r_2(L)t^2+r_3(L)t^3+O(t^4),
	\qquad \deg r_\nu\le\nu.
\end{equation}
For use away from $L=-1/4$, also define
\begin{equation}\label{repair:W-hat-definition}
	\widehat W_L(t)=\frac{\widetilde W_L(t)}{4L+1}.
\end{equation}
Then
\begin{equation}\label{repair:R-alternative}
	\mathcal R_L(t)=\frac{\widehat W_L(t)\mathcal S_L(t)}{C_0(t)}.
\end{equation}
No polynomial-coefficient assertion is made for $\widehat W_L$ itself.
For nonnegative integral $L$, \eqref{repair:W-approximation} implies
$\widehat W_L=W_L+O(t^4)$.

We use
$S_L(t)=\sum_{s=0}^h V_{L,s}(t)$ throughout this
calculation.  Our aim is to show that
$\mathcal R_{-1/2}(t)=1+O(t^4)$.  The choice of $-1/2$ comes from
the reversal in \eqref{repair:V-reversal-input}.  Indeed, taking $L=0$
there and summing over $s$ gives
\[
S_0(t)=\sum_{s=0}^{\frac{n^j-1}{2}} V_{0,\frac{n^j-1}{2}-s}(t)
=V_{0,\frac{n^j-1}{2}}(t)\sum_{s=0}^{\frac{n^j-1}{2}} V_{-1/2,s}(t)
=V_{0,\frac{n^j-1}{2}}(t)S_{-1/2}(t).
\]
Since $S_{-1/2}(t)=O(t)$ by \eqref{repair:S-t-zero}, it suffices to
compare $\widehat W_{-1/2}(t)$ with $V_{0,\frac{n^j-1}{2}}(t)$ through degree three
in $t$.  An error of order $t^4$ in this comparison contributes only
$O(t^5)$ to the product with $S_{-1/2}(t)$.

To make this comparison explicit, for each integer $k\ge0$ put
\[
F_k(x):=\frac{(x;x^2)_k}{(x^2;x^2)_k}
=\prod_{a=0}^{k-1}\frac{1-x^{2a+1}}{1-x^{2a+2}},
\qquad F_0(x)=1.
\]
In particular,
\[
\begin{aligned}
	F_{\frac{n^j-1}{2}}(q)
	&=\frac{(q;q^2)_{\frac{n^j-1}{2}}}{(q^2;q^2)_{\frac{n^j-1}{2}}}
	=\frac{(1-q)(1-q^3)\cdots(1-q^{n^j-2})}
	{(1-q^2)(1-q^4)\cdots(1-q^{n^j-1})},\\
	F_{\frac{n^j-1}{2}}(q^2)
	&=\frac{(q^2;q^4)_{\frac{n^j-1}{2}}}{(q^4;q^4)_{\frac{n^j-1}{2}}}
	=\prod_{a=0}^{{\frac{n^j-3}{2}}}\frac{1-q^{4a+2}}{1-q^{4a+4}} .
\end{aligned}
\]
Thus $u_k(q)=(-1)^k[4k+1]_q q^k F_k(q)^4 F_k(q^2)$.
Since $u_0(q)=1$, ${\frac{n^j-1}{2}}$ is even,  we obtain from
\eqref{eq:V}
\[
V_{0,{\frac{n^j-1}{2}}}(t)=u_{\frac{n^j-1}{2}}(q)
=\frac{1-q^{2n^j-1}}{1-q}\,q^{\frac{n^j-1}{2}} F_{\frac{n^j-1}{2}}(q)^4 F_{\frac{n^j-1}{2}}(q^2).
\]

We now isolate the factor that must be compared with
$\widehat N_{-1/2}(t)$.  By \eqref{repair:W-tilde-definition} and
\eqref{repair:W-hat-definition}, for $4L+1\ne0$ we have
\[
\widehat W_L(t)
=\frac{1-qe^{4Lt}}{1-q}\,
\frac{1-e^t}{1-e^{(4L+1)t}}\,\widehat N_L(t).
\]
At $L=-1/2$, the second quotient is $(1-e^t)/(1-e^{-t})=-e^t$,
with its removable singularity at $t=0$ filled in.  Also,
\[
1-q^{2n^j-1}=1-q^{-1}e^{2t}=-q^{-1}e^{2t}(1-qe^{-2t}).
\]
Consequently the two expressions have the same prefactor,
\[
\begin{aligned}
	\widehat W_{-1/2}(t)
	&=-e^t\frac{1-qe^{-2t}}{1-q}\,\widehat N_{-1/2}(t),\\
	V_{0,{\frac{n^j-1}{2}}}(t)
	&=-e^t\frac{1-qe^{-2t}}{1-q}\,
	\bigl(e^t q^{{\frac{n^j-3}{2}}} F_{\frac{n^j-1}{2}}(q)^4 F_{\frac{n^j-1}{2}}(q^2)\bigr).
\end{aligned}
\]
The common prefactor has value $-1$ at $t=0$.  This identifies the
remaining factor in $V_{0,{\frac{n^j-1}{2}}}(t)$ as the natural quantity to compare
with $\widehat N_{-1/2}(t)$.  Accordingly, we set
\[
K(t)=e^t q^{{\frac{n^j-3}{2}}} F_{\frac{n^j-1}{2}}(q)^4 F_{\frac{n^j-1}{2}}(q^2).
\]
It remains to prove that
\begin{equation}\label{repair:N-half-01}
	\widehat N_{-1/2}(t)=K(t)+O(t^4).
\end{equation}

Let $\zeta$ be a primitive $n^j$th root of unity.  Reversing the order
of the denominator factors in $F_{\frac{n^j-1}{2}}(\zeta)$ replaces the exponent $2a+2$
by $n^j-1-2a=n^j-(2a+1)$.  Since $\zeta^{n^j}=1$, we have
\[
\begin{aligned}
	F_{\frac{n^j-1}{2}}(\zeta)
	&=\prod_{a=0}^{{\frac{n^j-3}{2}}}
	\frac{1-\zeta^{2a+1}}{1-\zeta^{-(2a+1)}}
	=\prod_{a=0}^{{\frac{n^j-3}{2}}}(-\zeta^{2a+1})\\
	&=(-1)^{{\frac{n^j-1}{2}}} \zeta^{\sum_{a=0}^{{\frac{n^j-3}{2}}}(2a+1)}
	=(-1)^{\frac{n^j-1}{2}} \zeta^{{\frac{(n^j-1)^2}{4}}}.
\end{aligned}
\]
Here we used $1-\zeta^{-b}=-\zeta^{-b}(1-\zeta^b)$ for $1\le b<n^j$.
As $n^j$ is odd, both $\zeta$ and $\zeta^2$ have order $n^j$.
Since $\frac{n^j-1}{2}$ is even, it follows that
\[
K(0)=\zeta^{\frac{n^j-3}{2}}(\zeta^{\frac{(n^j-1)^2}{4}})^4(\zeta^2)^{\frac{(n^j-1)^2}{4}}
=\zeta^{\frac{n^j-3}{2}+6\frac{(n^j-1)^2}{4}}=1,
\qquad \frac{n^j-3}{2}+6\frac{(n^j-1)^2}{4}=n^j\,\frac{3n^j-5}{2}.
\]
The last exponent is a multiple of $n^j$.  By \eqref{repair:N-hat}
we also have $\widehat N_{-1/2}(0)=1$.  Thus both functions admit
local logarithms vanishing at $t=0$.

We use the notation $LP_\nu(x)$ of \eqref{eq:detailed-P-definition}.
For a nonnegative integer $L$ this expression equals
\[
LP_\nu(x)=\sum_{v=0}^{L-1}
\bigl((x+2v+1)^\nu-(x+2v)^\nu\bigr).
\]
For arbitrary complex $L$ we use the polynomial expressions
\[
\begin{aligned}
	LP_1(x)&=L,\\
	LP_2(x)&=L(2L+2x-1),\\
	LP_3(x)&=L\bigl(4L^2+(6x-3)L+3x^2-3x\bigr).
\end{aligned}
\]
The dependence of $P_\nu(x)$ on $L$ is implicit.  In particular,
the specialization at $L=-1/2$ applies to the entire polynomial
$LP_\nu(x)$, including every occurrence of $L$ inside $P_\nu(x)$.
For $\nu=1,2,3$, put
\[
f_\nu(x):=\left.LP_\nu(x)\right|_{L=-1/2}+x^\nu .
\]
The extra term $x^\nu$ will arise from the logarithm of $F_h(q)$.
Substituting $L=-1/2$ gives
\begin{equation}\label{repair:f-polynomials-01}
	\begin{aligned}
		f_1(x)&=x-\tfrac12,\\
		f_2(x)&=x^2-\tfrac12(2x-2)=x^2-x+1,\\
		f_3(x)&=x^3-\tfrac12\bigl(1-\tfrac12(6x-3)+3x^2-3x\bigr)\\
		&=x^3-\tfrac32x^2+3x-\tfrac54.
	\end{aligned}
\end{equation}
Writing $y=x-1/2$, we obtain $f_1(x)=y$,
$f_2(x)=y^2+3/4$, and $f_3(x)=y^3+9y/4$.
The substitution $x\mapsto1-x$ sends $y$ to $-y$.  Hence
\begin{equation}\label{repair:f-reversal-01}
	f_\nu(1-x)=(-1)^\nu f_\nu(x),\qquad \nu=1,2,3.
\end{equation}

For $\xi\ne1$ and a fixed complex number $c$, the definition of
$\Lambda_\nu$ in \eqref{repair:Lambda-functions} gives
\[
\log\frac{1-\xi e^{ct}}{1-\xi}
=\sum_{\nu=1}^3\frac{t^\nu}{\nu!}\,c^\nu\Lambda_\nu(\xi)
+O(t^4).
\]
We take the logarithm of each quotient to be zero at $t=0$.
For $1\le r<n^j$ write $x_r=r/n^j$.  The odd exponents in $F_{\frac{n^j-1}{2}}(q)$
occur in the numerator and the even exponents occur in the denominator.
Thus
\[
F_h(q)=\prod_{r=1}^{n^j-1}(1-q^r)^{(-1)^{r+1}}.
\]
Since $q^r=\zeta^r e^{x_rt}$, we obtain
\begin{align*}
	\log\frac{F_h(q)}{F_h(\zeta)}
	&=\sum_{r=1}^{n^j-1}(-1)^{r+1}
	\log\frac{1-\zeta^r e^{x_rt}}{1-\zeta^r}\\
	&=-\sum_{\nu=1}^3\frac{t^\nu}{\nu!}
	\sum_{r=1}^{n^j-1}(-1)^r x_r^\nu\Lambda_\nu(\zeta^r)+O(t^4).
\end{align*}
Similarly,
\[
\log\frac{F_h(q^2)}{F_h(\zeta^2)}
=-\sum_{\nu=1}^3\frac{t^\nu}{\nu!}
\sum_{b=1}^{n^j-1}(-1)^b
\left(\frac{2b}{n^j}\right)^\nu\Lambda_\nu(\zeta^{2b})
+O(t^4).
\]
To express both sums in terms of $\Lambda_\nu(\zeta^r)$, choose
the unique $b\in\{1,\ldots,n^j-1\}$ such that $2b\equiv r\pmod {n^j}$.
As $n^j$ is odd, we have
\[
b=\begin{cases}
	r/2,&r\text{ even},\\
	(r+n^j)/2,&r\text{ odd}.
\end{cases}
\qquad
\tau_r=\begin{cases}0,&r\text{ even},\\1,&r\text{ odd},\end{cases}
\qquad
\frac {b}{n^j}=\frac{x_r+\tau_r}{2},\qquad (-1)^b=\varepsilon_r.
\]
Indeed, since $n^j\equiv1\pmod4$, the integer $b$ is even precisely
when $r\equiv0,3\pmod4$.  Notice that the exponent of $\zeta$ can
be reduced modulo $n^j$, whereas the exponential factor
$e^{2bt/n^j}$ retains the full integer $2b$.  We therefore find
\[
\log\frac{F_h(q^2)}{F_h(\zeta^2)}
=-\sum_{\nu=1}^3\frac{t^\nu}{\nu!}
\sum_{r=1}^{n^j-1}2^\nu\varepsilon_r
\left(\frac{x_r+\tau_r}{2}\right)^\nu
\Lambda_\nu(\zeta^r)+O(t^4).
\]

The remaining factor in $K(t)$ contributes only a linear term,
\[
\log\frac{e^t q^{\frac{n^j-3}{2}}}{\zeta^{\frac{n^j-3}{2}}}
=\left(1+\frac{n^j-3}{2n^j}\right)t=\frac{3n^j-3}{2n^j}t.
\]
Since $K(0)=1$, the three normalized logarithms combine to give
\begin{align*}
	\log K(t)
	&=\frac{3n^j-3}{2n^j}t
	+4\log\frac{F_h(q)}{F_h(\zeta)}
	+\log\frac{F_h(q^2)}{F_h(\zeta^2)}\\
	&=\frac{3n^j-3}{2n^j}t
	-\sum_{\nu=1}^3\frac{t^\nu}{\nu!}
	\sum_{r=1}^{n^j-1}\Lambda_\nu(\zeta^r)
	\left[4(-1)^r x_r^\nu
	+2^\nu\varepsilon_r\left(\frac{x_r+\tau_r}{2}\right)^\nu\right]
	+O(t^4).
\end{align*}
On the other hand, by \eqref{repair:n-coefficients},
\eqref{repair:N-hat} and \eqref{repair:N-hat-01}, with $x=x_r$ in the $r$th summand,
\begin{align*}
	\log\widehat N_{-1/2}(t)
	&=\sum_{\nu=1}^3\frac{t^\nu}{\nu!}
	\sum_{r=1}^{n^j-1}\Lambda_\nu(\zeta^r)
	\left[
	4(-1)^r LP_\nu(x_r)
	+2^\nu\varepsilon_r LP_\nu\!\left(\frac{x_r+\tau_r}{2}\right)
	\right]_{L=-1/2}.
\end{align*}
In subtracting $\log K(t)$, the minus sign in front of its double
sum changes to a plus sign.  Thus each occurrence of
$\left.LP_\nu(x)\right|_{L=-1/2}$ is combined with $x^\nu$, giving
precisely $f_\nu(x)$.  Put
\[
\Delta_\nu(r)
:=4(-1)^r f_\nu(x_r)
+2^\nu\varepsilon_r f_\nu\!\left(\frac{x_r+\tau_r}{2}\right).
\]
We have proved that
\begin{equation}\label{repair:half-log-difference-01}
	\begin{aligned}
		&\log\widehat N_{-1/2}(t)-\log K(t)\\
		&\qquad=\sum_{\nu=1}^3\frac{t^\nu}{\nu!}
		\sum_{r=1}^{E-1}\Lambda_\nu(\zeta^r)\Delta_\nu(r)
		-\frac{3n^j-3}{2n^j}t+O(t^4).
	\end{aligned}
\end{equation}

Since $n^j\equiv1\pmod4$, for every $1\leq r<n^j$,
we have
\[
x_{n^j-r}=1-x_r,\qquad
(-1)^{n^j-r}=-(-1)^r,
\]
and
\[
\tau_{n^j-r}=1-\tau_r,\qquad
\varepsilon_{n^j-r}=-\varepsilon_r.
\]
In particular,
\[
\frac{x_{n^j-r}+\tau_{n^j-r}}{2}
=1-\frac{x_r+\tau_r}{2}.
\]
It follows from \eqref{repair:f-reversal-01} that
\begin{equation}\label{repair:Delta-reversal}
	\begin{aligned}
		\Delta_\nu(n^j-r)
		={}&-4(-1)^r f_\nu(1-x_r)\\
		&-2^\nu\varepsilon_r
		f_\nu\left(1-\frac{x_r+\tau_r}{2}\right)\\
		={}&-(-1)^\nu\bigg(
		4(-1)^r f_\nu(x_r)\\
		&\hspace{25mm}
		+2^\nu\varepsilon_r
		f_\nu\left(\frac{x_r+\tau_r}{2}\right)
		\bigg)\\
		={}&-(-1)^\nu\Delta_\nu(r).
	\end{aligned}
\end{equation}

Since $n^j$ is odd, exactly one of $r$ and $n^j-r$
is even. Hence, by pairing $r$ with $n^j-r$ and
choosing the even member of each pair as its
representative, we obtain
\[
\begin{aligned}
	&\sum_{r=1}^{n^j-1}
	\Lambda_\nu(\zeta^r)\Delta_\nu(r)\\
	&\quad=
	\sum_{\substack{1\leq r<n^j\\r\ {\rm even}}}
	\bigg(
	\Lambda_\nu(\zeta^r)\Delta_\nu(r)
	+\Lambda_\nu(\zeta^{n^j-r})
	\Delta_\nu(n^j-r)
	\bigg).
\end{aligned}
\]

For $z\ne0,1$, Using \eqref{repair:Lambda-functions} and a straightforward calculation, we obtain
\begin{equation}\label{repair:Lambda-reversal}
	\Lambda_1(z^{-1})=1-\Lambda_1(z),\qquad
	\Lambda_\nu(z^{-1})=(-1)^\nu\Lambda_\nu(z)
	\quad(\nu=2,3).
\end{equation}

Since $\zeta^{n^j-r}=\zeta^{-r}$, for $\nu=2,3$ each pair contributes
\begin{align*}
	&\Lambda_\nu(\zeta^r)\Delta_\nu(r)
	+\Lambda_\nu(\zeta^{n^j-r})\Delta_\nu(E-r)\\
	&\qquad=\Lambda_\nu(\zeta^r)\Delta_\nu(r)
	+(-1)^\nu\Lambda_\nu(\zeta^r)
	\bigl[-(-1)^\nu\Delta_\nu(r)\bigr]=0.
\end{align*}
For $\nu=1$ we have $\Delta_1(n^j-r)=\Delta_1(r)$, so the sum of the
two terms is
\[
\Lambda_1(\zeta^r)\Delta_1(r)
+\bigl(1-\Lambda_1(\zeta^r)\bigr)\Delta_1(r)=\Delta_1(r).
\]
By \eqref{repair:f-polynomials-01}, for even $r$ this simplifies to
\[
\Delta_1(r)=4\left(x-\tfrac12\right)
+2\varepsilon_r\left(\tfrac x2-\tfrac12\right)
=(4+\varepsilon_r)\frac{r}{n^j}-(2+\varepsilon_r).
\]
The even representatives are $4k$ and $4k-2$ for $1\le k\le \frac{n^j-1}{4}$.
Since $\varepsilon_{4k}=1$ and $\varepsilon_{4k-2}=-1$, we get
\[
\Delta_1(4k)=\frac{20k}{n^j}-3,\qquad
\Delta_1(4k-2)=\frac{12k-6}{n^j}-1 .
\]
Consequently,
\begin{align*}
	\sum_{r=1}^{n^j-1}\Lambda_1(\zeta^r)\Delta_1(r)
	&=\sum_{k=1}^{\frac{n^j-1}{4}}\bigl(\Delta_1(4k)+\Delta_1(4k-2)\bigr)\\
	&=\sum_{k=1}^{\frac{n^j-1}{4}}\left(\frac{32k-6}{n^j}-4\right)=\frac{3n^j-3}{2n^j}.
\end{align*}
This cancels the term $-\frac{3n^j-3}{2n^j}t$ in \eqref{repair:half-log-difference-01}.
The quadratic and cubic terms have already vanished pairwise.  Hence
\[
\log\widehat N_{-1/2}(t)-\log K(t)=O(t^4).
\]
Exponentiating and using $K(0)=1$ gives
$\widehat N_{-1/2}(t)=K(t)(1+O(t^4))=K(t)+O(t^4)$,
as claimed in \eqref{repair:N-half-01}.

Restoring the common prefactor computed above, we find
\begin{equation}\label{repair:W-half}
	\begin{aligned}
		\widehat W_{-1/2}(t)-V_{0,h}(t)
		&=-e^t\frac{1-qe^{-2t}}{1-q}
		\bigl(\widehat N_{-1/2}(t)-K(t)\bigr)\\
		&=O(t^4).
	\end{aligned}
\end{equation}
Multiplication by $S_{-1/2}(t)=O(t)$ and the reversal identity
at $L=0$ now yield
\begin{align*}
	\widehat W_{-1/2}(t)S_{-1/2}(t)
	&=V_{0,h}(t)S_{-1/2}(t)+O(t^4)O(t)\\
	&=S_0(t)+O(t^5)=C_0(t)+O(t^5),
\end{align*}
where the last equality follows from \eqref{repair:short-block-input}.
By \eqref{repair:C0-simple-zero}, we have $C_0(t)=tD(t)$ with
$D(0)\ne0$, so $1/D(t)$ is bounded near $t=0$.  It follows from
\eqref{repair:R-alternative} that
\begin{equation}\label{repair:fourth-parameter}
	\mathcal R_{-1/2}(t)
	=1+\frac{O(t^5)}{tD(t)}=1+O(t^4).
\end{equation}

At $L=0$ all the polynomials $LP_\nu(x)$ vanish.
It follows from \eqref{repair:n-coefficients} and \eqref{repair:N-hat}
that $\widehat N_0(t)=1$.  Also, $A_0(t)=B_0(t)=1$, whence
$\widehat W_0(t)=1$.  By \eqref{repair:short-block-input},
\[
\mathcal R_0(t)=\frac{S_0(t)}{C_0(t)}=1+O(t^4).
\]

We next justify \eqref{repair:Watson-inputs} for the particular
continuation $\widehat W_L$ used here.  Let
$L$ be either of the two values $L_\pm=(-1\pm\mathrm{i})/4$
in \eqref{eq:anchors}, so that $(4L+1)^2=-1$.  Put
\[
\widehat U_L(t):=\frac{\widehat W_L(t)J_L(t)}{J_0(t)}.
\]
In the quotient of the two products in \eqref{eq:Jproduct}, the last
factors of $(q^3e^{4Lt};q^2)_h$ and $(q^3;q^2)_h$ give
\[
\frac{1-q^Ee^{4Lt}}{1-q^E}
=\frac{1-e^{(4L+1)t}}{1-e^t}.
\]
This cancels the corresponding quotient in $\widehat W_L(t)$.
The factor $(1-qe^{4Lt})/(1-q)$ supplies the missing odd exponent
$p=1$.  Hence, after cancellation,
\[
\widehat U_L(t)=\widehat N_L(t)
\prod_{\substack{1\le p<n^j\\p\ {\rm odd}}}
\frac{1-q^pe^{4Lt}}{1-q^p}
\prod_{v=1}^{\frac{n^j-1}{4}}
\left(\frac{1-q^{4v}}{1-q^{4v}e^{4Lt}}\right)^{\!2}.
\]
Every quotient on the right is regular at $t=0$ and has value $1$.
This is the product in \eqref{eq:unit-product} with $N_L$ replaced
by $\widehat N_L$.  By \eqref{repair:n-coefficients} and
\eqref{repair:N-hat}, the first three logarithmic derivatives of
$\widehat N_L$ are given by the same polynomials $n_\nu(L)$ used
in the proof of Lemma~\ref{lem:unit-anchor}.  Thus the coefficient
calculation in \eqref{eq:Dnu} applies directly to this product.

For clarity, the first-order contributions of the pairs represented
by $4k$ and $4k-2$ are $-2L$ and $2L$, respectively, by
\eqref{eq:root-pair-D12} and \eqref{eq:root-pair-reflection}.
Their total is $m(-2L)+m(2L)=0$.  The second- and third-order
paired coefficients in \eqref{eq:root-pair-moments} agree with those
of $\log(C_0(t)/J_0(t))$, as computed in the proof of
Lemma~\ref{lem:unit-anchor}.  Both quotients have constant term $1$.
Exponentiating the resulting logarithmic comparison yields
\[
\widehat U_L(t)=\frac{C_0(t)}{J_0(t)}+O(t^4).
\]
Since $J_0(t)=[n^j]_q M_{n^j}(q)=O(t)$ and $\widehat W_L(t)=O(1)$,
Lemma~\ref{lem:Watson-anchors} gives
\begin{align*}
	\widehat W_L(t)S_L(t)
	&=\widehat W_L(t)\bigl(J_L(t)+O(t^5)\bigr)\\
	&=J_0(t)\widehat U_L(t)+O(t^5)\\
	&=C_0(t)+J_0(t)O(t^4)+O(t^5)=C_0(t)+O(t^5).
\end{align*}
This proves \eqref{repair:Watson-inputs} at both values in
\eqref{eq:anchors}.  Dividing by $C_0(t)=tD(t)$ once more gives
\[
\mathcal R_{L_+}(t)=1+O(t^4),\qquad
\mathcal R_{L_-}(t)=1+O(t^4).
\]

The four parameters $0,L_+,L_-,-1/2$ are distinct, since their
images under $L\mapsto4L+1$ are $1,\mathrm i,-\mathrm i,-1$.
At each of these parameters we have $\mathcal R_L(t)=1+O(t^4)$.
Comparing coefficients in \eqref{repair:R-degree}, we see that
\[
r_0(L)-1,\qquad r_1(L),\qquad r_2(L),\qquad r_3(L)
\]
all vanish at these four points.  Their degrees are at most
$0,1,2,3$, respectively.  A nonzero polynomial of degree at most
three cannot have four distinct zeros.  It follows that
$r_0\equiv1$ and $r_1\equiv r_2\equiv r_3\equiv0$.  We conclude that,
for every fixed complex $L$,
\begin{equation}\label{repair:interpolated-quotient}
	\mathcal R_L(t)=1+O(t^4).
\end{equation}

We now return to a nonnegative integer $L$.  By
\eqref{repair:W-approximation} and \eqref{repair:W-hat-definition},
$\widehat W_L(t)-W_L(t)=O(t^4)$, since $4L+1\ne0$.
Using $S_L(t)=O(t)$, $C_0(t)=O(t)$, and
\eqref{repair:R-alternative}, we obtain
\begin{align*}
	W_L(t)S_L(t)
	&=\widehat W_L(t)S_L(t)+O(t^4)O(t)\\
	&=C_0(t)\mathcal R_L(t)+O(t^5)\\
	&=C_0(t)+O(t^5).
\end{align*}
To multiply this estimate by $u_L(e^t)$, observe that for $b=1,2$
\[
\lim_{t\to0}F_L(e^{bt})
=\prod_{a=0}^{L-1}\lim_{t\to0}
\frac{1-e^{b(2a+1)t}}{1-e^{b(2a+2)t}}
=\prod_{a=0}^{L-1}\frac{2a+1}{2a+2}.
\]
Indeed, $1-e^{ct}=-ct+O(t^2)$ for each fixed $c$.
Since $[4L+1]_{e^t}\to4L+1$, it follows that
\[
\lim_{t\to0}u_L(e^t)
=(-1)^L(4L+1)
\left(\prod_{a=0}^{L-1}\frac{2a+1}{2a+2}\right)^{\!5}\ne0.
\]
Thus $u_L(e^t)$ is regular and nonzero at $t=0$ after cancellation.
By \eqref{repair:block-identity} and \eqref{repair:short-block-input},
\begin{equation}\label{repair:short-block-transfer01}
	\begin{aligned}
		\sum_{s=0}^{\frac{n^j-1}{2}}u_{Ln^j+s}(q(t))
		&=u_L(e^t)W_L(t)S_L(t)\\
		&=u_L(e^t)C_0(t)+O(t^5)\\
		&=u_L(e^t)S_0(t)+O(t^5).
	\end{aligned}
\end{equation}

For $\frac{n^j-1}{2}<s<n^j$, splitting the products at $Ln^j$ gives
\begin{align*}
	u_{Ln^j+s}(q)
	&=u_{Ln^j}(q)(-q)^s\frac{1-q^{4Ln^j+4s+1}}{1-q^{4Ln^j+1}}\\
	&\quad{}\times
	\left(\frac{(q^{2Ln^j+1};q^2)_s}{(q^{2Ln^j+2};q^2)_s}\right)^{\!4}
	\frac{(q^{4Ln^j+2};q^4)_s}{(q^{4Ln^j+4};q^4)_s}.
\end{align*}
The factor $u_{Ln^j}(q(t))=u_L(e^t)W_L(t)$ is regular at $t=0$
by \eqref{repair:head-constant} and the preceding limit.
The factor $1-q^{4Ln^j+1}$ has value $1-\zeta\ne0$.
In the two shifted Pochhammer denominators the exponents reduce
modulo $n^j$ to $2b$ and $4b$, respectively, with $1\le b\le s<n^j$.
None is divisible by $n^j$, since $n^j$ is odd.

In each numerator product the index $a=\frac{n^j-1}{2}$ occurs because $s>\frac{n^j-1}{2}$.
As $2 \times \frac{n^j-1}{2}+1=n^j$, the corresponding factors are
\[
\begin{aligned}
	1-q^{2Ln^j+n^j}&=1-e^{(2L+1)t}=O(t),\\
	1-q^{4Ln^j+2n^j}&=1-e^{(4L+2)t}=O(t).
\end{aligned}
\]
The first factor occurs four times and the second occurs once.
Hence $u_{LE+s}(q(t))=O(t^5)$ for every $\frac{n^j-1}{2}<s<n^j$, including the
case $L=0$.  Since $S_0(t)=\sum_{s=0}^{\frac{n^j-1}{2}} u_s(q(t))$ and
$u_L(e^t)=O(1)$, adding these tails on both sides of
\eqref{repair:short-block-transfer01} yields
\begin{equation}\label{repair:full-block-transfer-02}
	\sum_{s=0}^{n^j-1}u_{Ln^j+s}(q(t))
	=u_L(e^t)\sum_{s=0}^{n^j-1}u_s(q(t))+O(t^5).
\end{equation}

Finally, $e^t=q(t)^E$ and
$q(t)-\zeta=(\zeta/E)t+O(t^2)$ with $\zeta/E\ne0$.
Thus the rational function obtained by subtracting the main term
on the right of \eqref{repair:full-block-transfer-02} from the left-hand
side has a zero of order at least five at $q=\zeta$.  After cancellation of removable factors, the reduced
denominators are nonzero at every primitive $n^j$th root.  Clearing
these denominators, we obtain a polynomial divisible by
$(q-\zeta)^5$ for every such $\zeta$.  As the primitive $n^j$th roots
are distinct and their monic polynomial is $\Phi_{n^j}(q)$, we conclude
that
\begin{equation}\label{repair:cyclotomic-block-transfer}
	\sum_{s=0}^{n^j-1}u_{Ln^j+s}(q)
	\equiv u_L(q^{n^j})\sum_{s=0}^{n^j-1}u_s(q)
	\pmod{\Phi_{n^j}(q)^5}.
\end{equation}

\end{proof}
\begin{theorem}\label{q-local-global}
	For every $1\le j\le r$ and $d\in\{1,2\}$,
	\begin{equation}\label{eq:local5-5}
		\mathcal{S}_{r,d}(q)\equiv [n]B_{j}(q)\mathcal{S}_{r-1,d}(q^n)
		\pmod{\Phi_{n^j}(q)^5},
	\end{equation}
	where $\mathcal{S}_{r,d}(q)$ is defined in \eqref{S_r-d-01}.

\end{theorem}
\begin{proof}

	For $d=1$, the summation range of $S_{r,1}$ consists of complete
	$n^j$-blocks.  For $d=2$,
	\[
	\frac{n^r-1}{2}=n^j\frac{n^{r-j}-1}{2}+\frac{n^j-1}{2},
	\]
	so it consists of complete blocks followed by one safe half-block.
	Lemma~\ref{lem33ins:block-transfer}  therefore gives
	\begin{align}
		S_{r,d}(q(t))
		&=\sum_{s=0}^{n^j-1}u_s(q)\sum_{L=0}^{(n^{r-j}-1)/d}u_L(e^t)+O(t^5),\label{lem33ins:assemble-top}\\
		S_{r-1,d}(q(t)^n)
		&=\sum_{s=0}^{n^{j-1}-1}u_s(q^n)\sum_{L=0}^{(n^{r-j}-1)/d}u_L(e^t)+O(t^5).\label{lem33ins:assemble-bottom}
	\end{align}
	For $j=1$, interpret the second equality using $u_0(q)=1$; it is then an
	exact decomposition.  The coarse factor $\sum_{L=0}^{(n^{r-j}-1)/d}u_L(e^t)$ is bounded at
	$t=0$ because the numerator and denominator orders in each $u_L(e^t)$ are
	equal.
	
	Multiply \eqref{eq:local5-4} by $\sum_{L=0}^{(n^{r-j}-1)/d}u_L(e^t)$ and use
	\eqref{lem33ins:assemble-top}--\eqref{lem33ins:assemble-bottom}.  We get
	\[
	S_{r,d}(q(t))-[n]_qB_j(q(t))S_{r-1,d}(q(t)^n)=O(t^5)
	\]
	at every primitive $n^j$th root.  The two sides are regular there: all
	root-one factors were removed before the logarithmic comparisons and the
	tail order was computed after denominator cancellation.  Applying
	Lemma~\ref{lem:local-to-cyclo} proves
	\[
	S_{r,d}(q)\equiv[n]_qB_j(q)S_{r-1,d}(q^n)
	\pmod{\Phi_{n^j}(q)^5},
	\]
	as required.
\end{proof}

  Put
\[
P_x(z)=(1-xz)(1-z/x),\qquad \epsilon_u=(-1)^{u+1},
\]
\[
I_{s,4}=\left\{u:1\le u\le\frac{n^s-1}{2},\ n\nmid u\right\}.
\]

\begin{lemma}\label{lem:product4}
	For $s\ge1$,
	\begin{equation}\label{eq:deleted-product4}
		\Psi_{s}(x;q)=\prod_{u\in I_{s,4}}P_x(q^{2u})^{\epsilon_u},
	\end{equation}
	and
	\begin{equation}\label{eq:H-deleted4}
		H_{s}(q)=\sum_{u\in I_{s,4}}\epsilon_u\frac{q^{2u-n^s}}{[2u]^2}.
	\end{equation}

\end{lemma}

\begin{proof}
	The first quotient in \eqref{eq:Psi4} expands over $1\le u\le(n^s-1)/2$ with exponent $(-1)^{u+1}$.  The second quotient removes exactly the terms with $n\mid u$; parity is preserved because $n$ is odd.  This proves \eqref{eq:deleted-product4}.  The same deletion in \eqref{eq:c4} gives \eqref{eq:H-deleted4}.
	
\end{proof}

The local congruence \eqref{eq:local5-4} contains $[n]B_{j}(q)$, whereas the global Dwork congruence requires $[n]B_{r}(q)$.  We prove that their normalized forms agree to fourth cyclotomic order.

\subsection{Root-of-unity geometry}

Fix $j<r$ and write
\[
h=\frac{n^j-1}{2},\qquad L_0=\frac{n^{r-j}-1}{2},\qquad
R=\{v:1\le v\le \frac{n^j-1}{2},\ n\nmid v\}.
\]
Then $h$ and $L_0$ are even.

\begin{lemma}[Symmetric decomposition]\label{lem:symmetric-decomposition4}
	There is a disjoint union
	\begin{equation}\label{eq:symmetric-decomposition4}
		I_{r,4}=I_{j,4}\,\dot\cup\,
		\{mn^j-v,mn^j+v:1\le m\le \frac{n^{r-j}-1}{2},\ v\in R\}.
	\end{equation}
	For every new pair,
	\begin{equation}\label{eq:epsilon-pair4}
		\epsilon_{mn^j-v}=\epsilon_{mn^j+v}=(-1)^{m+v+1}.
	\end{equation}
\end{lemma}

\begin{proof}
	The largest index at level $r$ is
	\[
	\frac{n^r-1}{2}=\frac{n^{r-j}-1}{2} n^j+\frac{n^j-1}{2}.
	\]
	For each $m=1,\ldots,\frac{n^{r-j}-1}{2}$, the interval $[mn^j-\frac{n^j-1}{2},mn^j+\frac{n^j-1}{2}]$ contains $n^j$ consecutive integers.  The intervals meet without overlap or gaps because $n-\frac{n^j-1}{2}=\frac{n^j-1}{2}+1$.  Their centers $mn^j$ are multiples of $n$ and are removed.  Since $n\mid n^j$, the condition $n\mid(mn^j\pm v)$ is equivalent to $n\mid v$.  Parity gives \eqref{eq:epsilon-pair4} because $n^j$ is odd.
\end{proof}

We need only the elementary sums
\begin{align}\label{eq:alt-sums4}
	\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m=0,\qquad
	\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m m=\frac{n^{r-j}-1}{4},\qquad
	\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m m^2=\frac{n^{2r-2j}-1}{8},
\end{align}
and
\begin{equation}\label{eq:R-alt0}
	\sum_{v\in R}(-1)^{v+1}=0.
\end{equation}
They follow by pairing consecutive terms.  In \eqref{eq:R-alt0}, the full interval $1\le v\le h$ has zero alternating sum, and the deleted multiples of $n$ have zero alternating sum as well.

Choose a primitive $n^j$-th root $\zeta$ and use \eqref{eq:local-q}.  Define
\[
F_{s}(a,t)=\Psi_{s}(a;q(t)),
\]
For $v\in R$, $\zeta^{2v}\ne1$.  Put
\[
\ell(a,z)=\log\bigl((1-az)(1-z/a)\bigr).
\]
The identity
\begin{equation}\label{eq:inversion4}
	P_a(z^{-1})=z^{-2}P_a(z)
\end{equation}
implies locally
\begin{equation}\label{eq:log-inversion4}
	\ell(a,z^{-1})=\ell(a,z)-2\log z
\end{equation}
up to an additive constant that disappears in the alternating sums.

\begin{proposition}\label{prop:core4}
	Uniformly for $a$ in a fixed neighborhood of $1$,
	\begin{equation}\label{eq:core4}
		\log\frac{F_{r}(a,t)}{F_{j}(a,t)}
		=\frac{n^{2r-2j}-1}{2}t^2\left(a\frac{\partial}{\partial a}\right)^2
		\log F_{j}(a,t)+O(t^4).
	\end{equation}
	The remainder and its first two $a$-derivatives are $O(t^4)$ uniformly.
\end{proposition}

\begin{proof}
	By Lemma \ref{lem:symmetric-decomposition4},
	\begin{align}
	\log\frac{F_{r}(a,t)}{F_{j}(a,t)}
		=\sum_{v\in R}\sum_{m=1}^{L_0}(-1)^{m+v+1}
		\bigl[&\ell(a,\xi^{2v} e^{2(m+\frac{v}{n^j})t})\nonumber\\
		&+\ell(a,\xi^{-2v}e^{2(m-\frac{v}{n^j})t})\bigr].\label{eq:G4local}
	\end{align}
	Using \eqref{eq:log-inversion4}, the second logarithm can be rewritten at the base point $\xi^{2v}$:
	\begin{align}\label{convention-01}
	\ell(a,\xi^{-2v}e^{2(m-\frac{v}{n^j})t})
	=\ell(a,\xi^{2v}e^{-2(m-c_v)t})-2\log\xi^{2v}+4(m-\frac{v}{n^j})t.
\end{align}
Recall that the Euler differential operator
\begin{align}\label{Euler-differential-operator}
 D\ell(a,z)=z\frac{\partial\ell(a,z)}{\partial z}
\end{align}
acts on the second argument of $\ell$, with $a$ held fixed.
Here subscripts denote partial derivatives with respect to $z$.
When $D$ is applied repeatedly, the product rule also differentiates
the factor $z$. Consequently,
\[
\begin{aligned}
	D\ell
	&=z\ell_z,\\
	D^2\ell
	&=z\frac{\partial}{\partial z}(z\ell_z)
	=z\ell_z+z^2\ell_{zz},\\
	D^3\ell
	&=z\frac{\partial}{\partial z}
	\bigl(z\ell_z+z^2\ell_{zz}\bigr)
	=z\ell_z+3z^2\ell_{zz}+z^3\ell_{zzz}.
\end{aligned}
\]

Substituting these identities, evaluated at $z=\xi$, into the Taylor
expansion of $\ell(a,\xi e^{\alpha t})$ about $t=0$ gives an expression
in terms of ordinary partial derivatives:
\[
\begin{aligned}
	\ell(a,\xi e^{\alpha t})
	={}&\ell(a,\xi)+\alpha t\,\xi\ell_z(a,\xi)\\
	&+\frac{\alpha^2t^2}{2}
	\left[\xi\ell_z(a,\xi)+\xi^2\ell_{zz}(a,\xi)\right]\\
	&+\frac{\alpha^3t^3}{6}
	\left[\xi\ell_z(a,\xi)+3\xi^2\ell_{zz}(a,\xi)
	+\xi^3\ell_{zzz}(a,\xi)\right]
	+O(t^4)\\
	={}&\sum_{k=0}^3\frac{\alpha^kt^k}{k!}D^k\ell(a,\xi)+O(t^4). 
\end{aligned}
\]
as $t\to 0$, with $a$, $\xi$, and $\alpha$ fixed.	
	
Furthermore, we obtain
\begin{align}	\label{eq:pair}
	&\ell(a,\xi^{2v} e^{2(m+\frac{v}{n^j})t})+\ell(a,\xi^{-2v}e^{2(m-\frac{v}{n^j})t})\notag\\
	&=\ell(a,\xi^{2v} e^{2(m+\frac{v}{n^j})t})+\ell(a,\xi^{2v}e^{-2(m-\frac{v}{n^j})t})-2\log\xi^{2v}+4(m-\frac{v}{n^j})t\notag\\
	&=2\ell(a,\xi^{2v})-2\log\xi^{2v}+4(m-\frac{v}{n^j})t+(2(m+\frac{v}{n^j})-2(m-\frac{v}{n^j}))tD\ell(a,\xi^{2v})\notag\\
	&\quad+\frac{(2(m+\frac{v}{n^j}))^2+(2(m-\frac{v}{n^j}))^2}{2}t^2D^2\ell(a,\xi^{2v})\notag\\
	&\quad+\frac{(2(m+\frac{v}{n^j}))^3+(-2(m-\frac{v}{n^j}))^3}{6}t^3D^3\ell(a,\xi^{2v})
	+O(t^4).
\end{align}
We now examine the four orders separately.	
	
The constant term of \eqref{eq:pair} is
\[
2\ell(a,\xi^{2v})-2\log\xi^{2v},
\]
which does not depend on $m$. Hence its contribution to $\log\frac{F_{r}(a,t)}{F_{j}(a,t)}$ contains
\[
\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m.
\]
Since $\frac{n^{r-j}-1}{2}$ is even,
\[
\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m=0.
\]
Therefore the complete constant term vanishes. This is the precise meaning of the sentence in the manuscript stating that the constant term is independent of $m$ and disappears by the first identity in \eqref{eq:alt-sums4}.

Since
\[
2(m+\frac{v}{n^j})-2(m-\frac{v}{n^j})=4\frac{v}{n^j},
\]
the linear contribution coming from the two Taylor expansions is
\[
4\frac{v}{n^j}D\ell(a,\xi^{2v})t.
\]
The inversion correction in \eqref{convention-01} contributes
\[
4(m-\frac{v}{n^j})t.
\]
Thus the full linear coefficient for a fixed pair $(m,v)$ is
\[
4\frac{v}{n^j}D\ell(a,\xi^{2v})t+4(m-\frac{v}{n^j})t.
\]

The $m$-independent part is killed by
\[
\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m=0.
\]
The remaining $4m$ term gives
\begin{align*}
	4\sum_{v\in R}(-1)^{v+1}
	\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m m
	=4\left(\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m m\right)
	\left(\sum_{v\in R}(-1)^{v+1}\right).
\end{align*}
By \eqref{eq:alt-sums4},
\[
\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m m=\frac{n^{r-j}-1}{4},
\]
and by \eqref{eq:R-alt0},
\[
\sum_{v\in R}(-1)^{v+1}=0.
\]
Therefore the complete linear term is zero.

The inversion correction has no quadratic term. Hence, from \eqref{eq:pair}, the quadratic coefficient is
\begin{align}
\frac{(2(m+\frac{v}{n^j}))^2+(2(m-\frac{v}{n^j}))^2}{2}D^2\ell(a,\xi^{2v})=4(m^2+\frac{v^2}{n^{2j}})D^2\ell(a,\xi^{2v}).
\end{align}
Thus the quadratic contribution of one pair is
\[
4(m^2+\frac{v^2}{n^{2j}})D^2\ell(a,\xi^{2v})t^2.
\]

Summing over $m$ and $v$ gives
\begin{align*}
	[t^2]\log\frac{F_{r}(a,t)}{F_{j}(a,t)}
	={}&4\sum_{v\in R}(-1)^{v+1}D^2\ell(a,\xi^{2v})
	\left[
	\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m m^2
	+\frac{v^2}{n^{2j}}\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m
	\right].
\end{align*}
The second sum in brackets is zero. Hence all $v^2$ terms disappear.

Because $\frac{n^{r-j}-1}{2}$ is even, then
\begin{align*}
		\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m m^2=\frac{n^{2r-2j}-1}{8}.
\end{align*}
Therefore
\begin{align*}
	[t^2]\log\frac{F_{r}(a,t)}{F_{j}(a,t)}
	&=\frac{n^{2r-2j}-1}{2}
	\sum_{v\in R}(-1)^{v+1}D^2\ell(a,\xi^{2v})\\
	&=\frac{n^{2r-2j}-1}{2}
	\sum_{v\in R}(-1)^{v+1}D^2\ell(a,\xi^{2v}).
\end{align*}

From \eqref{eq:pair}, the cubic coefficient is
\[
\frac{(2(m+\frac{v}{n^j}))^3+(-2(m-\frac{v}{n^j}))^3}{6}D^3\ell(a,\xi^{2v})=\left(8m^2\frac{v}{n^{j}}+\frac{8}{3}\frac{v^3}{n^{3j}}\right)
D^3\ell(a,\xi^{2v})t^3.
\]
Thus the cubic contribution of one pair is
\[
\left(8m^2\frac{v}{n^{j}}+\frac{8}{3}\frac{v^3}{n^{3j}}\right)
D^3\ell(a,\xi^{2v})t^3.
\]

After summation,
\begin{align*}
	[t^3]\log\frac{F_{r}(a,t)}{F_{j}(a,t)}
	={}&\sum_{v\in R}(-1)^{v+1}D^3\ell(a,\xi^{2v})
	\left[
	8\frac{v}{n^j}\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m m^2
	+\frac83\frac{v^3}{n^{3j}}\sum_{m=1}^{\frac{n^{r-j}-1}{2}}(-1)^m
	\right].
\end{align*}
Again,
\[
\sum_{m=1}^{L_0}(-1)^m=0,
\]
so the pure $v^3$ term disappears.

Using the same alternating square sum as before,
\begin{align*}
	[t^3]\log\frac{F_{r}(a,t)}{F_{j}(a,t)}
	&=(n^{2r-2j}-1)
	\sum_{v\in R}(-1)^{v+1}\frac{v}{n^j}D^3\ell(a,\xi^{2v}).
\end{align*}

	The exact differential identity
	\begin{equation}\label{eq:Euler-a4}
		\left(a\frac{\partial}{\partial a}\right)^2\ell(a,z)=D^2\ell(a,z)
	\end{equation}
	follows by splitting $\ell$ into $\log(1-az)+\log(1-z/a)$.  At level $j$,
	\begin{align*}
			\left(a\frac{\partial}{\partial a}\right)^2\log F_{j}(a,t)
		&=\sum_{v\in R}(-1)^{v+1}D^2\ell(a,\xi^{2v} e^{\frac{2v}{n^j}t})\\
		&=\sum_{v\in R}(-1)^{v+1}
		\bigl(D^2\ell(a,\xi^{2v})+\frac{2v}{n^j}tD^3\ell(a,\xi^{2v})\bigr)+O(t^2).
	\end{align*}
	After multiplying by  $(n^{2r-2j}-1)t^2/2$, we have 
	\begin{align*}
	\frac{n^{2r-2j}-1}{2}t^2	\left(a\frac{\partial}{\partial a}\right)^2\log F_{j}(a,t)
	&=\frac{n^{2r-2j}-1}{2}t^2
	\sum_{v\in R}(-1)^{v+1}D^2\ell(a,\xi^{2v})\\
	&\quad +(n^{2r-2j}-1)t^3
	\sum_{v\in  R}(-1)^{v+1}\frac{v}{n^j}D^3\ell(a,\xi^{2v})
	+O(t^4).
\end{align*}

Since the constant and linear terms of $G(a,t)$ were already shown to vanish, we obtain
\[
\log\frac{F_{r}(a,t)}{F_{j}(a,t)}
=\frac{n^{2r-2j}-1}{2}t^2\left(a\frac{\partial}{\partial a}\right)^2\log F_{j}(a,t)+O(t^4),
\]
which is formula \eqref{eq:core4}.

\end{proof}

Exponentiating \eqref{eq:core4} gives
\begin{equation}\label{eq:ratio4}
	\frac{F_{r}(a,t)}{F_{j}(a,t)}
	=1+\frac{n^{2r-2j}-1}{2}t^2\left(a\frac{\partial}{\partial a}\right)^2\log F_{j}(a,t)+O(t^4).
\end{equation}
The product is invariant under $a\mapsto a^{-1}$, hence $a\frac{\partial}{\partial a}F_{j}(1,t)=0$ and
\[
\left(a\frac{\partial}{\partial a}\right)^2\log F_{j}(a,t)\big|_{a=1}
=\frac{\left(\frac{\partial}{\partial a}\right)^2F_{j}(1,t)}{F_{j}(1,t)}.
\]
Thus
\begin{equation}\label{eq:Fdiff4}
	F_{r}(1,t)-F_{j}(1,t)
	=\frac{n^{2r-2j}-1}{2}t^2\left(\frac{\partial}{\partial a}\right)^22F_{j}(1,t)+O(t^4).
\end{equation}
Uniformity in \eqref{eq:ratio4} and Lemma \ref{lem:uniform-Taylor} also give
\begin{equation}\label{eq:F2diff4}
	\left(\frac{\partial}{\partial a}\right)^2F_{r}(1,t)-\left(\frac{\partial}{\partial a}\right)^2F_{j}(1,t)=O(t^2).
\end{equation}

Along \eqref{eq:local-q}, the scalar \eqref{eq:B4} becomes
\begin{align*}
\frac{(1-q(t)^{n^j})^2}{2q(t)^{n^j}}&=\cosh t-1=\frac{t^2}{2}+O(t^4),\\
\frac{(1-q(t)^{n^r})^2}{2q(t)^{n^r}}&=\frac{n^{2r-2j}t^2}{2}+O(t^4).
\end{align*}

Therefore
\begin{equation}\label{eq:cdiff4}
	\frac{(1-q(t)^{n^r})^2}{2q(t)^{n^r}}-\frac{(1-q(t)^{n^j})^2}{2q(t)^{n^j}}=\frac{n^{2r-2j}-1}{2}t^2+O(t^4),\qquad \frac{(1-q(t)^{n^r})^2}{2q(t)^{n^r}}=O(t^2).
\end{equation}

\begin{theorem}[Quartic coefficient stability]\label{thm:stability4}
	For $1\le j<r$,
	\begin{equation}\label{eq:stability4}
		B_{r}(q)\equiv B_{j}(q)\pmod{\Phi_{n^j}(q)^4}.
	\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem \ref{thm:stability4}]
	Using \eqref{eq:B4}, write the exact identity
	\begin{align*}
		B_{r}-B_{j}
		={}&\bigl(F_{r}(1,t)-F_{j}(1,t)\bigr)
		-\left(\frac{n^{2r-2j}-1}{2}t^2+O(t^4)\right)\left(a\frac{\partial}{\partial a}\right)^2F_{j}(1,t)\\
		&-\frac{(1-q(t)^{n^r})^2}{2q(t)^{n^r}}\left(\left(a\frac{\partial}{\partial a}\right)^2F_{r}(1,t)-\left(a\frac{\partial}{\partial a}\right)^2F_{j}(1,t)\right).
	\end{align*}
	The leading terms of the first two expressions cancel by \eqref{eq:Fdiff4} and \eqref{eq:cdiff4}.  The last expression is $O(t^4)$ by \eqref{eq:F2diff4}.  Hence
	\[
	B_{r,4}(q(t))-B_{j,4}(q(t))=O(t^4).
	\]
	A denominator factor at $q=\zeta$ has the form $1-q^{2u}$ with $n\nmid u$.  Since $n^j$ is odd, $\zeta^{2u}=1$ would force $n^j\mid u$ and hence $n\mid u$, a contradiction.  The coefficients are regular at all primitive $n$-th roots. Lemma \ref{lem:local-to-cyclo} proves \eqref{eq:stability4}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:intro-quartic-q}]
	Set
	\[
	D_{r,d}(q)=S_{r,d}(q)-[n]B_r(q)S_{r-1,d}(q^n).
	\]
	The known top-level congruence \eqref{eq:LiWang-top4} gives divisibility by $[n^r]$ and the required fifth cyclotomic power at $j=r$.  Fix $j<r$.  By Theorem \ref{q-local-global},
	\[
	S_{r,d}(q)-[n]B_j(q)S_{r-1,d}(q^n)\equiv0\pmod{\Phi_{n^j}^5}.
	\]
	Thus
	\begin{equation}\label{eq:global-decomp4}
		D_{r,d}(q)=
		\bigl(S_{r,d}(q)-[n]B_j(q)S_{r-1,d}(q^n)\bigr)
		+([n]B_j(q)-[n]B_r(q))S_{r-1,d}(q^n).
	\end{equation}
	The first term has five factors.  By  \eqref{eq:stability4},
	\[
	[n](B_j(q)-B_r(q))
	\equiv0\pmod{[n]\Phi_{n^j}^4}.
	\]
	If $j=1$, the factor $[n]$ supplies the fifth copy of $\Phi_n(q)$.  If $j\ge2$, Lemma \ref{lem:qinteger4} applied at base $q^n$ gives
	\[
	S_{r-1,d}(q^n)\equiv0\pmod{[n^{r-1}]_{q^n}},
	\]
	and $[n][n^{r-1}]_{q^n}=[n^r]_q$ supplies the fifth copy of $\Phi_{n^j}(q)$.  Hence $D_{r,d}(q)$ is divisible by $\Phi_{n^j}^5$ for every $j$.
	
	The factorization
	\[
	[n^r]=\prod_{\substack{m\mid n^r\\m>1}}\Phi_m(q)
	\]
	is square-free.  Therefore
	\[
	\operatorname{lcm}\left([n^r],\Phi_{n}^5(q),\ldots,\Phi_{n^r}^5(q)\right)
	=[n^r]\prod_{j=1}^r\Phi_{n^j}(q)^4,
	\]
	which proves \eqref{eq:intro-quartic-q-01}.
\end{proof}

\section{ Proof of Theorem \ref{thm:intro-A3-01}}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}

Let $p\equiv1\pmod4$ be prime, put
\[
P:=p^r,\qquad Q:=p^{r-1},\qquad
m_r:=\frac{p^r-1}{4},\qquad h_r:=\frac{p^r-1}{2}.
\]
The limit $q\to1$ of \eqref{eq:intro-quartic-q-01} is
\begin{equation}\label{eq:A-classical-d}
	\mathcal{A}_r^{(d)}(p):=\sum_{k=0}^{(p^r-1)/d}(-1)^k(4k+1)\frac{(\frac12)_k^5}{k!^5},
	\qquad d\in\{1,2\}.
\end{equation}
The product modulus in Theorem \ref{thm:intro-quartic-q} satisfies
\begin{equation}\label{eq:qmod-to-p5}
	[p^r]\prod_{j=1}^r\Phi_{p^j}(q)^4=p^{5r}.
\end{equation}
The coefficient has the limit
\begin{equation}\label{eq:coefflimit-A}
	\alpha_{r,d}(q)\longrightarrow p\frac{(\frac12)_{\frac{p^r-1}{4}}^2(1)_{\frac{p^{r-1}-1}{4}}^2}
	{(1)_{\frac{p^r-1}{4}}^2(\frac12)_{\frac{p^{r-1}-1}{4}}^2}\left(1+p^{2r}\left(\frac14H_{\frac{p^r-1}{2}}^{(2)}-\frac18H_{\frac{p^r-1}{4}}^{(2)}
	-\frac{1}{4p^2}H_{\frac{p^{r-1}-1}{2}}^{(2)}+\frac{1}{8p^2}H_{\frac{p^{r-1}-1}{4}}^{(2)}\right)\right),
\end{equation}
where
 $H_N^{(2)}=\sum_{k=1}^Nk^{-2}$.

Define
\[
H_N^{(2),*}:=\sum_{\substack{1\le k\le N\\p\nmid k}}\frac1{k^2}.
\]
Since $\lfloor \dfrac{p^r-1}{2p}\rfloor=\dfrac{p^{r-1}-1}{2}$ and $\lfloor \dfrac{p^r-1}{4p}\rfloor=\dfrac{p^{r-1}-1}{4}$,
\begin{equation}\label{eq:Delta-A-star}
	\frac14H_{\frac{p^r-1}{2}}^{(2)}-\frac18H_{\frac{p^r-1}{4}}^{(2)}
	-\frac{1}{4p^2}H_{\frac{p^{r-1}-1}{2}}^{(2)}+\frac{1}{8p^2}H_{\frac{p^{r-1}-1}{4}}^{(2)}=\frac14H_{\frac{p^r-1}{2}}^{(2),*}-\frac18H_{\frac{p^r-1}{4}}^{(2),*}.
\end{equation}

Summing \eqref{eq:L-functional} from $1$ to $N$ gives the exact identity
\begin{equation}\label{eq:Hstar-L}
	H_N^{(2),*}=L(1)-L(N+1)=-L(N+1).
\end{equation}
Hence
\begin{equation}\label{eq:S-A-L}
	H_{\frac{p^r-1}{4}}^{(2),*}-2H_{\frac{p^r-1}{2}}^{(2),*}=-L(\frac{p^r-1}{4}+1)+2L(\frac{p^r-1}{2}+1).
\end{equation}
Since
\[
\frac{p^r-1}{4}+1=\frac34+\frac{p^r}{4},\qquad \frac{p^r-1}{2}+1=\frac12+\frac{p^r}{2},
\]
and \eqref{eq:L-reflection} gives
\begin{equation}\label{eq:S-A-reflect}
		H_{\frac{p^r-1}{4}}^{(2),*}-2H_{\frac{p^r-1}{2}}^{(2),*}=L\!\left(\frac14-\frac{p^r}{4}\right)+2L\!\left(\frac12+\frac{p^r}{2}\right).
\end{equation}

We need one derivative relation.  By the identity \eqref{eq:morita-distribution}, we obtain
\begin{equation}\label{eq:morita-distribution01}
	\sum_{j=0}^{n-1}
	\operatorname{log}_p\Gamma_p
	\!\left(\frac{x+j}{n}\right)
	=
	\operatorname{log}_p\Gamma_p(x)
	-
	\left(x-\left\lceil\frac{x}{p}\right\rceil\right)
	\log_p(n),
	\qquad x\in\mathbb Z_p,\quad n\geq 1,\quad p\nmid n,
\end{equation}
where $n$ is an integer.
We now show that the right-hand side is an affine function of $x$
on the residue disc
\[
U=\frac14+p\mathbb Z_p.
\]

If $x\in U$, then $x=\frac14+pz$ for some $z\in\mathbb Z_p$.
Consequently,
\[
2x=\frac12+2pz\equiv\frac12\pmod p.
\]
Since $p$ is odd, the number $(p-1)/2$ is an integer in
$\{0,1,\ldots,p-1\}$. Moreover,
\[
2x+\frac{p-1}{2}
\equiv0\pmod p.
\]
Here the last congruence holds because $2$ is a unit in
$\mathbb Z_p$, so $p/2\in p\mathbb Z_p$.
Thus $(p-1)/2$ satisfies both defining conditions for $t_p(2x)$.
By uniqueness,
\begin{equation}\label{eq:fixed-correction}
	t_p(2x)=\frac{p-1}{2},
	\qquad x\in U.
\end{equation}
In particular, this correction integer has the same value
throughout $U$.

It follows from the definition of $\left\lceil\frac{x}{p}\right\rceil$ that  
\[
\left\lceil\frac{x}{p}\right\rceil
=\frac{x+t_p(x)}{p},
\qquad x\in U.
\]
Therefore,
\begin{align*}
	2x-\left\lceil\frac{2x}{p}\right\rceil
	&=2x-\frac{2x+(p-1)/2}{p}\\
	&=\frac{2(p-1)}{p}\,x-\frac{p-1}{2p}\\
	&=\frac{2(p-1)}{p}\left(x-\frac14\right).
\end{align*}
Substituting $n=2, x\mapsto  2x$ into \eqref{eq:morita-distribution01}, we obtain
\begin{equation}\label{eq:local-affine-duplication}
	\operatorname{log}_p\Gamma_p(x)+\operatorname{log}_p\Gamma_p\!\left(x+\frac12\right)-\operatorname{log}_p\Gamma_p(2x)
	=-\frac{2(p-1)}{p}\log_p 2
	\left(x-\frac14\right),
	\qquad x\in U.
\end{equation}
Expanding the right-hand side yields
\begin{align}\label{eq:local-affine-duplication01}
\operatorname{log}_p\Gamma_p(x)+\operatorname{log}_p\Gamma_p\!\left(x+\frac12\right)-\operatorname{log}_p\Gamma_p(2x)=\frac{p-1}{2p}\log_p 2-\frac{2(p-1)}{p}\log_p 2x,
\qquad x\in U.
\end{align}
Both $A$ and $B$ depend only on the fixed prime $p$, and hence
are independent of $x$ throughout $U$.
The essential point is that restricting $x$ to $U$ fixes the
residue class of $2x$ modulo $p$, which in turn fixes
$t_p(2x)$ by \eqref{eq:fixed-correction}.
As a result, $\left\lceil\frac{2x}{p}\right\rceil$, and therefore the correction term
in \eqref{eq:morita-distribution01}, is affine in $x$ on this disc.

Moreover, three derivatives of \eqref{eq:local-affine-duplication01} gives
\[
L'(x)+L'\!\left(x+\frac12\right)=8L'(2x).
\]
At $x=1/4$, reflection yields
\begin{equation}\label{eq:Lprime-dup}
	L'\!\left(\frac12\right)=\frac14L'\!\left(\frac14\right).
\end{equation}
Applying Lemma \ref{lem:2.6} to \eqref{eq:S-A-reflect}, using $L(1/2)=0$ and \eqref{eq:Lprime-dup}, gives
\begin{align}\label{eq:Delta-A-L}
	&\frac14H_{\frac{p^r-1}{2}}^{(2)}-\frac18H_{\frac{p^r-1}{4}}^{(2)}
	-\frac{1}{4p^2}H_{\frac{p^{r-1}-1}{2}}^{(2)}+\frac{1}{8p^2}H_{\frac{p^{r-1}-1}{4}}^{(2)}\notag\\
	&=-\frac18 \left(H_{\frac{p^r-1}{4}}^{(2),*}-2H_{\frac{p^r-1}{2}}^{(2),*}\right)\notag \\
	&\equiv-\frac18 \left(L\!\left(\frac14\right)-\frac{p^r}{4}L'\!\left(\frac14\right)+2L\!\left(\frac12\right)+p^rL'\!\left(\frac12\right)\right)\notag\\
	&=-\frac18L\!\left(\frac14\right)\pmod{p^{2r}}.
\end{align}

Put $m_s=(p^s-1)/4$ for $s\geq 0$. Since
$m_r=pm_{r-1}+(p-1)/4$, the factors divisible by $p$ in
$(\tfrac12)_{m_r}$ and $(1)_{m_r}$ have products
$p^{m_{r-1}}(\tfrac12)_{m_{r-1}}$ and $p^{m_{r-1}}(1)_{m_{r-1}}$,
respectively. Removing these factors and applying the functional
equation of $\Gamma_p$, we obtain
\begin{equation}\label{eq:B-ratio-A}
\frac{(\tfrac12)_{m_r}^2(1)_{m_{r-1}}^2}
     {(1)_{m_r}^2(\tfrac12)_{m_{r-1}}^2}
=\frac{\Gamma_p(\frac{p^r+1}{4})^2\Gamma_p(1)^2}
      {\Gamma_p(\tfrac12)^2\Gamma_p(\frac{p^r+3}{4})^2}.
\end{equation}
Since $1-(p^r+3)/4=1/4-p^r/4$, the reflection formula
\eqref{eq:Gamma-reflection}, together with $\Gamma_p(1)=-1$ and
$\Gamma_p(\tfrac12)^2=-1$ for $p\equiv1\pmod4$, gives
\begin{equation}\label{eq:R-symmetric-A}
\frac{(\tfrac12)_{m_r}^2(1)_{m_{r-1}}^2}
     {(1)_{m_r}^2(\tfrac12)_{m_{r-1}}^2}
=-\left(\Gamma_p\!\left(\frac14+\frac{p^r}{4}\right)
        \Gamma_p\!\left(\frac14-\frac{p^r}{4}\right)\right)^2.
\end{equation}
Applying Lemma~\ref{lem:symmetric-gamma} with $a=1/4$ and $z=p^r/4$ yields
\[
\Gamma_p\!\left(\frac14+\frac{p^r}{4}\right)
\Gamma_p\!\left(\frac14-\frac{p^r}{4}\right)
\equiv \Gamma_p\!\left(\frac14\right)^2
\left(1+L\!\left(\frac14\right)\frac{p^{2r}}{16}\right)
\pmod{p^{4r}}.
\]
Then
\begin{equation}\label{eq:R-A-expand}
	\frac{(\frac12)_{\frac{p^r-1}{4}}^2(1)_{\frac{p^{r-1}-1}{4}}^2}
	{(1)_{\frac{p^r-1}{4}}^2(\frac12)_{\frac{p^{r-1}-1}{4}}^2}\equiv-\Gamma_p\!\left(\frac14\right)^4
	\left(1+\frac{p^{2r}}{8}L\!\left(\frac14\right)\right)
	\pmod{p^{4r}}.
\end{equation}
Combining \eqref{eq:Delta-A-L} and \eqref{eq:R-A-expand} yields the following coefficient identity.

\begin{lemma}\label{thm:pcoeff-A}
	For $p\equiv1\pmod4$ and $r\ge1$,
	\begin{align}\label{eq:pcoeff-A}
	&\frac{(\frac12)_{\frac{p^r-1}{4}}^2(1)_{\frac{p^{r-1}-1}{4}}^2}
	{(1)_{\frac{p^r-1}{4}}^2(\frac12)_{\frac{p^{r-1}-1}{4}}^2}\Biggl\{1+p^{2r}\left(\frac14H_{\frac{p^r-1}{2}}^{(2)}-\frac18H_{\frac{p^r-1}{4}}^{(2)}
	-\frac{1}{4p^2}H_{\frac{p^{r-1}-1}{2}}^{(2)}+\frac{1}{8p^2}H_{\frac{p^{r-1}-1}{4}}^{(2)}\right)\Biggr\}\notag\\
	&\quad\equiv-\Gamma_p\!\left(\frac14\right)^4\pmod{p^{4r}}.
	\end{align}
\end{lemma}

\begin{proof}
	Multiplying \eqref{eq:R-A-expand} by $1+p^{2r}\left(\frac14H_{\frac{p^r-1}{2}}^{(2)}-\frac18H_{\frac{p^r-1}{4}}^{(2)}
	-\frac{1}{4p^2}H_{\frac{p^{r-1}-1}{2}}^{(2)}+\frac{1}{8p^2}H_{\frac{p^{r-1}-1}{4}}^{(2)}\right)$ gives
	\begin{align*}
			&\frac{(\frac12)_{\frac{p^r-1}{4}}^2(1)_{\frac{p^{r-1}-1}{4}}^2}
		{(1)_{\frac{p^r-1}{4}}^2(\frac12)_{\frac{p^{r-1}-1}{4}}^2}\Biggl\{1+p^{2r}\left(\frac14H_{\frac{p^r-1}{2}}^{(2)}-\frac18H_{\frac{p^r-1}{4}}^{(2)}
		-\frac{1}{4p^2}H_{\frac{p^{r-1}-1}{2}}^{(2)}+\frac{1}{8p^2}H_{\frac{p^{r-1}-1}{4}}^{(2)}\right)\Biggr\}\notag\\
	&\quad\equiv-\Gamma_p(1/4)^4
	\left[1+p^{2r}\left(\frac18L(1/4)-\frac18L(1/4)\right)
	-\frac{p^{4r}}{64}L(1/4)^2\right]\\
	&\quad\equiv-\Gamma_p(1/4)^4\pmod{p^{4r}}.
\end{align*}
	  This proves \eqref{eq:pcoeff-A}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:intro-A3-01}]

Letting $n=p$ and $q\to1$ in Theorem \ref{thm:intro-quartic-q} gives
\begin{align}\label{eq:A-intermediate}
	\mathcal{A}_r^{(d)}(p)
	&\equiv p\frac{(\frac12)_{\frac{p^r-1}{4}}^2(1)_{\frac{p^{r-1}-1}{4}}^2}
	{(1)_{\frac{p^r-1}{4}}^2(\frac12)_{\frac{p^{r-1}-1}{4}}^2}\notag\\
	&\quad\times\Biggl\{1+p^{2r}\left(\frac14H_{\frac{p^r-1}{2}}^{(2)}-\frac18H_{\frac{p^r-1}{4}}^{(2)}
	-\frac{1}{4p^2}H_{\frac{p^{r-1}-1}{2}}^{(2)}+\frac{1}{8p^2}H_{\frac{p^{r-1}-1}{4}}^{(2)}\right)\Biggr\}\mathcal{A}_{r-1}^{(d)}(p)
	\pmod{p^{5r}}.
\end{align}

Since Morita's $p$-adic gamma function takes values in
$\mathbb Z_p^\times$, we have
\[
v_p(-p\Gamma_p\!\left(\frac14\right)^4)=1.
\]

Set
\begin{align}
	C_s=p\frac{(\frac12)_{\frac{p^s-1}{4}}^2(1)_{\frac{p^{s-1}-1}{4}}^2}
	{(1)_{\frac{p^s-1}{4}}^2(\frac12)_{\frac{p^{s-1}-1}{4}}^2}
	\times\Biggl\{1+p^{2s}\left(\frac14H_{\frac{p^s-1}{2}}^{(2)}-\frac18H_{\frac{p^s-1}{4}}^{(2)}
	-\frac{1}{4p^2}H_{\frac{p^{s-1}-1}{2}}^{(2)}+\frac{1}{8p^2}H_{\frac{p^{s-1}-1}{4}}^{(2)}\right)\Biggr\}.
\end{align}
Applying \eqref{eq:A-intermediate}, we obtain
\begin{equation}\label{eq:induction-variable}
	\mathcal{A}_s^{(d)}(p)\equiv C_s\mathcal{A}_{s-1}^{(d)}(p)\pmod{p^{5s}}
	\qquad(s\ge1).
\end{equation}
By lemma \ref{thm:pcoeff-A},
\begin{equation}\label{eq:induction-coefficient}
	C_s\equiv -p\Gamma_p(1/4)^4\pmod{p^{4s+1}}.
\end{equation}

Consequently, there exist $u_s,v_s\in\mathbb Z_p$ such that
\[
C_s=-p\Gamma_p(1/4)^4+p^{4s+1}u_s,
\qquad
\mathcal{A}_s^{(d)}(p)=C_s\mathcal{A}_{s-1}^{(d)}(p)+p^{5s}v_s.
\]
Substituting the first equality into the second gives
\begin{equation}\label{eq:induction-error}
	\mathcal{A}_s^{(d)}(p)
	=-p\Gamma_p(1/4)^4\mathcal{A}_{s-1}^{(d)}(p)
	+p^{4s+1}u_s\mathcal{A}_{s-1}^{(d)}(p)
	+p^{5s}v_s.
\end{equation}

We prove simultaneously, by induction on $s\ge1$, that
\begin{equation}\label{eq:induction-claims}
	\mathcal{A}_s^{(d)}(p)\equiv -p\Gamma_p(1/4)^4\mathcal{A}_{s-1}^{(d)}(p)\pmod{p^{5s}}
	\qquad\text{and}\qquad
	\mathcal{A}_s^{(d)}(p)\in p^s\mathbb Z_p.
\end{equation}
The second assertion is equivalent to $v_p(\mathcal{A}_s^{(d)}(p))\ge s$.
It provides the additional divisibility needed to replace
$C_{s+1}$ by $-p\Gamma_p(1/4)^4$ at the next level.

Since $\mathcal{A}_0^{(d)}(p)=1$, the equation \eqref{eq:induction-error} yields
\[
\mathcal{A}_1^{(d)}(p)=-p\Gamma_p(1/4)^4+p^5u_1+p^5v_1
=-p\Gamma_p(1/4)^4+p^5(u_1+v_1).
\]
Hence
\[
\mathcal{A}_1^{(d)}(p)\equiv -p\Gamma_p(1/4)^4\mathcal{A}_0^{(d)}(p)\pmod{p^5}.
\]
Furthermore,  we obtain
\[
\mathcal{A}_1^{(d)}(p)
\in p\mathbb Z_p.
\]

Let $r\ge2$ and assume that 
\[
\mathcal{A}_{r-1}^{(d)}(p)\in p^{r-1}\mathbb Z_p.
\]
Therefore, there exists $b_{r-1}\in\mathbb Z_p$ such that
\begin{align}\label{A_r-1_introduction}
\mathcal{A}_{r-1}^{(d)}(p)=p^{r-1}b_{r-1}.
\end{align}

Applying \eqref{eq:induction-error} at level $r$ gives
\begin{align*}
		\mathcal{A}_r^{(d)}(p)
	&=-p\Gamma_p(1/4)^4\mathcal{A}_{r-1}^{(d)}(p)
	+p^{4r+1}u_r\mathcal{A}_{r-1}^{(d)}(p)
	+p^{5r}v_r\\
	&=-p\Gamma_p(1/4)^4\mathcal{A}_{r-1}^{(d)}(p)
	+p^{4r+1}u_rp^{r-1}b_{r-1}
	+p^{5r}v_r\\
	&=-p\Gamma_p(1/4)^4\mathcal{A}_{r-1}^{(d)}(p)
	+p^{5r}u_rb_{r-1}
	+p^{5r}v_r\\
	&=-p\Gamma_p(1/4)^4\mathcal{A}_{r-1}^{(d)}(p)
	+p^{5r}\bigl(u_rb_{r-1}+v_r\bigr).
\end{align*}
Since $u_rb_{r-1}+v_r\in\mathbb Z_p$, it follows that
\begin{equation}\label{eq:induction-conclusion}
	\mathcal{A}_r^{(d)}(p)\equiv -p\Gamma_p(1/4)^4\mathcal{A}_{r-1}^{(d)}(p)\pmod{p^{5r}}.
\end{equation}

To complete the induction, we must also verify that
$A_r\in p^r\mathbb Z_p$. Combining \eqref{eq:induction-error} with \eqref{A_r-1_introduction}, we obtain
\begin{align*}
	\mathcal{A}_r^{(d)}(p)
	&=-p\Gamma_p(1/4)^4p^{r-1}b_{r-1}
	+p^{5r}\bigl(u_rb_{r-1}+v_r\bigr)\\
	&=p^r\Bigl(
	\eta b_{r-1}
	+p^{4r}\bigl(u_rb_{r-1}+v_r\bigr)
	\Bigr).
\end{align*}
Hence
\[
A_r\in p^r\mathbb Z_p,
\qquad\text{or equivalently}\qquad
v_p(A_r)\ge r.
\]
Both assertions in \eqref{eq:induction-claims} have now
been established at level $r$, completing the induction.

This completes the proof of Theorem \ref{thm:intro-A3-01}.

\end{proof}

\section{Proof of Theorem \ref{thm:intro-cubic-q}}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}

Assume in this section and the next two sections that
\begin{equation}\label{eq:cubic-assumption}
	n>1,\qquad n\equiv1\pmod3.
\end{equation}

For $d\in\{1,3\}$ define
\begin{align}
	c_k(q)&=[6k+1]\frac{(q;q^3)_k^6}{(q^3;q^3)_k^6}q^{3k},\notag\\
	\mathcal{T}_{r,d}(q)
	&={\sum}_{k=0}^{(n^r-1)/d}	c_k(q),\label{eq:S3}\\
\mathcal{T}_{r-1,d}(q^n)
	&={\sum}_{k=0}^{(n^{r-1}-1)/d}	c_k(q^n).
	\label{eq:T3}
\end{align}
Define
\begin{equation}\label{eq:A3q}
	\Omega_{s}(q):=
	\frac{(q^2;q^3)_{(n^s-1)/3}^3(q^{3n};q^{3n})_{(n^{s-1}-1)/3}^3}
	{(q^3;q^3)_{(n^s-1)/3}^3(q^{2n};q^{3n})_{(n^{s-1}-1)/3}^3},
\end{equation}
\begin{align}
	H_{s,3}(q):={}&\sum_{h=1}^{(n^{s}-1)/3}
	\left(\frac{q^{3h-1}}{[3h-1]^2}-\frac{q^{3h}}{[3h]^2}\right)\nonumber\\
	&-\sum_{h=1}^{(n^{s-1}-1)/3}
	\left(\frac{q^{3nh-n}}{[3nh-n]^2}-\frac{q^{3nh}}{[3nh]^2}\right),\label{eq:H3q}
\end{align}
and
\begin{equation}\label{eq:Lambda3}
	\Lambda_{s}(q):=[n]\Omega_{s}(q)
	\bigl(1+[n^s]^2(2-q^{n^s})H_{s,3}(q)\bigr).
\end{equation}
Li and Wang~\cite[Theorem~1.4]{LiWang} obtained the following congruence.
\begin{equation}\label{eq:LiWang-top3}
	G_{r,d}(q)\equiv\Lambda_{r}(q)G_{r-1,d}(q^n)
	\pmod{[n^r]\Phi_{n^r}(q)^4}.
\end{equation}

For fixed $r$ and $d$ define
\begin{align}
	\mathcal{G}_{r,d}(a,b;q)&=\sum_{k=0}^{(n^r-1)/d}[6k+1]
	\frac{(aq,q/a,bq,q/b;q^3)_k(q;q^3)_k^2}
	{(aq^3,q^3/a,bq^3,q^3/b;q^3)_k(q^3;q^3)_k^2}q^{3k},\label{eq:F3ab}\\
		\mathcal{G}_{r-1,d}(a,b;q^n)&=\sum_{k=0}^{(n^{r-1}-1)/d}[6k+1]_{q^n}
	\frac{(aq^n,q^n/a,bq^n,q^n/b;q^{3n})_k}{(aq^{3n},q^{3n}/a,bq^{3n},q^{3n}/b;q^{3n})_k}\nonumber\\
	&\hspace{30mm}\times\frac{(q^n;q^{3n})_k^2}{(q^{3n};q^{3n})_k^2}q^{3nk}.\notag
\end{align}
Set
\begin{equation}\label{eq:Psi3}
	\Psi_{s,3}(x;q)=
	\frac{(xq^2,q^2/x,q^2;q^3)_{(n^s-1)/3}(xq^{3n},q^{3n}/x,q^{3n};q^{3n})_{(n^{s-1}-1)/3}}
	{(xq^3,q^3/x,q^3;q^3)_{(n^s-1)/3}(xq^{2n},q^{2n}/x,q^{2n};q^{3n})_{(n^{s-1}-1)/3}}.
\end{equation}
Use $\Delta_j(x)$ from \eqref{eq:Delta4} and define
\begin{equation}\label{eq:Theta3}
	\Theta_j(a,b):=[n]\frac{\Delta_j(b)(-1-a^2+aq^{n^j})}{(a-b)(1-ab)}.
\end{equation}

Set
\begin{equation}\label{eq:c3}
	c_{s,3}(q):=\frac{(1-q^{N_s})^2(2-q^{N_s})}{2},
\end{equation}
and
\begin{equation}\label{eq:B3}
	B_{s,3}(q):=\Psi_{s,3}(1;q)-\frac{(1-q^{n^s})^2(2-q^{n^s})}{2}\left.\frac{\partial^2\Psi_{s,3}(x;q)}{\partial x^2}\right|_{x=1}.
\end{equation}

\begin{lemma}\label{lem:CRT-limit5}
	For every $1\le j\le r$ and $d\in\{1,3\}$,
	\begin{equation}\label{eq:local5-34}
		\mathcal{T}_{j,d}(q)\equiv [n]B_{j,3}(q)\mathcal{T}_{j-1,d}(q^n)
		\pmod{\Phi_{n^j}(q)^5},
	\end{equation}
	where $\mathcal{T}_{j,d}(q)$ is defined in \eqref{T_r-d-01}.

\end{lemma}

\begin{proof}
Applying Li and Wang~\cite[Theorem~3.1]{LiWang} with $r$ replaced by $j$,
we obtain, modulo $(1-aq^{n^j})(a-q^{n^j})(1-bq^{n^j})(b-q^{n^j})$,
\begin{align}\label{Lemma-4.1-02}
	&\mathcal{G}_{j,d}(a,b;q)\equiv
	\left\{
	\Theta_j(a,b)\Psi_{j,3}(b;q)
	+\Theta_j(b,a)\Psi_{j,3}(a;q)
	\right\}\times \mathcal{G}_{j-1,d}(a,b;q^n)
\end{align}	

It remains to insert the factor $\Phi_{n^j}(q)$.
Applying Lemma~\ref{lem:qinteger4} with $N=n^j$, $l=3$, $h=1$
and $c=1$, we obtain
\[
 \mathcal G_{j,d}(a,b;q)\equiv0\pmod{[n^j]_q},
\]
and hence the left-hand side of \eqref{Lemma-4.1-02} vanishes
modulo $\Phi_{n^j}(q)$. Both interpolation coefficients on the
right-hand side contain the factor $[n]_q$. If $j=1$, this factor
alone is divisible by $\Phi_n(q)$. If $j\ge2$, the same lemma
with $N=n^{j-1}$ and base $q^n$ gives
\[
 \mathcal G_{j-1,d}(a,b;q^n)\equiv0\pmod{[n^{j-1}]_{q^n}}.
\]
The required factor now follows from
\[
 [n]_q[n^{j-1}]_{q^n}
 =\frac{1-q^n}{1-q}\frac{1-q^{n^j}}{1-q^n}
 =[n^j]_q\equiv0\pmod{\Phi_{n^j}(q)}.
\]
Since $\Phi_{n^j}(q)$ is coprime to
$(1-aq^{n^j})(a-q^{n^j})(1-bq^{n^j})(b-q^{n^j})$,
we obtain, modulo
$\Phi_{n^j}(q)(1-aq^{n^j})(a-q^{n^j})(1-bq^{n^j})(b-q^{n^j})$,
\begin{align}\label{Lemma-4.1-01}
	&\mathcal{G}_{j,d}(a,b;q)\equiv
	\left\{
	\Theta_j(a,b)\Psi_{j,3}(b;q)
	+\Theta_j(b,a)\Psi_{j,3}(a;q)
	\right\}\times \mathcal{G}_{j-1,d}(a,b;q^n).
\end{align}

	Letting $b\to 1$ in \eqref{Lemma-4.1-01}, we obtain: modulo $\Phi_{n^j}(q)^3(1-aq^{n^j})(a-q^{n^j})$,	
	\begin{align}\label{Lemma-4.2-01}
		&\mathcal{G}_{j,d}(a,1;q)\equiv
		\left\{\Theta_j(a,1)\Psi_{j,3}(1;q)
		+\Theta_j(1,a)\Psi_{j,3}(a;q)
		\right\}\times \mathcal{G}_{j-1,d}(a,1;q^n).
	\end{align}

	By the L'H\^{o}pital rule, we have
	\begin{align*}
		&\lim_{a\to 1}\bigl(\Theta_j(a,1)\Psi_{j,3}(1;q)
		+\Theta_j(1,a)\Psi_{j,3}(a;q)\bigr)\\
		&\quad=[n]\left(\Psi_{j,3}(1;q)-\frac{(1-q^{n^j})^2(2-q^{n^j})}{2}\left.\frac{\partial^2\Psi_{j,3}(x;q)}{\partial x^2}\right|_{x=1}\right)\\
		&\quad=[n]B_{j,3}(q)\\
		&\quad=[n]\Psi_{j,3}(1;q)
		\Bigg\{
		1+[n^j]^2(2-q^{n^j})\\
		&\quad\quad\times\left(
		\sum_{h=1}^{(n^{j}-1)/3}
		\left(\frac{q^{3h-1}}{[3h-1]^2}-\frac{q^{3h}}{[3h]^2}\right)
		-\sum_{h=1}^{(n^{j-1}-1)/3}
		\left(\frac{q^{3nh-n}}{[3nh-n]^2}-\frac{q^{3nh}}{[3nh]^2}\right)
		\right)\Bigg\}\\
		&\quad=[n]\Omega_{j}(q)
		\bigl(1+[n^j]^2(2-q^{n^j})H_{j,3}(q)\bigr).
	\end{align*}
	
	The $q$-congruence \eqref{eq:local5-34} follows by taking the limit as $a\to 1$ in \eqref{Lemma-4.2-01} and applying the preceding limit formula.

\end{proof}

Fix a primitive $n^j$th root of unity $\zeta$ and introduce the local
parameter
\[
q(t)=\zeta e^{t/{n^j}},\qquad Q=q(t)^{n^j}=e^t.
\]
Since $q(t)-\zeta=\zeta t/{n^j}+O(t^2)$, an $O(t^5)$ estimate for a regular
rational function is equivalent to divisibility by $\Phi_{n^j}(q)^5$ at the
root $q=\zeta$. 
For fixed $\ell\geq0$ and $0\leq s\leq \frac{n^j-1}{3}$, let
\[
V_{\ell,s}(t):=\frac{c_{\ell n^j+s}(q(t))}{c_{\ell n^j}(q(t))}.
\]
Through a simple simplification, we obtain
\begin{equation}\label{eq:normalized-block}
	V_{\ell,s}(t)=\frac{1-{q(t)}^{6ln^j+6s+1}}{1-{q(t)}^{6ln^j+1}}
	\left(\frac{({q(t)}^{3ln^j+1};q(t)^3)_s}{(({q(t)}^{3ln^j+3};q(t)^3)_s}\right)^6{q(t)}^{3s}.
\end{equation}
For $0\leq u<s\leq \frac{n^j-1}{3}$, the roots $\zeta^{1+3u}$ and
$\zeta^{3+3u}$ are different from $1$.  Consequently, all finite products
in \eqref{eq:normalized-block} admit analytic logarithmic expansions at
$t=0$.

\begin{lemma}\label{lem:slope-moments}
	Let $\xi\ne1$ and suppose that $\lambda_1,\ldots,\lambda_6$ and
	$\lambda$ satisfy
	\[
	\sum_{i=1}^{6}(\lambda_i-\lambda)^\nu=0
	\qquad(1\leq\nu\leq4).
	\]
	Then, uniformly for $u$ in a fixed finite set,
	\[
	\prod_{i=1}^{6}\bigl(1-\xi e^{(\lambda_i+u)t}\bigr)
	=\bigl(1-\xi e^{(\lambda+u)t}\bigr)^6\bigl(1+O(t^5)\bigr).
	\]
\end{lemma}

\begin{proof}
	Because $\xi\ne1$, the analytic logarithm of every factor is defined
	near $t=0$.  In the Taylor expansion of
	\[
	\log\bigl(1-\xi e^{st}\bigr),
	\]
	the coefficient of $t^r$ is a constant depending only on $\xi$ times
	$s^r$.  Thus the difference between the logarithms of the two sides has
	$t^r$ coefficient proportional to
	\[
	\sum_{i=1}^{6}(\lambda_i+u)^r-6(\lambda+u)^r.
	\]
	For $1\leq r\leq4$, expanding each power around $\lambda+u$ expresses
	this quantity as a linear combination of
	$\sum_i(\lambda_i-\lambda)^h$ with $1\leq h\leq r$.  Each such sum is
	zero by hypothesis.  The logarithmic difference is therefore $O(t^5)$,
	and exponentiation proves the result.
\end{proof}

Let
\[
a_\ell=3\ell,\qquad b_\ell=-(3\ell+1),
\]
and consider the sextic
\[
\mathcal P_\ell(z)=z^6+C_\ell z+D_\ell,
\qquad
C_\ell=-\frac{a_\ell^6-b_\ell^6}{a_\ell-b_\ell},
\qquad D_\ell=-a_\ell^6-C_\ell a_\ell.
\]
Both $a_\ell$ and $b_\ell$ are roots.  Denote the other four roots,
with multiplicity, by $\rho_1,\ldots,\rho_4$, and set
\[
\delta_1=a_\ell,\quad\delta_2=b_\ell,\quad
\delta_{i+2}=\rho_i\quad(1\leq i\leq4).
\]
Newton's identities give
\begin{equation}\label{eq:delta-moments}
	\sum_{i=1}^{6}\delta_i^\nu=0\qquad(1\leq\nu\leq4),
\end{equation}
because the coefficients of $z^5,z^4,z^3,z^2$ in $\mathcal P_\ell$ all
vanish.  In particular, $\sum_{i=1}^{4}\rho_i=1$.

Put $p_\ell=3\ell+1/{n^j}$ and define
\[
B_i(t):=\zeta e^{(p_\ell+\rho_i)t}\qquad(1\leq i\leq4),
\]
and hence
\begin{equation}\label{eq:balancing}
 B_1B_2B_3B_4
 =\zeta^4\exp\!\left(\left(4p_\ell+\sum_{i=1}^4\rho_i\right)t\right)
 =q(t)^{(12\ell+1)n^j+4}.
\end{equation}

Define the terminating very-well-poised Jackson summand
\begin{align}\label{eq:Jackson-summand}
	J_{\ell,s}(t)=
	&\frac{1-{q(t)}^{6ln^j+6s+1}}{1-{q(t)}^{6ln^j+1}}\notag\\
	&\times\!\!\frac{({q(t)}^{6ln^j+1},B_1,B_2,B_3,B_4,{q(t)}^{1-n^j};q(t)^3)_sq(t)^{3s}}
	{(q(t)^3,{q(t)}^{6ln^j+4}/B_1,{q(t)}^{6ln^j+4}/B_2,{q(t)}^{6ln^j+4}/B_3,{q(t)}^{6ln^j+4}/B_4,{q(t)}^{(6l+1)n^j+3};q(t)^3)_s},
\end{align}
where $0\leq s\leq \frac{n^j-1}{3}$, and let $\mathcal J_\ell(t):=\sum_{s=0}^{\frac{n^j-1}{3}}J_{\ell,s}(t)$.

\begin{lemma}\label{lem:termwise-matching}
	For every $0\leq s\leq \frac{n^j-1}{3}$,
	\[
	V_{\ell,s}(t)-J_{\ell,s}(t)=O(t^5).
	\]
	Consequently,
	\begin{equation}\label{eq:block-to-Jackson}
		\sum_{s=0}^{m}V_{\ell,s}(t)=\mathcal J_\ell(t)+O(t^5).
	\end{equation}
\end{lemma}

\begin{proof}
	The very-well-poised prefactor $\frac{1-{q(t)}^{6ln^j+6s+1}}{1-{q(t)}^{6ln^j+1}}$ is identical in
	\eqref{eq:normalized-block} and \eqref{eq:Jackson-summand}, so it remains
	to compare the Pochhammer factors.  At the $u$th numerator factor
	($0\leq u<s$), the six factors in the block have common root
	$\zeta^{1+3u}\ne1$ and common central slope $p_\ell+3u/{n^j}$.  The six
	Jackson numerator slopes are obtained from this central slope by adding
	$\delta_1,\ldots,\delta_6$: these correspond, respectively, to the
	parameters $q(t)^{6ln^j+1},B_1,\ldots,B_4,{q(t)}^{1-n^j}$.  Lemma~\ref{lem:slope-moments},
	together with \eqref{eq:delta-moments}, shows that the relative error is
	$1+O(t^5)$.
	
	For denominator factors the common root is $\zeta^{3+3u}\ne1$ and the
	central slope is $3\ell+3/{n^j}+3u/{n^j}$.  The Jackson slope deviations are now
	$-\delta_1,\ldots,-\delta_6$.  Their first four power sums also vanish,
	so the same lemma applies.  There are only finitely many factors because
	$s\leq \frac{n^j-1}{3}$, proving the termwise estimate.  Summing over $s$ gives
	\eqref{eq:block-to-Jackson}.
\end{proof}

By \eqref{eq:balancing}, Jackson's terminating
$ {}_8\phi_7$ summation~\cite[Eq.~(II.22)]{GasperRahman} gives
\begin{equation}\label{eq:Jackson-product}
	\mathcal J_\ell(t)=
	\frac{({q(t)}^{6ln^j+4},{q(t)}^{6ln^j+4}/(B_1B_2),{q(t)}^{6ln^j+4}/(B_1B_3),{q(t)}^{6ln^j+4}/(B_2B_3);q(t)^3)_{\frac{n^j-1}{3}}}
	{({q(t)}^{6ln^j+4}/B_1,{q(t)}^{6ln^j+4}/B_2,{q(t)}^{6ln^j+4}/B_3,{q(t)}^{6ln^j+4}/(B_1B_2B_3);q(t)^3)_{\frac{n^j-1}{3}}}.
\end{equation}

\begin{lemma}\label{lem:product-transfer}
	For every $\ell\geq0$,
	\[
	c_{\ell n^j}(q(t))\mathcal J_\ell(t)
	-c_\ell(e^t)\mathcal J_0(t)=O(t^5).
	\]
\end{lemma}

\begin{proof}
	We give the logarithmic calculation in detail.  The last factor of
	$({q(t)}^{6ln^j+4};q(t)^3)_{\frac{n^j-1}{3}}$ is
	\[
	1-{q(t)}^{(6l+1)n^j}=[6\ell+1]_{q^{n^j}}(1-q^{n^j}).
	\]
	This is the unique zero factor in the Jackson product.  Moreover, after
	splitting the quotient
	\[
	\frac{(q;q^3)_{\ell n^j}}{(q^3;q^3)_{\ell n^j}}
	\]
	into $\ell$ complete $E$-blocks, its zero-factor contribution is exactly
	\[
	\left(\frac{(q^{n^j};q^{3n^j})_\ell}{(q^{3n^j};q^{3n^j})_\ell}\right)^6,
	\]
	which is the Pochhammer part of $c_\ell(q^{n^j})$.  Thus all zero factors in
	the two sides cancel exactly.  The quotient
	\[
	\mathcal R_\ell(t):=
	\frac{c_{\ell E}(q(t))\mathcal J_\ell(t)}
	{c_\ell({q(t)}^{n^j})\mathcal J_0(t)}
	\]
	is consequently an analytic unit at $t=0$ satisfying
	$\mathcal R_\ell(0)=1$.
	
	For $\xi\ne1$, write
	\[
	g(\xi)=\frac{\xi}{1-\xi},\qquad
	h(\xi)=\frac{\xi}{(1-\xi)^2},\qquad
	k(\xi)=\frac{\xi(1+\xi)}{(1-\xi)^3}.
	\]
	Then
	\begin{equation}\label{eq:log-expansion}
		\log(1-\xi e^{\lambda t})
		=\log(1-\xi)-\lambda g(\xi)t
		-\frac{\lambda^2}{2}h(\xi)t^2
		-\frac{\lambda^3}{6}k(\xi)t^3+O(t^4).
	\end{equation}
	For $\xi=\zeta^u$, reflection $u\mapsto E-u$ gives
	\begin{equation}\label{eq:reflection}
		\begin{aligned}
			g(\zeta^{E-u})&=-1-g(\zeta^u),\\
			h(\zeta^{E-u})&=h(\zeta^u),\\
			k(\zeta^{E-u})&=-k(\zeta^u).
		\end{aligned}
	\end{equation}
	
	To compute the coefficients in \eqref{eq:log-expansion}, first
	symmetrize \eqref{eq:Jackson-product}.  
	
Taking logarithms on both sides of \eqref{eq:Jackson-product}, we obtain	
\begin{equation}\label{eq:symmetrized-Jackson-01}
	\begin{aligned}
		\log\mathcal J_\ell={}&\log({q(t)}^{6ln^j+4};q(t)^3)_{\frac{n^j-1}{3}}+\log({q(t)}^{6ln^j+4}/(B_1B_2);q(t)^3)_{\frac{n^j-1}{3}}\\
		&+\log({q(t)}^{6ln^j+4}/(B_1B_3);q(t)^3)_{\frac{n^j-1}{3}}+\log({q(t)}^{6ln^j+4}/(B_2B_3);q(t)^3)_{\frac{n^j-1}{3}}\\
		&-\sum_{i=1}^{3}\log({q(t)}^{6ln^j+4}/B_i;q(t)^3)_{\frac{n^j-1}{3}}-\log({q(t)}^{6ln^j+4}/{B_1B_2B_3};q(t)^3)_{\frac{n^j-1}{3}}.
	\end{aligned}
\end{equation}

	The finite-product inversion	identity
\begin{align}\label{eq:inversion-01}
	\left(\frac{{q(t)}^{4-n^j}}{Y};q(t)^3\right)_{\frac{n^j-1}{3}}
	=(-1)^{\frac{n^j-1}{3}}Y^{-\frac{n^j-1}{3}}{q(t)}^{-\frac{(n^j-1)(n^j-4)}{6}}(Y;q(t)^3)_{\frac{n^j-1}{3}}.
\end{align}	
gives 	
\begin{align*}
	&({q(t)}^{6ln^j+4}/{B_1B_2B_3};q(t)^3)_{\frac{n^j-1}{3}}\\
	&=(\frac{{q(t)}^{4-n^j}}{q^{6ln^j+4}/B_4};q(t)^3)_{\frac{n^j-1}{3}}\\
	&=(-1)^{\frac{n^j-1}{3}}(q^{6ln^j+4}/B_4)^{-\frac{n^j-1}{3}}{q(t)}^{-\frac{(n^j-1)(n^j-4)}{6}}(q^{6ln^j+4}/B_4;q(t)^3)_{\frac{n^j-1}{3}},
	\end{align*}
after taking logarithms, it reads
\begin{align}\label{eq:inversion-log}
	&\log({q(t)}^{6ln^j+4}/{B_1B_2B_3};q(t)^3)_{\frac{n^j-1}{3}}\notag\\
	&=\log(q^{6ln^j+4}/B_4;q(t)^3)_{\frac{n^j-1}{3}}-\frac{n^j-1}{3}\log(q^{6ln^j+4}/B_4)-\frac{(n^j-1)(n^j-4)}{6}\log(q(t))+C,
\end{align}
where $C$ is independent of $t$.  It includes the logarithm of
$(-1)^m$ and possible branch constants; all such terms are irrelevant
when Taylor coefficients in $t$ are compared.	
	
If $\{i,j,k,l\}=\{1,2,3,4\}$, then the balancing relation implies
\[
\frac{{q(t)}^{6ln^j+4}}{B_kB_l}
=\frac{B_iB_j}{q(t)^{(6l+1)n^j}}
=\frac{q(t)^{4-n^j}}{{q(t)}^{6ln^j+4}/(B_iB_j)}.
\]
Thus complementary pairs are related by the inversion formula.  Applying
\eqref{eq:inversion-01} to the complementary pairs
$(12,34)$, $(13,24)$, and $(14,23)$ converts the three pair terms in
\eqref{eq:symmetrized-Jackson-01} into
\begin{align}
	&\frac12\sum_{1\leq i<j\leq4}
	\log(\frac{{q(t)}^{6ln^j+4}}{B_iB_j};q(t)^3)_{\frac{n^j-1}{3}} \notag\\
	&\quad +\frac m2\left\{
	\log\!\left(\frac{{q(t)}^{6ln^j+4}}{B_1B_2}\right)
	+\log\!\left(\frac{{q(t)}^{6ln^j+4}}{B_1B_3}\right)
	-\log\!\left(\frac{{q(t)}^{6ln^j+4}}{B_1B_4}\right)
	\right\}
	+\frac{m(m-1)}4\log R+C.
	\label{eq:pair-step}
\end{align}	
For brevity, write $E=n^j$, $m=(E-1)/3$, $A=q(t)^{6\ell E+4}$
and $P=B_1B_2B_3B_4$. By \eqref{eq:balancing},
$A^3/P=q(t)^{(6\ell-1)E+8}$. Substituting
\eqref{eq:inversion-log} and \eqref{eq:pair-step} into
\eqref{eq:symmetrized-Jackson-01}, we find that the monomial terms
contribute, up to a constant independent of $t$,
\[
\begin{aligned}
& m\log\frac{A}{B_4}
 +\frac m2\log\frac{AB_4}{B_1B_2B_3}
 +\frac{(E-1)(E-4)}4\log q(t)\\
&\quad=\frac m2\log\frac{A^3}{P}
 +\frac{(E-1)(E-4)}4\log q(t)\\
&\quad=\frac{(E-1)(12\ell E+E+4)}{12}\log q(t).
\end{aligned}
\]
Thus
\begin{equation}\label{eq:symmetrized-Jackson}
\begin{aligned}
 \log\mathcal J_\ell
  ={}&\log(A;q(t)^3)_m
   +\frac12\sum_{1\le i<h\le4}\log(A/(B_iB_h);q(t)^3)_m\\
 &-\sum_{i=1}^{4}\log(A/B_i;q(t)^3)_m\\
 &+\frac{(n^j-1)(6\ell n^j+1)}6\log q(t)
   +\frac{(n^j-1)(n^j+2)}{12}\log q(t)+C,
\end{aligned}
\end{equation}
where $C$ is independent of $t$.

	For each $1\leq r<E$, put $x=r/E$.  Let $\mu_\nu(r)$ be the sum of the
	$\nu$th powers of the numerator slopes minus the corresponding sum for
	the denominator slopes, after all factors with root $\zeta^r$ in
	$\log\mathcal R_\ell$ have been collected.  Denote by
	$C_\nu(r)$ the contribution of the complete $E$-blocks and by $J_\nu(r)$
	the remaining Jackson contribution.  Thus
	\[
	\mu_\nu(r)=C_\nu(r)+J_\nu(r).
	\]
	
For a fixed $r$, the numerator slopes contributed by one complete collection
of blocks are
\[
3v+x+\alpha_r, \qquad 0\le v\le \ell-1,
\]
and the corresponding denominator slopes are
\[
3v+x+\beta_r, \qquad 0\le v\le \ell-1.
\]
Each of these slopes occurs with multiplicity $6$.  Here the shifts are
determined solely by the residue class of $r$ modulo $3$:
\[
\begin{array}{c|ccc}
	r\pmod{3} & 0 & 1 & 2\\ \hline
	\alpha_r & 1 & 0 & 2\\
	\beta_r  & 0 & 2 & 1
\end{array}.
\]
Consequently, the contribution of the complete $E$-blocks to the $\nu$th
power sum is
\begin{align}
	C_\nu(r)
	&=6\sum_{v=0}^{\ell-1}
	\left\{\bigl(3v+x+\alpha_r\bigr)^\nu
	-\bigl(3v+x+\beta_r\bigr)^\nu\right\}.
	\label{eq:complete-E-blocks}
\end{align}
Equivalently, writing the three residue classes separately gives
\[
C_\nu(r)=
\begin{cases}
	\displaystyle
	6\sum_{v=0}^{\ell-1}\!\left\{(3v+x+1)^\nu-(3v+x)^\nu\right\},
	& r\equiv0\pmod 3,\\[1.1em]
	\displaystyle
	6\sum_{v=0}^{\ell-1}\!\left\{(3v+x)^\nu-(3v+x+2)^\nu\right\},
	& r\equiv1\pmod 3,\\[1.1em]
	\displaystyle
	6\sum_{v=0}^{\ell-1}\!\left\{(3v+x+2)^\nu-(3v+x+1)^\nu\right\},
	& r\equiv2\pmod 3.
\end{cases}
\]

Set $y_v=3v+x$.  The elementary sums needed below are
\begin{align*}
	\sum_{v=0}^{\ell-1}1&=\ell,\\
	\sum_{v=0}^{\ell-1}y_v
	&=\frac{3\ell(\ell-1)}{2}+\ell x,\\
	\sum_{v=0}^{\ell-1}y_v^2
	&=\frac{3\ell(\ell-1)(2\ell-1)}{2}
	+3\ell(\ell-1)x+\ell x^2.
\end{align*}
Using
\begin{align*}
	(y+a)-(y+b)&=a-b,\\
	(y+a)^2-(y+b)^2&=2(a-b)y+(a^2-b^2),\\
	(y+a)^3-(y+b)^3&=3(a-b)y^2+3(a^2-b^2)y+(a^3-b^3),
\end{align*}
we obtain
\[
C_1(r)=
\begin{cases}
	6\ell, & r\equiv0\pmod 3,\\
	-12\ell, & r\equiv1\pmod 3,\\
	6\ell, & r\equiv2\pmod 3,
\end{cases}
\]
\[
C_2(r)=
\begin{cases}
	18\ell^2-12\ell+12\ell x, & r\equiv0\pmod 3,\\
	-36\ell^2+12\ell-24\ell x, & r\equiv1\pmod 3,\\
	18\ell^2+12\ell x, & r\equiv2\pmod 3,
\end{cases}
\]
and
\[
C_3(r)=
\begin{cases}
	\ell\bigl(54\ell^2-54\ell+6+54\ell x-36x+18x^2\bigr),
	& r\equiv0\pmod 3,\\
	\ell\bigl(-108\ell^2+54\ell+6-108\ell x+36x-36x^2\bigr),
	& r\equiv1\pmod 3,\\
	\ell\bigl(54\ell^2-12+54\ell x+18x^2\bigr),
	& r\equiv2\pmod 3.
\end{cases}
\]

It remains to evaluate $J_\nu(r)$.  Let $\rho_1,\ldots,\rho_4$ be the
four roots occurring in \eqref{eq:symmetrized-Jackson}, and write
\[
p_k=\sum_{i=1}^4\rho_i^k.
\]
The required root power sums are
\[
p_1=1,\qquad
p_2=-18\ell^2-6\ell-1,\qquad
p_3=27\ell^2+9\ell+1.
\]
For $1\le i<j\le4$, put $s_{ij}=\rho_i+\rho_j$ and
$q_k=\sum_{i<j}s_{ij}^k$.  The pair sums follow directly from the preceding
identities:
\begin{align*}
	q_1&=3p_1=3,\\
	q_2&=2p_2+p_1^2=2\sum_i\rho_i^2+1,\\
	q_3&=3p_1p_2=3\sum_i\rho_i^2.
\end{align*}
Indeed, the first equality holds because each $\rho_i$ occurs in exactly
three pairs; the second follows by expanding $(\rho_i+\rho_j)^2$; and the
third follows from
\[
\sum_{i<j}(\rho_i+\rho_j)^3
=3p_3+3\sum_{i<j}\rho_i\rho_j(\rho_i+\rho_j)
=3p_3+3(p_1p_2-p_3).
\]

For use in \eqref{eq:symmetrized-Jackson}, the relevant shifted sums may therefore be expanded as
\begin{align*}
	\sum_i(\rho_i+a)&=p_1+4a,\\
	\sum_i(\rho_i+a)^2&=p_2+2ap_1+4a^2,\\
	\sum_i(\rho_i+a)^3&=p_3+3ap_2+3a^2p_1+4a^3,\\
	\sum_{i<j}(s_{ij}+b)&=q_1+6b,\\
	\sum_{i<j}(s_{ij}+b)^2&=q_2+2bq_1+6b^2,\\
	\sum_{i<j}(s_{ij}+b)^3&=q_3+3bq_2+3b^2q_1+6b^3.
\end{align*}
Substituting these formulas, with the shifts prescribed by \eqref{eq:symmetrized-Jackson}, and then
collecting the coefficients of $\ell$ and $x$, gives
\[
J_1(r)=
\begin{cases}
	-12\ell, & r\equiv0\pmod 3,\\
	6\ell, & r\equiv1\pmod 3,\\
	0, & r\equiv2\pmod 3,
\end{cases}
\]
\[
J_2(r)=
\begin{cases}
	-18\ell^2+12\ell-24\ell x, & r\equiv0\pmod 3,\\
	36\ell^2+12\ell x, & r\equiv1\pmod 3,\\
	-18\ell^2-6\ell, & r\equiv2\pmod 3,
\end{cases}
\]
and
\[
J_3(r)=
\begin{cases}
	54\ell^3+108\ell^2-54\ell^2x+36\ell x-36\ell x^2+18\ell,
	& r\equiv0\pmod 3,\\
	216\ell^3+108\ell^2x+18\ell x^2,
	& r\equiv1\pmod 3,\\
	27\ell^2-54\ell^2x-18\ell x+9\ell,
	& r\equiv2\pmod 3.
\end{cases}
\]
Finally, adding $C_\nu(r)$ and $J_\nu(r)$ yields
\begin{equation}
	\mu_1(r)=
	\begin{cases}
		-6\ell, & r\equiv0,1\pmod 3,\\
		6\ell, & r\equiv2\pmod 3,
	\end{cases}
	\tag{5.31}
\end{equation}
\begin{equation}
	\mu_2(r)=
	\begin{cases}
		-12\ell x, & r\equiv0\pmod 3,\\
		-12\ell(x-1), & r\equiv1\pmod 3,\\
		6\ell(2x-1), & r\equiv2\pmod 3,
	\end{cases}
	\tag{5.32}
\end{equation}
and
\begin{equation}
	\mu_3(r)=
	\begin{cases}
		-6\ell\bigl(-18\ell^2-9\ell+3x^2-4\bigr),
		& r\equiv0\pmod 3,\\
		-6\ell\bigl(-18\ell^2-9\ell+3x^2-6x-1\bigr),
		& r\equiv1\pmod 3,\\
		3\ell\bigl(18\ell^2+9\ell+6x^2-6x-1\bigr),
		& r\equiv2\pmod 3.
	\end{cases}
	\tag{5.33}
\end{equation}
This proves the asserted formulas.

	Because $n^j\equiv1\pmod3$, the involution $r\mapsto n^j-r$ interchanges
	the residue classes $0$ and $1$ and preserves residue class $2$.  The
	displayed formulas imply
	\[
	\mu_1(n^j-r)=\mu_1(r),\qquad
	\mu_2(n^j-r)=-\mu_2(r),\qquad
	\mu_3(n^j-r)=\mu_3(r).
	\]
	Also, each residue class modulo $3$ occurs $\frac{n^j-1}{3}$ times in
	$\{1,\ldots,n^j-1\}$, and hence
	\[
	\sum_{r=1}^{n^j-1}\mu_1(r)=-2\ell (n^j-1).
	\]
	
	The monomial correction in \eqref{eq:symmetrized-Jackson} changes from
	$\ell=0$ to the present $\ell$ by $3\ell mt$; the other pure powers of
	$q(t)$ and $q(t)^{n^j}$ cancel exactly.  By \eqref{eq:log-expansion}, the linear
	coefficient of $\log\mathcal R_\ell$ is
	\[
	\ell (n^j-1)-\sum_{r=1}^{E-1}\mu_1(r)g(\zeta^r).
	\]
	The first symmetry above and \eqref{eq:reflection} give
	\[
	\sum_{r=1}^{E-1}\mu_1(r)g(\zeta^r)
	=-\frac12\sum_{r=1}^{E-1}\mu_1(r)=\ell (n^j-1),
	\]
	so this coefficient vanishes.  The quadratic coefficient is
	\[
	-\frac12\sum_{r=1}^{E-1}\mu_2(r)h(\zeta^r)=0
	\]
	because $\mu_2$ is antisymmetric and $h$ is symmetric under reflection.
	Likewise, the cubic coefficient is
	\[
	-\frac16\sum_{r=1}^{E-1}\mu_3(r)k(\zeta^r)=0,
	\]
	because $\mu_3$ is symmetric and $k$ is antisymmetric.  If $n^j$ is even,
	the fixed point $r=n^j/2$ causes no exception because $k(-1)=0$.  Therefore
	\[
	\log\mathcal R_\ell(t)=O(t^4),\qquad
	\mathcal R_\ell(t)=1+O(t^4).
	\]
	Finally, $\mathcal J_0(t)$ contains the factor $1-q(t)^{n^j}=O(t)$ and
	$c_\ell(q(t)^{n^j})$ is regular at $q(t)^{n^j}=1$.  Hence
	$c_\ell(q(t)^{n^j})\mathcal J_0(t)=O(t)$, and multiplication by the unit error
	$O(t^4)$ proves the asserted $O(t^5)$ difference.
\end{proof}

\begin{theorem}\label{thm:block-transfer}
	For every $\ell\geq0$,
	\[
	\sum_{s=0}^{\frac{n^j-1}{3}}c_{\ell n^j+s}(q)
	\equiv c_\ell(q^{n^j})\sum_{s=0}^{\frac{n^j-1}{3}}c_{s}(q)\pmod{\Phi_{n^j}(q)^5}.
	\]
	Equivalently,
	\[
	\sum_{s=0}^{n^j-1}c_{\ell n^j+s}(q)
	\equiv c_\ell(q^{n^j})\sum_{s=0}^{n^j-1}c_{s}(q)\pmod{\Phi_{n^j}(q)^5}.
	\]
\end{theorem}

\begin{proof}
	At $q=q(t)$, Lemma~\ref{lem:termwise-matching} gives
	\[
	\sum_{s=0}^{\frac{n^j-1}{3}}c_{\ell n^j+s}(q(t))
	=c_{\ell n^j}(q(t))\mathcal J_\ell(t)+O(t^5).
	\]
	By Lemma~\ref{lem:product-transfer}, the right-hand side equals
	\[
	c_\ell(e^t)\mathcal J_0(t)+O(t^5).
	\]
	Applying Lemma~\ref{lem:termwise-matching} with $\ell=0$ gives
	$\sum_{s=0}^{\frac{n^j-1}{3}}c_{s}(q(t))=\mathcal J_0(t)+O(t^5)$.  Since $c_\ell(e^t)$ is bounded at
	$t=0$, we conclude that
	\[
	\sum_{s=0}^{\frac{n^j-1}{3}}c_{\ell n^j+s}(q(t))
	=c_\ell(q(t)^{n^j})\sum_{s=0}^{\frac{n^j-1}{3}}c_{s}(q(t))+O(t^5).
	\]
	The root $\zeta$ was arbitrary.  The local root-of-unity criterion thus
	proves the first congruence.  When
	\[
	\frac{n^j-1}{3}<k\le n^j-1,
	\]
	we have
	\[
	(q;q^3)_k\equiv 0 \pmod{\Phi_{n^j}(q)}.
	\]
	Therefore, the second congruence follows.
\end{proof}

\begin{proposition}\label{prop:block-assembly}
	For every $1\le j\le r$ and $d\in\{1,3\}$,
	\[
	\begin{aligned}
		\mathcal{T}_{r,d}(q)&\equiv \sum_{l=0}^{\frac{n^{r-j}-1}{d}}c_l(q^{n^j})\sum_{s=0}^{\frac{n^j-1}{d}}c_{s}(q)\pmod{\Phi_{n^j}(q)^5},\\
		\mathcal{T}_{r-1,d}(q^n)&\equiv \sum_{l=0}^{\frac{n^{r-j}-1}{d}}c_l(q^{n^j})\sum_{s=0}^{\frac{n^{j-1}-1}{d}}c_{s}(q^n)\pmod{\Phi_{n^j}(q)^5}.
	\end{aligned}
	\]
\end{proposition}

\begin{proof}
	For $d=1$, the interval $0\leq k\leq n^r-1$ is the disjoint union of
	the $n^{r-j}$ complete blocks $k=\ell n^j+s$, where $0\leq\ell<n^{r-j}$ and
	$0\leq s<n^j$.  Applying Theorem~\ref{thm:block-transfer} to each block
	gives the first congruence.
	
For $d=3$, set $M=(n^{r-j}-1)/3$. Since $n^{r-j}=3M+1$,
\[
 \frac{n^r-1}{3}
 =\frac{n^{r-j}-1}{3}\,n^j+\frac{n^j-1}{3}.
\]
Thus there are $M$ complete blocks $k=\ell n^j+s$ with
$0\le\ell<M$ and $0\le s<n^j$, followed by a final partial block
$k=Mn^j+s$ with $0\le s\le(n^j-1)/3$.
Applying the complete-block and partial-block forms of
Theorem~\ref{thm:block-transfer} to the respective blocks gives
the first congruence.
	
	For the second congruence, apply the same block-transfer theorem in the
	variable $x=q^n$, with block size $n^{j-1}$.  At a primitive $n^j$th root
	$q=\zeta$, the number $x=\zeta^n$ is a primitive $n^{j-1}$th root and
	$x^{n^{j-1}}=q^{n^j}$.  Moreover, along $q(t)=\zeta e^{t/n^j}$,
	\[
	x(t)=q(t)^n=\zeta^n e^{t/n^{j-1}}.
	\]
	Hence the same local parameter $t$ preserves order five when the
	lower-scale congruence is pulled back to $q$.  This proves the asserted
	second congruence.  In the degenerate case $n^{j-1}=1$, the corresponding
	block statement is interpreted as its one-term specialization.
\end{proof}

\begin{theorem}
	\label{thm:local-fifth-order-cubic-Dwork}
	For $1\leq j\leq r$ and $d\in\{1,3\}$,
	\[
	\mathcal{T}_{r,d}(q)
	\equiv\Lambda_{j,3}(q)\mathcal{T}_{r-1,d}(q^n)
	\pmod{\Phi_{n^j}(q)^5}.
	\]
\end{theorem}

\begin{proof}
	By Proposition~\ref{prop:block-assembly},
	\[
	\begin{aligned}
		\mathcal{T}_{r,d}(q)&\equiv \sum_{l=0}^{\frac{n^{r-j}-1}{d}}c_l(q^{n^j})\sum_{s=0}^{\frac{n^j-1}{d}}c_{s}(q),\\
		\mathcal{T}_{r-1,d}(q^n)&\equiv \sum_{l=0}^{\frac{n^{r-j}-1}{d}}c_l(q^{n^j})\sum_{s=0}^{\frac{n^{j-1}-1}{d}}c_{s}(q^n)
	\end{aligned}
	\pmod{\Phi_{n^j}(q)^5}.
	\]
Subtracting $\Lambda_{j,3}(q)\mathcal T_{r-1,d}(q^n)$ from $\mathcal T_{r,d}(q)$ and using the two congruences gives
	\[
	\begin{aligned}
		\mathcal{T}_{r,d}(q)-\Lambda_{j,3}(q)\mathcal{T}_{r-1,d}(q^n)
		\equiv{}&\sum_{l=0}^{\frac{n^{r-j}-1}{d}}c_l(q^{n^j})\\
		&\times\bigl\{\sum_{s=0}^{\frac{n^j-1}{d}}c_{s}(q)-\Lambda_{j,3}(q)\sum_{s=0}^{\frac{n^{j-1}-1}{d}}c_{s}(q^n)\bigr\}
		\pmod{\Phi_{n^j}(q)^5}.
	\end{aligned}
	\]
	The expression in braces is divisible by $\Phi_{n^j}(q)^5$ by
	Lemma~\ref{lem:CRT-limit5}, while $\sum_{l=0}^{\frac{n^{r-j}-1}{d}}c_l(q^{n^j})$ is regular at primitive
	${n^j}$th roots of unity.  The right-hand side is consequently zero modulo
	$\Phi_{n^j}(q)^5$.  
\end{proof}

Introduce
\[
W_x(z):=(1-xz)(1-z/x)(1-z),
\]
and the three-periodic weight
\begin{equation}\label{eq:chi}
	\chi(u):=
	\begin{cases}
		1,&u\equiv2\pmod3,\\
		-1,&u\equiv0\pmod3,\\
		0,&u\equiv1\pmod3.
	\end{cases}
\end{equation}
Let
\[
I_{s,3}:=\{u:1\le u\le n^s-1,\ n\nmid u\}.
\]

\begin{lemma}\label{lem:product3}
	For $s\ge1$,
	\begin{equation}\label{eq:deleted-product3}
		\Psi_{s,3}(x;q)=\prod_{u\in I_{s,3}}W_x(q^u)^{\chi(u)},
	\end{equation}
	and
	\begin{equation}\label{eq:H-deleted3}
		H_{s,3}(q)=\sum_{u\in I_{s,3}}\chi(u)\frac{q^u}{[u]^2}.
	\end{equation}
	
\end{lemma}

\begin{proof}
	The $q^3$-products in \eqref{eq:Psi3} contribute exponent $+1$ to indices congruent to $2$ modulo $3$, exponent $-1$ to indices congruent to $0$ modulo $3$, and no factor to indices congruent to $1$ modulo $3$.  The $q^{3n}$-scale quotient removes the multiples of $n$.  Because $n\equiv1\pmod3$, multiplication by $n$ preserves residue classes modulo $3$.  This proves \eqref{eq:deleted-product3}, and the same deletion gives \eqref{eq:H-deleted3}.

\end{proof}

Fix $j<r$,set $K=\frac{n^{r-j}-1}{3}$.
Let $\zeta$ be a primitive $n^j$-th root and use $q(t)=\zeta e^{t/n^j}$.  Set
\begin{align}\label{F-zhuanhuan}
F_{s,3}(a,t):=\Psi_{s,3}(a;q(t)),\\
V:=\{v:1\le v\le n^j-1,\ n\nmid v\}.\notag
\end{align}
The index set decomposes into $E$-blocks:
\begin{equation}\label{eq:block3}
	I_{r,3}=\mathop{\dot\bigcup}_{m=0}^{3K}(mn^j+V),
\end{equation}
and the block $m=0$ is $I_{j,3}=V$.  Since $n^j\equiv1\pmod3$,
\[
\chi(mn^j+v)=\chi(m+v).
\]
Therefore
\begin{equation}\label{eq:ratio-product3}
	\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}
	=\prod_{v\in V}\prod_{m=1}^{3K}
	W_a\!\left(\zeta^ve^{(m+v/n^j)t}\right)^{\chi(m+v)}.
\end{equation}

Because $\zeta^v\ne1$ for $v\in V$, there is a fixed neighborhood of $a=1$ and a fixed disk in $t$ on which all factors in \eqref{eq:ratio-product3} stay away from zero.  Hence a local logarithm and all mixed derivatives through four $t$-derivatives and two $a$-derivatives are uniformly bounded.   Theorem \ref{lem:uniform-Taylor} applies.

\begin{lemma}\label{Theorem1.3-lemma4}
For $r_0\in\{0,1,2\}$ define
\[
S_\nu(r_0)=\sum_{m=1}^{3K}\chi(m+r_0)m^\nu.
\]
Grouping $m$ into triples gives
\begin{align}
	&S_0(0)=S_0(1)=S_0(2)=0,\label{eq:S0periodic}\\
	&S_1(0)=S_1(1)=-K,\qquad S_1(2)=2K,\label{eq:S1periodic}\\
	&S_2(0)=-K(3K+2),\quad S_2(1)=-3K^2,\quad S_2(2)=2K(3K+1),\label{eq:S2periodic}\\
	&S_3(0)=-K(9K^2+9K+1),\quad S_3(1)=-K(9K^2-2),\nonumber\\
	&\hspace{42mm} S_3(2)=K(18K^2+9K-1).\label{eq:S3periodic}
\end{align}
\end{lemma}

\begin{proof}
	Recall that $\chi$ is periodic modulo $3$ and satisfies
	\[
	\chi(3\ell)=-1,\qquad
	\chi(3\ell+1)=0,\qquad
	\chi(3\ell+2)=1
	\]
	for every integer $\ell$.  Since the summation range is
	$1\le m\le 3K$, we can divide it into the $K$ triples
	\[
	(1,2,3),\ (4,5,6),\ \ldots,\ (3K-2,3K-1,3K).
	\]
	Equivalently, in the $k$-th triple we write
	\[
	m=3k+1,\quad 3k+2,\quad 3k+3,
	\qquad 0\le k\le K-1.
	\]
	
	For later use, it is helpful to record the values of the shifted
	character on one such triple:
	\[
	\begin{array}{c|ccc}
		m & 3k+1 & 3k+2 & 3k+3\\ \hline
		\chi(m)   & 0  & 1  & -1\\
		\chi(m+1) & 1  & -1 & 0\\
		\chi(m+2) & -1 & 0  & 1
	\end{array}
	\]
	Therefore, for every nonnegative integer $\nu$,
	\begin{align}
		S_\nu(0)
		&=\sum_{k=0}^{K-1}
		\bigl((3k+2)^\nu-(3k+3)^\nu\bigr), \label{eq:group-r0}\\
		S_\nu(1)
		&=\sum_{k=0}^{K-1}
		\bigl((3k+1)^\nu-(3k+2)^\nu\bigr), \label{eq:group-r1}\\
		S_\nu(2)
		&=\sum_{k=0}^{K-1}
		\bigl((3k+3)^\nu-(3k+1)^\nu\bigr). \label{eq:group-r2}
	\end{align}
	Thus all the required identities reduce to elementary sums of
	polynomials in $k$.

	\medskip
	If $\nu=0$, then
	\[
	S_0(0)=S_0(1)=S_0(2)=0,
	\]
	which proves \textup{(4.25)}.
	
Set $\nu=1$.
	From \eqref{eq:group-r0},
	\[
	S_1(0)
	=\sum_{k=0}^{K-1}(3k+2)-(3k+3)=-K.
	\]
	Similarly,
	$
	S_1(1)
	=-K,
$ and $	S_1(2)=2K$.
	This gives \textup{(4.26)}.
	
	Set $\nu=2$.
	First, by \eqref{eq:group-r0},
	\begin{align*}
		S_2(0)
		&=\sum_{k=0}^{K-1}(3k+2)^2-(3k+3)^2=-K(3K+2).
	\end{align*}
	
	Next,
	\begin{align*}
		S_2(1)=\sum_{k=0}^{K-1}(3k+1)^2-(3k+2)^2=-3K^2.
	\end{align*}
	
	Finally,
	\begin{align*}
		S_2(2)
		=\sum_{k=0}^{K-1}(3k+3)^2-(3k+1)^2=2K(3K+1).
	\end{align*}
	Thus \eqref{eq:S2periodic} follows.
	
	Set $\nu=3$. For $r_0=0$, expand the two cubes:
	\begin{align*}
		(3k+2)^3-(3k+3)^3
		&=(27k^3+54k^2+36k+8)\\
		&\quad -(27k^3+81k^2+81k+27)\\
		&=-27k^2-45k-19.
	\end{align*}
	Hence
	\begin{align*}
		S_3(0)
		&=-27\sum_{k=0}^{K-1}k^2
		-45\sum_{k=0}^{K-1}k
		-19K\\
		&=-K(9K^2+9K+1).
	\end{align*}
	
	For $r_0=1$,
	\begin{align*}
		(3k+1)^3-(3k+2)^3
		&=(27k^3+27k^2+9k+1)\\
		&\quad -(27k^3+54k^2+36k+8)\\
		&=-27k^2-27k-7.
	\end{align*}
	Therefore
	\begin{align*}
		S_3(1)
		&=-27\sum_{k=0}^{K-1}k^2
		-27\sum_{k=0}^{K-1}k
		-7K\\
		&=-K(9K^2-2).
	\end{align*}
	
	For $r_0=2$,
	\begin{align*}
		(3k+3)^3-(3k+1)^3
		&=(27k^3+81k^2+81k+27)\\
		&\quad -(27k^3+27k^2+9k+1)\\
		&=54k^2+72k+26.
	\end{align*}
	It follows that
	\begin{align*}
		S_3(2)
		&=54\sum_{k=0}^{K-1}k^2
		+72\sum_{k=0}^{K-1}k
		+26K\\
		&=K(18K^2+9K-1).
	\end{align*}
	These three identities prove \eqref{eq:S3periodic}, and the proof is complete.
\end{proof}

let $\zeta$ be a
primitive $n^j$-th root of unity, and let $v$ be a positive integer satisfying $1\le v\le n^j-1$. Put $$h_v\in\{0,1,2\},\quad h_v\equiv v\pmod3,$$
and define
$$
\chi(v)=
\begin{cases}
	-1,&h_v=0,\\
	0,&h_v=1,\\
	1,&h_v=2.
\end{cases}
$$

\begin{lemma}[Local expansion and fourth-order stability]
	\label{lem:local-stability3}
	With the notation and hypotheses introduced above, there exist
	$\rho,\varepsilon>0$ such that $F_{j,3}$ and $F_{r,3}$
	are holomorphic and nonvanishing on
	\[
	|a-1|<2\rho,\qquad |t|<\varepsilon,
	\]
	with $R(a,0)=1$. As $t\to0$ in $\mathbb C$, we have
	\begin{equation}\label{eq:ratio-O2-3}
		\log \frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}=O(t^2),
		\qquad
		\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}=1+O(t^2),
	\end{equation}
	uniformly for $|a-1|\leq\rho$, where the holomorphic logarithm
	is normalized by $\log \frac{F_{r,3}(a,0)}{F_{j,3}(a,0)}=0$. Moreover,
	\begin{align}
		F_{r,3}(1,t)-F_{j,3}(1,t)
		&=
		\frac{3K(3K+2)}2t^2\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}+O(t^4),
		\label{eq:Fdiff3}\\
		\left.\dfrac{\partial^2F_{r,3}(a,t)}{\partial a^2}\right|_{a=1}
		-\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}
		&=O(t^2).
		\label{eq:F2diff3}
	\end{align}
	
\end{lemma}

\begin{proof}
	We keep the parameter $a$ variable throughout the coefficient
	calculation. This is needed to obtain a uniform statement and
	to control derivatives of the remainder.

	Since $\zeta$ has order $n^j$, $\xi^v\neq1$.
	Thus
	\[
	W_1(\xi^v)=(1-\xi^v)^3\neq0.
	\]
	Hence the functions $F_{j,3}(a,t),F_{r,3}(a,t),\dfrac{F_{r,3}}{F_{j,3}}(a,t)$
	are holomorphic and nonvanishing on a common complex
	neighbourhood of $(1,0)$.
	Choose $\rho,\varepsilon>0$ sufficiently small that these
	properties hold on a neighbourhood of the closed polydisc
	\[
	|a-1|\leq3\rho,\qquad |t|\leq3\varepsilon.
	\]
	All subsequent expansions are taken in a smaller polydisc.
	
	Because $S_0(h)=0$, the ratio product gives
	\[
	\dfrac{F_{r,3}(a,0)}{F_{j,3}(a,0)}=\prod_{v\in V}W_a(\xi^v)^{S_0(h_v)}=1.
	\]
	For each $v$, choose a local holomorphic logarithm
	$\mathcal L_v(a,z)=\log W_a(z)$ near $(1,\xi^v)$.
	Finiteness allows the polydisc to be decreased so that all
	arguments in the products remain in these branch neighbourhoods.
	Then
	\[
	\log\dfrac{F_{r,3}(a,t)}{F_{j,3}(a,t)} =
	\sum_{v\in V}\sum_m\chi(h_v+m)
	\mathcal L_v\bigl(a,\xi^v e^{(m+\frac{v}{n^j})t}\bigr)
	\]
	is jointly holomorphic. It is the normalized logarithm of the ratio.
	For its logarithmic derivatives in $z$, the branch is irrelevant;
	we write $\mathcal L(a,z)$ without the subscript $v$.
	
	Let $D=z\dfrac{\partial}{\partial z}$. From
	\[
	W_a(z^{-1})=-z^{-3}W_a(z)
	\]
	we obtain
	\begin{equation}\label{eq:uniform3-inversion}
		\begin{aligned}
			(D\mathcal L)(a,z^{-1})&=3-(D\mathcal L)(a,z),\\
			(D^2\mathcal L)(a,z^{-1})&=(D^2\mathcal L)(a,z),\\
			(D^3\mathcal L)(a,z^{-1})&=-(D^3\mathcal L)(a,z).
		\end{aligned}
	\end{equation}
	For example, the first differentiation gives
	$-(D\mathcal L)(a,z^{-1})=-3+(D\mathcal L)(a,z)$;
	the remaining signs follow by differentiating twice more.
	The operator $D$ acts before evaluation at $z^{-1}$.
	
	Fix $v,m$, and set
	\[
	z(t)=\xi^v e^{(m+\frac{v}{n^j}) t},\qquad
	g(a,t)=\mathcal L(a,z(t)).
	\]
	Hold $a$ fixed when differentiating with respect to $t$.
	Since $z'(t)=(m+\frac{v}{n^j}) z(t)$, the chain rule gives
	\[
	\dfrac{\partial  L(a,z(t))}{\partial t}
	=(m+\frac{v}{n^j}) z(t)\mathcal L_z(a,z(t))
	=(m+\frac{v}{n^j})(D\mathcal L)(a,z(t)).
	\]
	Here subscripts $z$ denote ordinary partial derivatives in the
	second argument. Differentiating again, we have:
	\begin{align*}
		\dfrac{\partial^2L(a,z(t))}{\partial t^2}
		&=(m+\frac{v}{n^j})\frac{\partial}{\partial t}
		\bigl(z(t)\mathcal L_z(a,z(t))\bigr)\\
		&=(m+\frac{v}{n^j})^2\bigl(
		z(t)\mathcal L_z(a,z(t))
		+z(t)^2\mathcal L_{zz}(a,z(t))
		\bigr)\\
		&=(m+\frac{v}{n^j})^2(D^2\mathcal L)(a,z(t)).
	\end{align*}
	In particular,
	\[
	D^2\mathcal L
	=z\frac{\partial}{\partial z}(z\mathcal L_z)
	=z\mathcal L_z+z^2\mathcal L_{zz}.
	\]
	For the next derivative,
	\begin{align*}
		D^3\mathcal L
		&=z\frac{\partial}{\partial z}
		\bigl(z\mathcal L_z+z^2\mathcal L_{zz}\bigr)\\
		&=z\mathcal L_z+3z^2\mathcal L_{zz}+z^3\mathcal L_{zzz}.
	\end{align*}
	It follows that
	\[
	\frac{\partial^3L(a,z(t))}{\partial t^3}
	=(m+\frac{v}{n^j})^3(D^3\mathcal L)(a,z(t)).
	\]
	Thus $D^\nu\mathcal L$ should not be replaced by
	$z^\nu\partial_z^\nu\mathcal L$: repeated applications of $D$
	also differentiate the factors of $z$.
	
	More generally, induction gives
	\[
	\frac{\partial^\nu L(a,z(t))}{\partial t^\nu}
	=(m+\frac{v}{n^j})^\nu(D^\nu\mathcal L)(a,\xi^v e^{(m+\frac{v}{n^j}) t}),
	\qquad \nu\geq1.
	\]
	At $t=0$,
	\[
	\frac{\partial^\nu L(a,0)}{\partial t^\nu}
	=(m+\frac{v}{n^j})^\nu(D^\nu\mathcal L)(a,\xi^v).
	\]
	The Taylor coefficient is the derivative divided by $\nu!$:
	\[
	[t^\nu]g(a,t)
	=\frac{(m+\frac{v}{n^j})^\nu}{\nu!}(D^\nu\mathcal L)(a,\xi_v).
	\]
	The zeroth coefficient is $\mathcal L(a,\xi_v)$. Therefore
	\begin{align*}
		\mathcal L\bigl(a,\xi^v e^{(m+\frac{v}{n^j})t}\bigr)
		={}&\mathcal L(a,\xi^v)\\
		&+(m+\frac{v}{n^j})t(D\mathcal L)(a,\xi^v)\\
		&+\frac{(m+\frac{v}{n^j})^2t^2}{2}(D^2\mathcal L)(a,\xi^v)\\
		&+\frac{(m+\frac{v}{n^j})^3t^3}{6}(D^3\mathcal L)(a,\xi^v)
		+O(|t|^4).
	\end{align*}
	The denominators $2$ and $6$ are $2!$ and $3!$.
The remainder is uniform for $|a-1|\leq\rho$. Indeed, on the smaller
closed polydisc the fourth $t$-derivatives of these finitely many
holomorphic functions are bounded by a common constant.

	Substitute the preceding expansion into the finite sum defining
	$L(a,t)$. At $t=0$, the base point is $\xi^v$ for every $m$,
	so $(D^\nu\mathcal L)(a,\xi^v)$ is independent of $m$ and may
	be taken outside the inner sum:
	\begin{align*}
		\log\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}
		={}&\sum_{v\in V}\left(\sum_m\chi(h_v+m)\right)
		\mathcal L(a,\xi^v)\\
		&+t\sum_{v\in V}
		\left(\sum_m\chi(h_v+m)(m+\frac{v}{n^j})\right)
		(D\mathcal L)(a,\xi^v)\\
		&+\frac{t^2}{2}\sum_{v\in V}
		\left(\sum_m\chi(h_v+m)(m+\frac{v}{n^j})^2\right)
		(D^2\mathcal L)(a,\xi^v)\\
		&+\frac{t^3}{6}\sum_{v\in V}
		\left(\sum_m\chi(h_v+m)(m+\frac{v}{n^j})^3\right)
		(D^3\mathcal L)(a,\xi^v)+O(|t|^4).
	\end{align*}
	Each expression in parentheses is a shifted moment.
	For $0\leq \theta \leq3$, the binomial theorem gives
	\[
	\sum_m\chi(h_v+m)(m+\frac{v}{n^j})^\theta
	=\sum_{\nu=0}^{\theta}\binom \theta\nu \left(\frac{v}{n^j}\right)^{\theta-\nu}S_\nu(h_v).
	\]
	We now compute each coefficient separately.

	The zeroth-moment condition gives
	\[
	[t^0]\log\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}
	=\sum_{v\in V}S_0(h_v)\mathcal L(a,\xi_v)=0.
	\]
	This vanishing occurs separately for each $v$ and identically
	in $a$.
	
	Expanding $m+\frac{v}{n^j}$, we find
	\begin{align*}
		\sum_m\chi(h_v+m)(m+\frac{v}{n^j})
		&=\sum_m\chi(h_v+m)m+\frac{v}{n^j}\sum_m\chi(h_v+m)\\
		&=S_1(h_v)+\frac{v}{n^j}S_0(h_v)=S_1(h_v).
	\end{align*}
	Consequently,
	\[
	[t]\log\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}
	=\sum_{v\in V}S_1(h_v)(D\mathcal L)(a,\xi^v).
	\]
	Only the term involving $\frac{v}{n^j}S_0(h_v)$ has vanished so far.
	The remaining sum is shown to be zero in
	Section~\ref{sec:eq12-linear}.

	Since $(m+\frac{v}{n^j})^2=m^2+\frac{2mv}{n^j}+\frac{v^2}{n^{2j}}$,
	\begin{align*}
		\sum_m\chi(h_v+m)(m+\frac{v}{n^j})^2
		&=S_2(h_v)+\frac{2v}{n^j}S_1(h_v)+\frac{v^2}{n^{2j}}S_0(h)\\
		&=S_2(h_v)+\frac{2v}{n^j}S_1(h_v).
	\end{align*}
	Then
	\[
	[t^2]\log\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}
	=\frac12\sum_{v\in V}
	\left(S_2(h_v)+\frac{2v}{n^j}S_1(h_v)\right)(D^2\mathcal L)(a,\xi_v).
	\]
	The factor $1/2$ is still present because it comes from Taylor's
	formula rather than from the moment calculation.
	
	Using $(k+c)^3=k^3+3ck^2+3c^2k+c^3$, we obtain
	\begin{align*}
		\sum_m\chi(h_v+m)(m+\frac{v}{n^j})^3
		&=S_3(h_v)+3\frac{v}{n^j}S_2(h_v)+3\frac{v^2}{n^{2j}}S_1(h_v)+\frac{v^3}{n^{3j}}S_0(h_v)\\
		&=S_3(h_v)+\frac{3v}{n^j}S_2(h_v)+\frac{3v^2}{n^{2j}}S_1(h_v).
	\end{align*}
	
	It follows that
	\[
	[t^3]\log\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}
	=\frac16\sum_{v\in V}
	\left(S_3(h_v)+\frac{3v}{n^j}S_2(h_v)+\frac{3v^2}{n^{2j}}S_1(h_v)\right)(D^3\mathcal L)(a,\xi_v).
	\]
	
	Combining these calculations gives the expansion corresponding
	to equation (12) in the supplied passage:
	\begin{equation}\tag{12}\label{eq:eq12-expansion}
		\begin{aligned}
			\log\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}
			={}&t\sum_{v\in V}S_1(h_v)(D\mathcal L)(a,\xi_v)\\
			&+\frac{t^2}{2}\sum_{v\in V}
			\left(S_2(h_v)+\frac{2v}{n^j}S_1(h_v)\right)(D^2\mathcal L)(a,\xi_v)\\
			&+\frac{t^3}{6}\sum_{v\in V}
			\left(S_3(h_v)+\frac{3v}{n^j}S_2(h_v)+\frac{3v^2}{n^{2j}}S_1(h_v)\right)(D^3\mathcal L)(a,\xi_v)
			+O(|t|^4).
		\end{aligned}
	\end{equation}
	
	They are not the complete Taylor coefficients of $L$:
	the logarithmic derivatives, factorial factors, and outer sums
	over $v$ must also be included.
	
	\label{sec:eq12-linear}
	
	Put
	\[
	A_1(a)=\sum_{v\in V}S_1(h_v)(D\mathcal L)(a,\xi^v).
	\]
	Because $\iota(v)=E-v$ is a bijection of $V$, changing the
	summation variable gives
	\[
	A_1(a)=\sum_{v\in V}S_1(h_{\iota(v)})
	(D\mathcal L)(a,\xi^{\iota(v)}).
	\]
	The definitions and the first-moment hypotheses imply
	\[
	\xi^{\iota(v)}=\xi^{-v},\qquad
	\frac{\iota(v)}{n^j}=1-\frac{v}{n^j},\qquad
	h_{\iota(v)}\equiv1-h_v\pmod3,
	\]
	Consequently,
	\[
	A_1(a)=\sum_{v\in V}S_1(h_v)(D\mathcal L)(a,\xi^{-v}).
	\]
	Add this to the original expression for $A_1(a)$:
	\[
	2A_1(a)=\sum_{v\in V}S_1(h_v)
	\bigl((D\mathcal L)(a,\xi_v)
	+(D\mathcal L)(a,\xi^{-v})\bigr).
	\]
	
	The exact kernel identity
	\[
	W_a(z^{-1})=-z^{-3}W_a(z)
	\]
	provides the needed inversion formula.
	Taking a logarithmic derivative with respect to $z$ gives
	\[
	-(D\mathcal L)(a,z^{-1})
	=-3+(D\mathcal L)(a,z).
	\]

	It follows that
	\[
	2A_1(a)=3\sum_{v\in V}S_1(h_v)=0,
	\]
	
	Then
	\begin{align}\label{L(a,t)-expansion}
		\log\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}
		={}&\frac{t^2}{2}\sum_{v\in V}
		\left(S_2(h_v)+\frac{2v}{n^j}S_1(h_v)\right)(D^2\mathcal L)(a,\xi^v)\notag\\
		&+\frac{t^3}{6}\sum_{v\in V}
		\left(S_3(h_v)+\frac{3v}{n^j}S_2(h_v)+\frac{3v^2}{n^{2j}}S_1(h_v)\right)(D^3\mathcal L)(a,\xi_v)
		+O(|t|^4).
	\end{align}
	
	Every step holds for all $a$ in the chosen neighbourhood.
	Thus the linear coefficient vanishes identically in $a$,
	not merely at $a=1$. Thus, uniformly for $a$ near $1$,
	\begin{equation}\label{eq:ratio-O2-3-second}
		\log\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}=O(|t|^2),\qquad
		\frac{F_{r,3}(a,t)}{F_{j,3}(a,t)}=1+O(|t|^2).
	\end{equation}

	We next compute the coefficients of $t^2$ and $t^3$ at $a=1$.
Put
\[
\mathcal L(1,z)=3\log(1-z),\qquad
D^2\mathcal L(1,z)=-\frac{3z}{(1-z)^2},\qquad
D^3\mathcal L(1,z)=-\frac{3z(1+z)}{(1-z)^3}.
\]
Then $D^2\mathcal L(1,z^{-1})=D^2\mathcal L(1,z)$ and $D^3\mathcal L(1,z^{-1})=-D^3\mathcal L(1,z)$.
Let $V_h=\{v\in V:h_v=h\}$.
The involution exchanges $V_0,V_1$ and preserves $V_2$.
With $x=v/n^j$, the moment identities give
{\small
\begin{align*}
	(S_2(0)+2xS_1(0))+(S_2(1)+2(1-x)S_1(1))&=-2K(3K+2),\\
		(S_2(2)+2xS_1(2))+(S_2(2)+2(1-x)S_1(2))&=4K(3K+2),\\
	\left(S_3(0)+3xS_2(0)+3x^2S_1(0)\right)-\left(S_3(1)+3(1-x)S_2(1)+3(1-x)^2S_1(1)\right)&=-6K(3K+2)x,\\
		\left(S_3(2)+3xS_2(2)+3x^2S_1(2)\right)-\left(S_3(2)+3(1-x)S_2(2)+3(1-x)^2S_1(2)\right)&=6K(3K+2)(2x-1).
\end{align*}}
For completeness, since $S_1(0)=S_1(1)$, the third identity follows from
\begin{align*}
	&\left(S_3(0)+\frac{3v}{n^j}S_2(0)+\frac{3v^2}{n^{2j}}S_1(0)\right)-\left(S_3(1)+3(1-\frac{v}{n^j})S_2(1)+3(1-\frac{v}{n^j})^2S_1(1)\right)\\
	&=S_3(0)-S_3(1)-3S_2(1)-3S_1(0)\\
	&\quad+3\frac{v}{n^j}\bigl(S_2(0)+S_2(1)+2S_1(0)\bigr)
	=-6K(3K+2)\frac{v}{n^j}.
\end{align*}
The fourth follows from
\begin{align*}
&\left(S_3(2)+\frac{3v}{n^j}S_2(2)+\frac{3v^2}{n^{2j}}S_1(2)\right)-\left(S_3(2)+3(1-\frac{v}{n^j})S_2(2)+3(1-\frac{v}{n^j})^2S_1(2)\right)\\
&=3(2\frac{v}{n^j}-1)\bigl(S_2(2)+S_1(2)\bigr).
\end{align*}
The first two follow immediately from the corresponding
second-moment assumptions.

Let $h_v^*=h_{n^j-v}$. Pairing the quadratic coefficient in
\eqref{L(a,t)-expansion} gives
\begin{align*}
	[t^2]\log\frac{F_{r,3}(1,t)}{F_{j,3}(1,t)}
	&=\frac14\sum_{v\in V}
	\bigl(S_2(h_v)+\frac{2v}{n^j}S_1(h_v)+S_2(h_v^*)+2(1-\frac{v}{n^j})S_1(h_v^*)\bigr)(D^2\mathcal L)(1,\xi^v)\\
	&=-\frac{K(3K+2)}{2}\sum_{v\in V_0\cup V_1}(D^2\mathcal L)(1,\xi^v)
	+K(3K+2)\sum_{v\in V_2}(D^2\mathcal L)(1,\xi^v)\\
	&=K(3K+2)\sum_{v\in V}\chi(v)(D^2\mathcal L)(1,\xi^v).
\end{align*}
In the last equality we used
$\sum_{v\in V_1}(D^2\mathcal L)(a,\xi^v)=\sum_{v\in V_0}(D^2\mathcal L)(a,\xi^v)$.
Similarly, the cubic coefficient is
\begin{align*}
&{}[t^3]\log\frac{F_{r,3}(1,t)}{F_{j,3}(1,t)}\\
	&=\frac1{12}\sum_{v\in V}
	\Bigl\{\left.(S_3(h_v)+\frac{3v}{n^j}S_2(h_v)+\frac{3v^2}{n^{2j}}S_1(h_v)\right.)\\
	&\quad-\left.(S_3(h_v^*)+3(1-\frac{v}{n^j})S_2(h_v^*)+3(1-\frac{v}{n^j})^2S_1(h_v^*)\right.)\Bigr\}D^3\mathcal L(1,\xi^v)\\
	&=\frac{K(3K+2)}{2}\Biggl(
	-\sum_{v\in V_0}\frac{v}{n^j}D^3\mathcal L(1,\xi^v)
	+\sum_{v\in V_1}(1-\frac{v}{n^j})D^3\mathcal L(1,\xi^v)\\
	&\qquad\quad+\sum_{v\in V_2}(2\frac{v}{n^j}-1)D^3\mathcal L(1,\xi^v)\Biggr)\\
	&=K(3K+2)\sum_{v\in V}\chi(v)\frac{v}{n^j}D^3\mathcal L(1,\xi^v).
\end{align*}
Indeed, changing $v$ to $n^j-v$ gives
\[
\sum_{v\in V_1}(1-c_v)D^3\mathcal L(1,\xi^v)
=-\sum_{v\in V_0}c_vD^3\mathcal L(1,\xi^v),\qquad
\sum_{v\in V_2}D^3\mathcal L(1,\xi^v)=0.
\]
These identities also cover fixed points: if $v=n^j-v$, then
$\xi_v=-1$ and $D^3\mathcal L(1,-1)=0$.
We have proved
\begin{equation}\label{eq:ls3-log-coefficients}
	\log\frac{F_{r,3}(1,t)}{F_{j,3}(1,t)}=K(3K+2)t^2\sum_{v\in V}\chi(v)D^2\mathcal L(1,\xi^v)
	+K(3K+2)t^3\sum_{v\in V}\chi(v)c_vD^3\mathcal L(1,\xi^v)
	+O(|t|^4).
\end{equation}

The kernel is invariant under $a\mapsto a^{-1}$.
Since $G$ is independent of $a$, \eqref{F-zhuanhuan}
implies $F_{j,3}(a^{-1},t)=F_{j,3}(a,t)$, and therefore
$\dfrac{\partial}{\partial a}F_{j,3}(1,t)=0$.
Direct differentiation gives
\[
\left.\dfrac{\partial^2}{\partial a^2}\log W_a(z)\right|_{a=1}
=-\frac{2z}{(1-z)^2}=\frac23(D^2\mathcal L)(1,z).
\]
Consequently,
\begin{align}
\dfrac{\dfrac{\partial^2}{\partial a^2}F_{j,3}(1,t)}{F_{j,3}(1,t)}
	&=\left.\dfrac{\partial^2}{\partial a^2}\log F_{j,3}(a,t)\right|_{a=1}
	\nonumber\\
	&=\frac23\sum_{v\in V}\chi(v)D^2\mathcal L(1,\xi^ve^{\frac{vt}{n^j}})
	\nonumber\\
	&=\frac23\sum_{v\in V}\chi(v)
	\bigl(D^2\mathcal L(1,\xi^v)+\frac{vt}{n^j}D^3\mathcal L(1,\xi^v)\bigr)+O(|t|^2).
	\label{eq:F2exp3}
\end{align}
Comparing \eqref{eq:ls3-log-coefficients} and \eqref{eq:F2exp3},
we obtain
\begin{equation}\label{eq:core3}
\log\frac{F_{r,3}(1,t)}{F_{j,3}(1,t)}=\frac{3K(3K+2)}{2}t^2\dfrac{\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}}{F_{j,3}(1,t)}+O(|t|^4).
\end{equation}
Since $\log\frac{F_{r,3}(1,t)}{F_{j,3}(1,t)}=O(|t|^2)$, exponentiation yields
$$\frac{F_{r,3}(1,t)}{F_{j,3}(1,t)}=1+\frac{3K(3K+2)}{2}t^2\dfrac{\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}}{F_{j,3}(1,t)}+O(|t|^4).$$
Multiplying by the bounded holomorphic function $F_{j,3}(1,t)$
	gives 
$$	F_{r,3}(1,t)-F_{j,3}(1,t)
=\frac{3K(3K+2)}{2}t^2\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}+O(|t|^4).$$

Furthermore, \eqref{eq:ratio-O2-3} is uniform in $a$, so Lemma \ref{lem:Cauchy} implies
\begin{equation*}
	\left.\dfrac{\partial^2F_{r,3}(a,t)}{\partial a^2}\right|_{a=1}-\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}=O(|t|^2).
\end{equation*}
We have now completed the proof of Lemma \ref{lem:local-stability3}.
\end{proof}

\begin{theorem}[Cubic coefficient stability]\label{thm:stability3}
	For $1\le j<r$,
	\begin{equation}\label{eq:stability3}
		B_{r,3}(q)\equiv B_{j,3}(q)\pmod{\Phi_{n^j}(q)^4}.
	\end{equation}
\end{theorem}

\begin{proof}

Since $\zeta$ be a primitive $n^j$-th root of unity, and $q(t)=\zeta\exp(t/n^j)$, then
$$
q(t)^{n^j}=e^t, \qquad q(t)^{n^r}=e^{tn^{r-j}}.
$$
Writing $u=e^t-1$ gives
$\dfrac{(1-e^t)^2(2-e^t)}{2}=\dfrac{u^2-u^3}{2}$ and
\[
\dfrac{(1-e^t)^2(2-e^t)}{2}=\frac{t^2}{2}+O(|t|^4)=O(|t|^2).
\]
Since $n^{r-j}$ is fixed,
\begin{align}\label{eq:cdiff3}
	&\frac{(1-{q(t)}^{n^r})^2(2-{q(t)}^{n^r})}{2}-\frac{(1-{q(t)}^{n^j})^2(2-{q(t)}^{n^j})}{2}\notag\\
	&\quad=\dfrac{(1-e^{tn^{r-j}})^2(2-e^{tn^{r-j}})}{2}-\dfrac{(1-e^{t})^2(2-e^{t})}{2}\notag\\
		&\quad=\frac{n^{2r-2j}-1}{2}t^2+O(|t|^4)\notag\\
		&\quad=\frac{3K(3K+2)}{2}t^2+O(|t|^4).	
\end{align}
and 
\begin{align}\label{eq:cdiff31}
	\dfrac{(1-e^{tn^{r-j}})^2(2-e^{tn^{r-j}})}{2}=O(|n^{r-j}t|^2)=O(|t|^2).
\end{align}
Using \eqref{eq:B3}, we obtain 
\begin{align*}
&	B_{r,3}(q(t))-B_{j,3}(q(t))\\
&=F_{r,3}(1,t)-F_{j,3}(1,t)\\
	&-\left(\frac{(1-{q(t)}^{n^r})^2(2-{q(t)}^{n^r})}{2}-\frac{(1-{q(t)}^{n^j})^2(2-{q(t)}^{n^j})}{2}\right)
	\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}\\
	&-\frac{(1-{q(t)}^{n^r})^2(2-{q(t)}^{n^r})}{2}\left(
	\left.\dfrac{\partial^2F_{r,3}(a,t)}{\partial a^2}\right|_{a=1}-\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}\right).
\end{align*}
The first two lines sum to $O(|t|^4)$ by
\eqref{eq:Fdiff3} and \eqref{eq:cdiff3}; boundedness of
$\left.\dfrac{\partial^2F_{j,3}(a,t)}{\partial a^2}\right|_{a=1}$ follows from holomorphy.
The last line is $O(|t|^4)$ by \eqref{eq:F2diff3} and
\eqref{eq:cdiff31}. This proves \eqref{eq:stability3}.

\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:intro-cubic-q}]
	Set
	$$
	D_{3,r,d}(q)=\mathcal{T}_{r,d}(q)-[n]	B_{r,3}(q)\mathcal{T}_{r-1,d}(q^n).
	$$
	The case $j=r$ follows from the known top-level congruence
	\eqref{eq:LiWang-top3}, which yields the required divisibility by
	$[n^r]$ and by the fifth power of $\Phi_{n^r}(q)$.
	Now fix $j<r$. By Theorem \ref{thm:local-fifth-order-cubic-Dwork},
	$$
	\mathcal{T}_{r,d}(q)-[n]B_{j,3}(q)\mathcal{T}_{r-1,d}(q^n)\equiv0\pmod{\Phi_{n^j}^5}.
$$
	We decompose $D_{3,r,d}(q)$ as
	\begin{equation}\label{eq:global-decomp41}
		D_{3,r,d}(q)=
		\bigl(\mathcal{T}_{r,d}(q)-[n]B_{j,3}(q)\mathcal{T}_{r-1,d}(q^n)\bigr)
		+([n]B_{j,3}(q)-[n]B_{r,3}(q))\mathcal{T}_{r-1,d}(q^n).
	\end{equation}
The first summand on the right-hand side is divisible by
$\Phi_{n^j}(q)^5$. For the second summand, \eqref{eq:stability3}
gives
	$$
	[n](B_j(q)-B_r(q))
	\equiv0\pmod{[n]\Phi_{n^j}^4}.
	$$
	If $j=1$, then $[n]$ contains one factor of $\Phi_n(q)$.
	Consequently, the second summand in \eqref{eq:global-decomp4} is
	divisible by $\Phi_n(q)^5$.
	Suppose next that $j\ge 2$. Applying the $l=3, h=1, q=q^n$ case of Lemma \ref{lem:qinteger4}, we obtain
	$$
\mathcal{T}_{r-1,d}(q^n)\equiv0\pmod{[n^{r-1}]_{q^n}}.
	$$
	Since $[n][n^{r-1}]_{q^n}=[n^r]_q$ and $[n^r]_q$ contains $\Phi_{n^j}(q)$, the second summand in
	\eqref{eq:global-decomp41} is divisible by
	$\Phi_{n^j}(q)^5$. Thus $D_{3,r,d}(q)$ is divisible by
	$\Phi_{n^j}(q)^5$ for every $1\le j\le r$.
	
	Finally, the factorization
	$$
	[n^r]
	=\prod_{\substack{m\mid n^r\\m>1}}\Phi_m(q)
	$$
	is square-free. Hence
	$$
	\operatorname{lcm}\!\left(
	[n^r],\,
	\Phi_n(q)^5,\ldots,\Phi_{n^r}(q)^5
	\right)
	=
	[n^r]\prod_{j=1}^r\Phi_{n^j}(q)^4.
	$$
	This proves \eqref{eq:intro-cubic-q}.
\end{proof}

\section{ Proof of Theorem \ref{thm:intro-D5}}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}
Let $p\equiv1\pmod3$ be prime.  Since $p$ is odd, $p\equiv1\pmod6$.  Put
\[
P=p^r,\qquad Q=p^{r-1},\qquad m_r=\frac{p^r-1}{3}.
\]
The limit of \eqref{T_r-d-01} is
\begin{equation}\label{eq:D-classical-d}
T_r^{(d)}(p)=\sum_{k=0}^{(p^r-1)/d}(6k+1)\frac{(\frac13)_k^6}{k!^6},
	\qquad d\in\{1,3\}.
\end{equation}
Set 
\begin{align}\label{Harmonic-01}
	\beta_{d}=&\frac{(\frac23)_{\frac{p^r-1}{3}}^3(1)_{\frac{p^{r-1}-1}{3}}^3}
	{(1)_{\frac{p^r-1}{3}}^3(\frac23)_{\frac{p^{r-1}-1}{3}}^3}\Biggl\{1+p^{2r}\Biggl(\sum_{h=1}^{\frac{p^r-1}{3}}
	\left(\frac1{(3h-1)^2}-\frac1{(3h)^2}\right)\nonumber\\
	&\quad-\frac1{p^2}\sum_{h=1}^{\frac{p^{r-1}-1}{3}}
	\left(\frac1{(3h-1)^2}-\frac1{(3h)^2}\right)\Biggr)\Biggr\}.
\end{align}
The cubic coefficient tends to
\begin{equation}\label{eq:coefflimit-D}
	\beta_{r,d}(q)\longrightarrow p\beta_{d}.
\end{equation}

The next result is to simplify $\beta_d$.

\begin{theorem}\label{thm:pcoeff-D}
	For $p\equiv1\pmod3$ and $r\ge1$,
	\begin{equation}\label{eq:pcoeff-D}
		\beta_d
		\equiv-\Gamma_p\!\left(\frac13\right)^9\pmod{p^{4r}}.
	\end{equation}
\end{theorem}

\begin{proof}
	We first simplify the harmonic correction.  The subtraction of the level $r-1$ sum in \eqref{Harmonic-01} removes exactly the terms whose denominators are divisible by $p$.  Put $a=1/3$ and $u=P/3$.  Using \eqref{eq:L-functional} along the arithmetic progression $j+2/3$ gives
	\[
	\sum_{\substack{0\le j<\frac{p^r-1}{3}\\p\nmid(3j+2)}}\frac1{(3j+2)^2}
	=\frac19\left(L\!\left(\frac23\right)-L\!\left(\frac{p^r+1}{3}\right)\right).
	\]
	The terms $(3h)^{-2}$ give $-(1/9)L(\dfrac{p^{r}-1}{3}+1)$ after deletion.  Hence
	\begin{align}\label{eq:Delta-D-Lexact}
		&\sum_{h=1}^{\frac{p^r-1}{3}}
		\left(\frac1{(3h-1)^2}-\frac1{(3h)^2}\right)
	-\frac1{p^2}\sum_{h=1}^{\frac{p^{r-1}-1}{3}}
		\left(\frac1{(3h-1)^2}-\frac1{(3h)^2}\right)\notag\\
		&\quad=\frac19\left[
		L\!\left(\frac23\right)-L\!\left(\frac13+\frac{p^r}{3}\right)
		+L\!\left(\frac23+\frac{p^r}{3}\right)\right].
	\end{align}
	Using \eqref{eq:L-reflection}, we obtain
	\begin{equation}\label{eq:Delta-D-symmetric}
		\frac19\left[
		L\!\left(\frac23\right)-L\!\left(\frac13+\frac{p^r}{3}\right)
		+L\!\left(\frac23+\frac{p^r}{3}\right)\right]=-\frac19\left[
		L(\frac13)+L(\frac13+\frac{p^r}{3})+L(\frac13-\frac{p^r}{3})\right].
	\end{equation}
	Applying Lemma \ref{lem:2.6} to $\frac13\pm \frac{p^r}{3}$ cancels the linear terms and gives
	\begin{equation}\label{eq:Delta-D-L}
		\frac19\left[
		L\!\left(\frac23\right)-L\!\left(\frac13+\frac{p^r}{3}\right)
		+L\!\left(\frac23+\frac{p^r}{3}\right)\right]\equiv-\frac13L(\frac13)\pmod{p^{2r}}.
	\end{equation}
	
	Next, since the factors divisible by $p$ in $(\frac23)_{\frac{p^r-1}{3}}$ are exactly $p$ times the factors of $(\frac23)_{\frac{p^{r-1}-1}{3}}$, and the corresponding assertion holds for $\frac{p^r-1}{3}!$.  Iterating \eqref{eq:Gamma-functional} therefore gives
	\begin{equation}\label{eq:C-ratio-D}
		\dfrac{(\frac23)_{\frac{p^r-1}{3}}^3(1)_{\frac{p^{r-1}-1}{3}}^3}
		{(1)_{\frac{p^r-1}{3}}^3(\frac23)_{\frac{p^{r-1}-1}{3}}^3}
		=\frac{\Gamma_p((p^{r}+1)/3)^3\Gamma_p(1)^3}
		{\Gamma_p(2/3)^3\Gamma_p((p^r+2)/3)^3}.
	\end{equation}
	Because $p\equiv1\pmod6$, the least positive representatives of $1/3$ and $2/3$ modulo $p$ are odd.  Thus the reflection sign is $-1$ at both residue classes.  
	Consequently
	\begin{equation}\label{eq:R-D-symmetric}
		\dfrac{(\frac23)_{\frac{p^r-1}{3}}^3(1)_{\frac{p^{r-1}-1}{3}}^3}
		{(1)_{\frac{p^r-1}{3}}^3(\frac23)_{\frac{p^{r-1}-1}{3}}^3}=-\Gamma_p(\frac13)^3\bigl(\Gamma_p(\frac13+\frac{p^r}{3})\Gamma_p(\frac13-\frac{p^r}{3})\bigr)^3.
	\end{equation}
	By Lemma \ref{lem:symmetric-gamma},
	\[
	\Gamma_p(\frac13+\frac{p^r}{3})\Gamma_p(\frac13-\frac{p^r}{3})
	\equiv\Gamma_p(\frac13)^2(1+L(\frac13)\frac{p^{2r}}{9})\pmod{p^{4r}}.
	\]
	Then
	\begin{equation}\label{eq:R-D-expand}
			\dfrac{(\frac23)_{\frac{p^r-1}{3}}^3(1)_{\frac{p^{r-1}-1}{3}}^3}
		{(1)_{\frac{p^r-1}{3}}^3(\frac23)_{\frac{p^{r-1}-1}{3}}^3}\equiv-\Gamma_p(\frac13)^9
		\left(1+\frac{p^{2r}}{3}L(\frac13)\right)\pmod{p^{4r}}.
	\end{equation}
	Finally, Combining \eqref{eq:Delta-D-L} and \eqref{eq:R-D-expand}, we obtain
\begin{align*}	
\beta_{d}\equiv-\Gamma_p(\frac13)^9
\left(1+\frac{p^{2r}}{3}L(\frac13)\right)\Biggl(1-\frac{p^{2r}}{3}L(\frac13)\Biggr)\equiv-\Gamma_p(\frac13)^9\pmod{p^{4r}}.
\end{align*}	
	 This proves \eqref{eq:pcoeff-D}.
\end{proof}

We justify the specialization of Theorem~\ref{thm:intro-cubic-q} at $n=p$ and $q=1$.
Let $\mathcal R_p$ consist of the rational functions admitting a representation
$A(q)/D(q)$ with $A,D\in\mathbb Z[q]$ and $p\nmid D(1)$.
Write $c=(p-1)/3$ and, for $b\ge1$, put
\[
R_b(k)=\prod_{i=0}^{k-1}\frac{[3i+1]_{q^b}}{[3i+3]_{q^b}},
\qquad
U_{b,v}(k)=\prod_{\substack{0\le i<k\\p\nmid 3i+v}}[3i+v]_{q^b}.
\]
If $k=ap+s$ with $0\le s<p$, the multiples of $p$ in the
numerator and denominator occur at positions $i\equiv c$ and
$i\equiv p-1\pmod p$, respectively. Since
$[pu]_{q^b}=[p]_{q^b}[u]_{q^{bp}}$, we obtain
\[
R_b(k)=\frac{U_{b,1}(k)}{U_{b,3}(k)}R_{bp}(a)
\begin{cases}
	1,&0\le s\le c,\\
	[p(3a+1)]_{q^b},&c<s<p .
\end{cases}
\]
Induction on $k$, simultaneously for all $b$, gives $R_b(k)\in\mathcal R_p$.
This proves the required assertion for both sums and both truncations.

For the coefficient, put $m_j=(p^j-1)/3$. Since
$m_r=pm_{r-1}+c$, the multiples of $p$ among $3i+2$ and $3i+3$
for $0\le i<m_r$ are precisely $p(3h+2)$ and $p(3h+3)$,
respectively, for $0\le h<m_{r-1}$. Thus the quotient of the
two cubed products in the coefficient reduces to
$(U_{1,2}(m_r)/U_{1,3}(m_r))^3$. The lower-level harmonic sum
cancels exactly the terms with indices divisible by $p$ in the
upper-level sum, separately in the two progressions.
All remaining denominators are units at $q=1$ in $\mathbb Z_p$.
Hence the coefficient belongs to $\mathcal R_p$ and specializes
to $p\beta_d$ by \eqref{Harmonic-01}.

Write the difference of the two sides of (1.10) as $A/D$ in
$\mathcal R_p$. Theorem~1.3 implies that
\[
M(q)=[p^r]_q\prod_{j=1}^{r}\Phi_{p^j}(q)^4
=\prod_{j=1}^{r}\Phi_{p^j}(q)^5
\]
divides $A$ in $\mathbb Q[q]$.
As $M$ is monic in $\mathbb Z[q]$, the same divisibility holds
in $\mathbb Z[q]$. Since $M(1)=p^{5r}$ and $p\nmid D(1)$,
evaluation at $q=1$ gives 
\begin{equation}\label{eq:D-intermediate}
	T_r^{(d)}(p)
	\equiv p\beta_{d}T_{r-1}^{(d)}(p)
	\pmod{p^{5r}}.
\end{equation}

As in the proof of Theorem~1.2, we prove by induction on $s$ that, for every $s\ge1$,
\begin{equation}\label{eq:induction-claims-second}
	T_s^{(d)}(p)\in p^s\mathbb{Z}_p.
\end{equation}

Therefore, combining Theorem~\ref{thm:pcoeff-D} with \eqref{eq:D-intermediate}--\eqref{eq:induction-claims-second}, we obtain \eqref{eq:intro-D5}.

\section{Proof of Theorem \ref{thm:intro-B3-q-congruence}}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}

We use Guo and Zudilin~\cite[Theorem~2.3]{GuoZudilin2020}
with $\ell=0$ and $q$ replaced by $-q$. We give the additional
argument for the full factor $[n]_q$ below.

\begin{lemma}\label{lem:parametric-q-analogue}
	Let $n>1$ be an odd integer and let $a$ be an indeterminate.
 Then, modulo $[n](1-aq^{2n})(a-q^{2n})$,
		\begin{align}\label{eq:parametric-q-analogue}
			&\sum_{k=0}^{(n-1)/d}
			(-1)^k[4k+1]\frac{
				(aq^{2};q^4)_k
				(q^{2}/a;q^4)_k
				(q^{2};q^4)_k}
			{
				(aq^4;q^4)_k(q^4/a;q^4)_k(q^4;q^4)_k}
			q^{k}\equiv
			[n]_{q^2}\frac{(-q^{3};q^4)_{(n-1)/2}}
			{(-q^{5};q^4)_{(n-1)/2}}
			(-q)^{(1-n)/2},
		\end{align}
where $d\in \{1,2\}$.
\end{lemma}
\begin{proof}
The cited specialization gives the parameter factors
$(1-aq^{2n})(a-q^{2n})$. At $a=q^{\pm2n}$ the terms with
$k>(n-1)/2$ vanish, so both truncations give the same value.
For $h>1$ dividing $n$, let $\xi$ be a primitive $h$th root of unity
and denote the summand by $S_k(a,q)$. In each complete block of
$h$ factors, the numerator and denominator of
$(q^2;q^4)_k/(q^4;q^4)_k$ each have one simple zero at $\xi$.
After cancellation, splitting the products at $bh$ gives
\[
 S_{bh+s}(a,\xi)=S_{bh}(a,\xi)S_s(a,\xi),\qquad 0\le s<h.
\]
The cited theorem with $n=h$ gives a zero sum for one block,
since $[h]_{\xi^2}=0$ and $1+\xi^u\ne0$ for every integer $u$.
The terms with $s>(h-1)/2$ vanish. As
$(n-1)/2=((n/h-1)/2)h+(h-1)/2$, both truncations therefore vanish
at $\xi$. The right-hand side also vanishes. Taking the product
over all $h\mid n$ with $h>1$ supplies $[n]_q$, which is coprime
to the parameter factors.
\end{proof}

\begin{lemma}\label{lem:parametric-q-analogue-01}
	Let $n>1$ be an odd integer and let $r\geq 1$, and let
$d\in\{1,2\}$. Then modulo
$
\Phi_{n^j}(q)^3,
$
we have
\begin{align}\label{eq:parametric-q-analogue-01}
		&\sum_{k=0}^{(n^j-1)/d}
		(-1)^k[4k+1]
		\frac{(q^2;q^4)_k^3}{(q^4;q^4)_k^3}\,q^k
		\notag\\
		&\qquad\equiv
		\frac{
			[n]_{q^2}
			(-q^3;q^4)_{(n^j-1)/2}
			(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}
		}{
			(-q^5;q^4)_{(n^j-1)/2}
			(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}
		}
		(-q)^{(1-n)/2}
		\notag\\
		&\qquad\quad\times
		\sum_{k=0}^{(n^{j-1}-1)/d}
		(-1)^k[4k+1]_{q^n}
		\frac{(q^{2n};q^{4n})_k^3}{(q^{4n};q^{4n})_k^3}\,q^{nk}.
\end{align}
\end{lemma}

\begin{proof}
We first give the following parametric
generalization of \eqref{eq:parametric-q-analogue-01}: modulo $\Phi_{n^j}(q)(1-aq^{2n^j})(a-q^{2n^j})$,
\begin{align}\label{eq:parametric-q-analogue-02}
	&\sum_{k=0}^{(n^j-1)/d}
	(-1)^k[4k+1]
	\frac{
		(aq^{2};q^4)_k
		(q^{2}/a;q^4)_k
		(q^{2};q^4)_k}
	{
		(aq^4;q^4)_k(q^4/a;q^4)_k(q^4;q^4)_k}
	q^{k}
	\notag\\
	&\qquad\equiv
	\frac{
		[n]_{q^2}
		(-q^3;q^4)_{(n^j-1)/2}
		(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}
	}{
		(-q^5;q^4)_{(n^j-1)/2}
		(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}
	}
	(-q)^{(1-n)/2}
	\notag\\
	&\quad\quad\times
	\sum_{k=0}^{(n^{j-1}-1)/d}
	(-1)^k[4k+1]_{q^n}
	\frac{
		(aq^{2n};q^{4n})_k
		(q^{2n}/a;q^{4n})_k
		(q^{2n};q^{4n})_k}
	{
		(aq^{4n};q^{4n})_k(q^{4n}/a;q^{4n})_k(q^{4n};q^{4n})_k}
	q^{nk}.
\end{align}
For $a=q^{2n^j}$ or $a=q^{-2n^j}$, using \eqref{eq:parametric-q-analogue}, we find that the left-hand side of \eqref{eq:parametric-q-analogue-02} equals 
\begin{align*}
&\sum_{k=0}^{(n^j-1)/d}
(-1)^k[4k+1]
\frac{
	(q^{2-2n^j};q^4)_k
	(q^{2+2n^j};q^4)_k
	(q^{2};q^4)_k}
{
	(q^{4+2n^j};q^4)_k(q^{4-2n^j};q^4)_k(q^4;q^4)_k}
q^{k}\notag\\
	&\quad=[n^j]_{q^2}\frac{(-q^{3};q^4)_{(n^j-1)/2}}
	{(-q^{5};q^4)_{(n^j-1)/2}}
	(-q)^{(1-n^j)/2},
\end{align*}
where we have used the fact that
$(q^{2-2n^j};q^4)_k=0$ for $k\geq(n^j+1)/2$. Similarly, we find that the right-hand side of \eqref{eq:parametric-q-analogue-02} is
\begin{align*}
&\frac{
	[n]_{q^2}
	(-q^3;q^4)_{(n^j-1)/2}
	(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}
}{
	(-q^5;q^4)_{(n^j-1)/2}
	(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}
}
(-q)^{(1-n)/2}\notag\\
&\quad\quad\times[n^{j-1}]_{q^{2n}}\frac{(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}}
{(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}}
(-q)^{n(1-n^{j-1})/2}\notag\\
&\quad=	[n^j]_{q^2}\frac{(-q^{3};q^4)_{(n^j-1)/2}}
{(-q^{5};q^4)_{(n^j-1)/2}}
(-q)^{(1-n^j)/2}.
\end{align*}
Combining this with the fact that \eqref{eq:parametric-q-analogue} holds modulo $\Phi_n(q)$,
we conclude that \eqref{eq:parametric-q-analogue-02} holds. Letting $a\to1$ in \eqref{eq:parametric-q-analogue-02}, we obtain the desired congruence modulo $\Phi_{n^j}(q)^3$.

\end{proof}
	Fix $1\leq j\leq r$ and for an odd positive integer $N$, define
\begin{align}
	c_k(z)&=(-1)^k[4k+1]_z
	\frac{(z^2;z^4)_k^3}{(z^4;z^4)_k^3}z^k,
\end{align}
and
\begin{equation}\label{l72new:coefficient}
	C_j(q)=	\frac{
		[n]_{q^2}
		(-q^3;q^4)_{(n^j-1)/2}
		(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}
	}{
		(-q^5;q^4)_{(n^j-1)/2}
		(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}
	}
	(-q)^{(1-n)/2}.
\end{equation}
\begin{theorem}\label{lem:parametric-q-analogue-02}
	Let $n>1$ be an odd integer and let $r\geq 1$, and let
	$d\in\{1,2\}$. Then modulo
	$
	\Phi_{n^j}(q)^3,
	$
	we have
	\begin{align}\label{eq:parametric-q-analogue-n^r}
		\sum_{k=0}^{(n^r-1)/d}
		c_k(q)\equiv
			C_j(q)
		\sum_{k=0}^{(n^{r-1}-1)/d}
			c_k(q^n).
	\end{align}
\end{theorem}
\begin{proof}

Let $m=(n^j-1)/2$.	Write $k=\ell n^j+s$, $0\leq s<n^j$. In
	$(q^2;q^4)_k/(q^4;q^4)_k$, the denominator has $\ell$ factors divisible
	by $\Phi_{n^j}(q)$. The numerator has $\ell$ such factors if $s\leq m$
	and $\ell+1$ if $s>m$, because
	$2+4u\equiv0\pmod n^j$ is equivalent to $u\equiv m\pmod n^j$.
	Thus every $c_k$ is regular at primitive $n^j$th roots, and
	\begin{equation}\label{l72new:tail}
		c_{\ell n^j+s}(q)\equiv0\pmod{\Phi_{n^j}(q)^3}\qquad(m<s<n^j).
	\end{equation}
	Fix such a root $\zeta$ and use the local parameter
	\begin{equation}\label{l72new:local}
		q=\zeta e^{t/n^j},\qquad Q=q^{n^j}=e^t.
	\end{equation}

	Put $u_s=(\zeta^2;\zeta^4)_s/(\zeta^4;\zeta^4)_s$.
	Reversing the finite products gives
	\[
	u_m=(-1)^m\zeta^{-2m(m+1)},\qquad
	u_{m-s}=u_m\zeta^{2s}u_s.
	\]
	Together with
	$[4(m-s)+1]_\zeta=-\zeta^{-4s-1}[4s+1]_\zeta$, these identities imply
	\begin{equation}\label{l72new:antisym}
		c_{m-s}(\zeta)=-c_s(\zeta).
	\end{equation}

	For later use set $$g(z)=\frac{z}{1-z},\quad h(z)=z/(1-z)^2$$ 
	and
	\begin{equation}\label{l72new:H}
		H_s=\sum_{u=0}^{s-1}
		\bigl(h(\zeta^{2+4u})-h(\zeta^{4+4u})\bigr),\qquad H_0=0.
	\end{equation}
	None of these arguments is $1$. Since $h(z^{-1})=h(z)$ and
	\[
	\zeta^{2+4(m-1-u)}=\zeta^{-(4+4u)},\qquad
	\zeta^{4+4(m-1-u)}=\zeta^{-(2+4u)},
	\]
	we have $H_m=0$ and $H_{m-s}=H_s$. Pairing with
	\eqref{l72new:antisym} therefore gives
	\begin{equation}\label{l72new:weightedzero}
		\sum_{s=0}^m c_s(\zeta)H_s=0.
	\end{equation}

	Define
	\[
	V_{\ell,s}=\frac{c_{\ell n^j+s}(q)}{c_{\ell n^j}(q)}
	=\frac{1-q^{4\ell n^j+4s+1}}{1-q^{4\ell n^j+1}}
	\frac{(q^{4ln^j+2};q^4)_s^3}{(q^{4ln^j+4};q^4)_s^3}(-q)^s.
	\]
	The block-head $c_{\ell E}(q)$ has a nonzero finite limit at $t=0$.
	We use the terminating ${}_6\phi_5$ summation \cite[Eq.~(II.21)]{GasperRahman}:
	\begin{align}
		&\sum_{s=0}^m\frac{1-aq^{2s}}{1-a}
		\frac{(a,b,c,q^{-m};q)_s}
		{(q,aq/b,aq/c,aq^{m+1};q)_s}
		\left(\frac{aq^{m+1}}{bc}\right)^s\notag\\
		&\hspace{15mm}=\frac{(aq,aq/(bc);q)_m}{(aq/b,aq/c;q)_m}.
		\label{l72new:6phi5}
	\end{align}
	Choose
	\[
	a\mapsto q^{8\ell n^j+2},\qquad b\mapsto -q^{4\ell n^j+1},\qquad
	c\mapsto q^{(4\ell+2)n^j+2}, \qquad q\mapsto q^4.
	\]
	Then $aq^{m+1}/(bc)\mapsto -q$, and $b=-\sqrt a$ with the indicated
	monomial square root. Consequently
	\[
	\frac{1-aq^{2s}}{1-a}\frac{(b;q)_s}{(aq/b;q)_s}
	\mapsto\frac{1-q^{4\ell n^j+4s+1}}{1-q^{4\ell n^j+1}}.
	\]
	Thus the comparison summand is
	\begin{equation}\label{l72new:J}
		J_{\ell,s}=\frac{1-q^{4\ell n^j+4s+1}}{1-q^{4\ell n^j+1}}
		\frac{(q^{8\ell n^j+2},q^{(4\ell+2)n^j+2},q^{-4m};q^4)_s}{(q^4,q^{(4l-2)n^j+4},q^{8ln^j+4m+6};q^4)_s}(-q)^s,
	\end{equation}
	and its exact sum equals
	\begin{equation}\label{l72new:T}
		T_\ell=\sum_{s=0}^mJ_{\ell,s}
		=\frac{(q^{8\ell n^j+6},-q^{3-2n^j};q^4)_m}
		{(-q^{4\ell n^j+5},q^{(4\ell-2)n^j+4};q^4)_m}.
	\end{equation}
	
	We claim that
	\begin{equation}\label{l72new:sumapprox}
		\sum_{s=0}^m V_{\ell,s}=T_\ell+O(t^3).
	\end{equation}
	The three actual numerator slopes are all $p=4\ell+2/n^j$, whereas the
	three comparison slopes are $p+\delta_1,p+\delta_2,p+\delta_3$, with
	\[
	(\delta_1,\delta_2,\delta_3)=(4\ell,2,-4\ell-2),\qquad
	\sum_{i=1}^3\delta_i=0,\qquad
\sum_{i=1}^3\delta_i^2=32\ell^2+16\ell+8.
	\]
	The denominator slopes are, in a suitable order, $d-\delta_i$, where
	$d=4\ell+4/E$. For $\xi\neq1$, with $g(z)=z/(1-z)$,
	\begin{equation}\label{l72new:logexp}
		\log\frac{1-\xi e^{\lambda t}}{1-\xi}
		=-\lambda g(\xi)t-\frac{\lambda^2}{2}h(\xi)t^2+O(t^3).
	\end{equation}
	The first-order differences vanish because $\sum_{i=1}^3\delta_i=0$;
	the second-order difference of the power sums is $\sum_{i=1}^3\delta_i^2$.
	Applying \eqref{l72new:logexp} to the nonzero Pochhammer factors gives
	\begin{align}\label{V_l_stransformation}
	J_{\ell,s}
	&=V_{\ell,s}\left(1-\frac{1}{2}\sum_{i=1}^3\delta_i^2\sum_{u=0}^{s-1}
	\bigl(h(\zeta^{2+4u})-h(\zeta^{4+4u})\bigr)t^2+O(t^3)\right)\notag\\
	&=V_{\ell,s}\left(1-\frac{1}{2}\sum_{i=1}^3\delta_i^2H_st^2+O(t^3)\right).
	\end{align}
	This identity does not require $V_{\ell,s}(0)\neq0$: the common
	prefactor is left outside the logarithm.
	
At $t=0$ we have $q^{n^j}=1$, and hence
\[
\begin{aligned}
	V_{\ell,s}(0)
	&=\frac{1-\zeta^{4s+1}}{1-\zeta}
	\frac{(\zeta^2;\zeta^4)_s^3}{(\zeta^4;\zeta^4)_s^3}
	(-\zeta)^s\\
	&=c_s(\zeta).
\end{aligned}
\]
Since $V_{\ell,s}(t)$ is analytic at $t=0$, it follows that
\[
V_{\ell,s}(t)=c_s(\zeta)+O(t),
\qquad
\text{and hence}\quad t^2V_{\ell,s}(t)=c_s(\zeta)t^2+O(t^3).
\]
In equation~\eqref{V_l_stransformation}, the factor multiplying $V_{\ell,s}(t)$ is
$1-\frac{1}{2}\sum_{i=1}^3\delta_i^2H_st^2+O(t^3)$. Because $H_s$ and
$\frac{1}{2}\sum_{i=1}^3\delta_i^2H_s$ are independent of $t$, replacing $V_{\ell,s}(t)$ by
$c_s(\zeta)$ in the quadratic term changes that term only by
$O(t^3)$. Thus equation~\eqref{V_l_stransformation} gives
\[
J_{\ell,s}
=V_{\ell,s}(t)-\frac{1}{2}\sum_{i=1}^3\delta_i^2c_s(\zeta)H_st^2
+O(t^3).
\]
Summing this identity over $s=0,\ldots,m$ yields
\[
\sum_{s=0}^m J_{\ell,s}
=\sum_{s=0}^m V_{\ell,s}(t)
-\frac{1}{2}\sum_{i=1}^3\delta_i^2
\sum_{s=0}^m c_s(\zeta)H_st^2+O(t^3).
\]
By equation~\eqref{l72new:weightedzero},
\[
\sum_{s=0}^m c_s(\zeta)H_s=0.
\]
 Therefore
\[
\sum_{s=0}^m J_{\ell,s}
=\sum_{s=0}^m V_{\ell,s}(t)+O(t^3).
\]
Finally, the terminating summation formula gives
$\sum_{s=0}^m J_{\ell,s}=T_\ell$. Consequently,
\[
\displaystyle
	\sum_{s=0}^m V_{\ell,s}(t)=T_\ell+O(t^3).
\]

	At $\ell=0$, \eqref{l72new:T} becomes
	\[
	T_0=\frac{(q^6,-q^{3-2n^j};q^4)_m}{(-q^5,q^{4-2n^j};q^4)_m}.
	\]
	Product reversal gives the exact formulas
	\[
	(q^{4-2n^j};q^4)_m=(-1)^m q^{-2m^2}(q^2;q^4)_m,
	\quad
	(-q^{3-2n^j};q^4)_m=q^{-2m^2-m}(-q^3;q^4)_m.
	\]
	Moreover, $(q^6;q^4)_m/(q^2;q^4)_m=[n^j]_{q^2}$. Hence
	$$T_0=[n^j]_{q^2}(-q)^{\frac{1-n^j}{2}}\frac{(-q^3;q^4)_m}{(-q^5;q^4)_m},$$
	 including the factor $(-1)^m$ in
	$(-q)^{-m}$. Taking $\ell=0$ in \eqref{l72new:sumapprox} proves
	\begin{equation}\label{l72new:short}
	\sum_{k=0}^{m}c_k(q)\equiv [n^j]_{q^2}(-q)^{\frac{1-n^j}{2}}\frac{(-q^3;q^4)_m}{(-q^5;q^4)_m}\pmod{\Phi_{n^j}(q)^3}.
	\end{equation}

	The sole vanishing factor of $T_\ell$ at $t=0$ is
	$1-e^{(8\ell+2)t}$, the last factor of $(q^{8\ell n^j+6};q^4)_m$.
	The vanishing factors in the Pochhammer quotient of $c_{\ell n^j}$ are
	\[
	\prod_{v=0}^{\ell-1}\frac{1-e^{(4v+2)t}}{1-e^{(4v+4)t}}
	=\frac{(e^{2t};e^{4t})_\ell}{(e^{4t};e^{4t})_\ell}.
	\]
	After cancelling these factors, define the analytic unit
	\[
	U_\ell(t)=\frac{c_{\ell n^j}(q)T_\ell}{c_\ell(e^t)T_0}.
	\]
	It satisfies $U_\ell(0)=1$. We prove $U_\ell'(0)=0$ explicitly.

After the vanishing factors have been cancelled, the unit to be
considered has the exact factorization
\begin{equation}\label{l72ld:unit}
	U_\ell(t)=[4\ell n^j+1]_q\frac{1+e^{(4\ell+1)t}}{1+e^t}D_\ell(q)^3
	P_{1,\ell}(q)P_{2,\ell}(q)P_{3,\ell}(q),
\end{equation}
where $[a]_q=(1-q^a)/(1-q)$ and
\begin{align}
		D_\ell(q)&=\prod_{v=0}^{\ell-1}
	\frac{\displaystyle\prod_{\substack{0\leq u<n^j\\u\ne m}}
		(1-q^{4vn^j+2+4u})}
	{\displaystyle\prod_{\substack{0\leq u<n^j\\u\ne n^j-1}}
		(1-q^{4vn^j+4+4u})},\label{l72ld:deleted}\\
	P_{1,\ell}(q)
	&=\prod_{u=0}^{m-2}
	\frac{1-q^{8\ell E+6+4u}}{1-q^{6+4u}},\notag\\
	P_{2,\ell}(q)
	&=\prod_{u=0}^{m-1}
	\frac{1-q^{4-2E+4u}}{1-q^{(4\ell-2)E+4+4u}},\notag\\
	P_{3,\ell}(q)
	&=\prod_{u=0}^{m-1}
	\frac{1+q^{5+4u}}{1+q^{4\ell E+5+4u}}.\notag
\end{align}
Every empty product is $1$, in particular $P_{1,\ell}=1$ when $n^j=3$.
The different letters $u,w$ in \eqref{l72ld:deleted} emphasize that
numerator and denominator factors will be paired by their residues,
not by their displayed indices.

We identify nonzero residue classes modulo $n^j$ with
$\{1,\ldots,n^j-1\}$, and set
\[
\mathcal S=\{2+4u\bmod n^j:0\leq u<m\},\qquad
\mathcal D=\{4+4u\bmod n^j:0\leq u<m\}.
\]
Their integer representatives are respectively
\[
2,6,\ldots,2n^j-4,\qquad 4,8,\ldots,2n^j-2.
\]
All these representatives are even and lie strictly between $0$ and
$2n^j$. No such representative is divisible by $n^j$, since the only
multiple of $n^j$ in this interval is the odd integer $n^j$.
Moreover, if two representatives have the same residue, their
difference is an even multiple of the odd integer $n^j$, with absolute
value less than $2n^j$, and hence is zero. The representatives within
each list are distinct, and representatives from the different lists
cannot be equal because they are $2$ and $0$ modulo $4$, respectively.
Thus
\begin{equation}\label{l72ld:partition}
	|\mathcal S|=|\mathcal D|=m,\qquad
	\mathcal S\cap\mathcal D=\varnothing,\qquad
	\mathcal S\cup\mathcal D=\{1,\ldots,n^j-1\}.
\end{equation}
Furthermore, for $0\leq u<m$,
\[
4+4(m-1-u)=2n^j-(2+4u),
\]
so reversing the second list proves
\begin{equation}\label{l72ld:reflection}
	\mathcal D=-\mathcal S\pmod {n^j}.
\end{equation}
Write
\[
G_{\mathcal S}=\sum_{r\in\mathcal S}g(\zeta^r),\qquad
G_{\mathcal D}=\sum_{r\in\mathcal D}g(\zeta^r).
\]

For an analytic function $F$ with $F(0)\ne0$, set
\[
\mathcal L(F)=\frac{F'(0)}{F(0)}.
\]
This is the derivative at $0$ of any local analytic logarithm of $F$,
and satisfies
\[
\mathcal L(FG)=\mathcal L(F)+\mathcal L(G),\quad
\mathcal L(F/G)=\mathcal L(F)-\mathcal L(G),\quad
\mathcal L(F^3)=3\mathcal L(F).
\]
As $q(t)^a=\zeta^a e^{at/E}$, the chain rule gives, for every integer
$a$ not divisible by $n^j$,
\[
\mathcal L(1-q^a)=-\frac {a}{n^j} g(\zeta^a).
\]
Also, for every integer $a$,
\[
\mathcal L(1+q^a)
=\frac {a}{n^j}\frac{\zeta^a}{1+\zeta^a}
=-\frac {a}{n^j} g(-\zeta^a).
\]
The latter denominator never vanishes, since $n^j$ is odd.
Consequently, if $a\equiv b\pmod E$, then
\begin{align}
	\mathcal L\left(\frac{1-q^a}{1-q^b}\right)
	&=-\frac{a-b}{n^j}g(\zeta^a)
	\quad({n^j}\nmid a),\label{l72ld:minus}\\
	\mathcal L\left(\frac{1+q^a}{1+q^b}\right)
	&=-\frac{a-b}{{n^j}}g(-\zeta^a).\label{l72ld:plus}
\end{align}
These formulas remain valid for negative exponents. They show why
the exponents themselves, not just their residues, must be retained
until after differentiation.

In the block indexed by $v$, consider the numerator exponent
$a=4vn^j+a_0$, where $a_0=2+4u$, $u\ne m$.
There is a unique denominator exponent $b=4vn^j+b_0$ of the same residue.
It is obtained as follows:
\[
\begin{array}{c|c|c|c|c}
	\text{numerator index}&b_0&\text{denominator index }w&
	a-b&\text{residue set}\\\hline
	0\leq u<m&a_0+2n^j&u+m&-2n^j&\mathcal S\\
	m<u<n^j&a_0-2n^j&u-m-1&2n^j&\mathcal D
\end{array}
\]
Indeed, the listed $w$ range through $m,\ldots,n^j-2$ and
$0,\ldots,m-1$, respectively, exhausting the nondeleted denominator
indices. In the second row,
$b_0=4(u-m)$ is a representative from the defining list for
$\mathcal D$. The excluded indices $u=m$ and $w=n^j-1$
would give $a_0=2n^j$ and $b_0=4n^j$, the two zero factors already removed.
Applying \eqref{l72ld:minus} therefore gives the derivative
$2G_{\mathcal S}-2G_{\mathcal D}$ for each block.
There are $\ell$ blocks, and the third power in
\eqref{l72ld:unit} supplies a further factor of $3$. Thus
\begin{equation}\label{l72ld:Dderivative}
	\mathcal L(D_\ell(q)^3)
	=6\ell G_{\mathcal S}-6\ell G_{\mathcal D}.
\end{equation}

First, the two exponents in
$[4\ell n^j+1]_q=(1-q^{4\ell n^j+1})/(1-q)$ are congruent to $1$
and differ by $4\ell n^j$. Hence
\[
\mathcal L([4\ell n^j+1]_q)=-4\ell g(\zeta).
\]
Second, 
\[
\mathcal L\left(\frac{1+e^{(4\ell+1)t}}{1+e^t}\right)
=\frac{4\ell+1}{2}-\frac12=2\ell.
\]
For $P_{1,\ell}$, the exponent difference is $8\ell E$ and the
common residues are $6+4u$, $0\leq u\leq m-2$. Writing
$6+4u=2+4(u+1)$ shows that these are precisely
$\mathcal S\setminus\{2\}$. Therefore
\[
\mathcal L(P_{1,\ell})
=-8\ell\sum_{u=0}^{m-2}g(\zeta^{6+4u})
=-8\ell\bigl(G_{\mathcal S}-g(\zeta^2)\bigr).
\]
For $P_{2,\ell}$, put
$a=4-2E+4u$ and $b=(4\ell-2)E+4+4u=a+4\ell n^j$.
Thus $a-b=-4\ell n^j$ and $\zeta^a=\zeta^{4+4u}$, giving
\[
\mathcal L(P_{2,\ell})
=4\ell\sum_{u=0}^{m-1}g(\zeta^{4+4u})
=4\ell G_{\mathcal D}.
\]
Finally, for $P_{3,\ell}$ the numerator and denominator exponents
are $a=5+4u$ and $b=a+4\ell n^j$. The plus-sign rule
\eqref{l72ld:plus} yields
\[
\mathcal L(P_{3,\ell})
=4\ell\sum_{u=0}^{m-1}g(-\zeta^{5+4u}).
\]
This establishes every entry of the logarithmic-derivative table.

Summing the six contributions and collecting the
$G_{\mathcal S},G_{\mathcal D}$ terms gives
\begin{align}
	\mathcal L(U_\ell)
	={}&-4\ell g(\zeta)+2\ell
	-2\ell(G_{\mathcal S}+G_{\mathcal D})
	+8\ell g(\zeta^2)\notag\\
	&\quad+4\ell\sum_{u=0}^{m-1}g(-\zeta^{5+4u}).
	\label{l72ld:collected}
\end{align}
The elementary identities
\[
g(z^{-1})=-1-g(z),\qquad g(z)+g(-z)=2g(z^2)
\]
follow by putting the fractions over common denominators.
Using \eqref{l72ld:reflection}, the first implies
$G_{\mathcal S}+G_{\mathcal D}=-m$.
The second reduces \eqref{l72ld:collected} to
\[
\mathcal L(U_\ell)
=2\ell(m+1)+4\ell\sum_{h=0}^m g(-\zeta^{1+4h}).
\]
Set $z_h=-\zeta^{1+4h}$. Since $4m+2=2E$,
\[
z_{m-h}=-\zeta^{1+4m-4h}
=-\zeta^{-(1+4h)}=z_h^{-1}.
\]
None of these numbers is $1$. Hence
\[
2\sum_{h=0}^m g(z_h)
=\sum_{h=0}^m\bigl(g(z_h)+g(z_{m-h})\bigr)=-(m+1),
\]
and consequently $\mathcal L(U_\ell)=0$.
If $m$ is even, the fixed index $h=m/2$ has $z_h=-1$ and
$2g(-1)=-1$, so it causes no exception.

All factors of \eqref{l72ld:unit} are analytic and nonzero at $t=0$.
Each $P_{i,\ell}(0)=1$; the nonzero numerator and denominator
residues in each deleted block are the same, so $D_\ell(\zeta)=1$.
The two leading factors also equal $1$ there. Thus $U_\ell(0)=1$,
and the equality $\mathcal L(U_\ell)=U_\ell'(0)/U_\ell(0)=0$
proves
\[
U_\ell'(0)=0,\qquad U_\ell(t)=1+O(t^2).
\]

	The function $c_\ell(e^t)$ is regular at $t=0$, since
	\[
	\lim_{t\to0}\frac{(e^{2t};e^{4t})_\ell}{(e^{4t};e^{4t})_\ell}
	=\prod_{v=0}^{\ell-1}\frac{4v+2}{4v+4}.
	\]
	Also $$T_0=[n^j]_{q^2}(-q)^{\frac{1-n^j}{2}}\frac{(-q^3;q^4)_m}{(-q^5;q^4)_m}=O(t).$$ Therefore
	\[
	c_{\ell n^j}(q)T_\ell-c_\ell(e^t)T_0=O(t^3).
	\]
	Using \eqref{l72new:sumapprox} both for $\ell$ and for $0$ gives
	\begin{equation}\label{l72new:block}
		\sum_{s=0}^m c_{\ell n^j+s}(q)
		\equiv c_\ell(q^{n^j})\sum_{s=0}^m c_{s}(q)\pmod{\Phi_{n^j}(q)^3}.
	\end{equation}
	By \eqref{l72new:tail}, the upper limit may equally be replaced by
	$n^j-1$. This proves the required third-order block transfer.
	
By Lemma \ref{lem:parametric-q-analogue-01}, the finite products satisfy
	the exact rational identity
	\begin{equation}\label{l72new:ratio}
		\sum_{k=0}^{(n^j-1)/d}
		c_k(q)\equiv
		C_j(q)
		\sum_{k=0}^{(n^{j-1}-1)/d}
		c_k(q^n)\pmod{\Phi_{n^j}(q)^3}.
	\end{equation}

	Set $W=\sum_{\ell=0}^{\frac{n^{r-j}-1}{d}}c_\ell(q^{n^j})$.
	For $d=1$ the high-level sum has $n^{r-j}-1$ complete blocks. For $d=2$,
	the relation $(n^r-1)/2=\frac{n^{r-j}-1}{2}n^j+\frac{n^{j}-1}{2}$ leaves $\frac{n^{r-j}-1}{2}$ complete blocks and one
	initial half-block. Equation \eqref{l72new:block} therefore gives
	\[
	\sum_{k=0}^{(n^r-1)/d}c_k(q)\equiv \sum_{k=0}^{(n^j-1)/d} c_{k}(q)W\pmod{\Phi_{n^j}(q)^3}.
	\]
	When $j>1$, the same argument with block length $n^{j-1}$ and variable
	$q^n$ gives
	\[
	\sum_{k=0}^{(n^{r-1}-1)/d}c_k(q^n)
	\equiv \sum_{k=0}^{(n^{j-1}-1)/d}c_{k}(q^n)W\pmod{\Phi_{n^j}(q)^3}.
	\]
	When $j=1$, the last equality holds exactly because $n^{j-1}=1$ and
	$q^n=q^{n^j}$. Finally $W$ is regular at the primitive $n^j$th roots.
	Subtracting $C_j$ times the last congruence from the preceding one
	reduces \eqref{eq:parametric-q-analogue-n^r} to
	$$W(\sum_{k=0}^{(n^j-1)/d} c_{k}(q)-C_j\sum_{k=0}^{(n^{j-1}-1)/d}c_{k}(q^n))\equiv0\pmod{\Phi_{n^j}(q)^3},$$ which is
	\eqref{l72new:ratio}.
\end{proof}
The following key lemma serves as a bridge in the proof of our theorem.
\begin{lemma}\label{thm:plus-product-stability}
	Let $n>1$ be an odd integer, and let $r\geq j\geq1$ be integers. Then
	\begin{align}
		&\frac{(-q^3;q^4)_{(n^r-1)/2}
			(-q^{5n};q^{4n})_{(n^{r-1}-1)/2}}
		{(-q^5;q^4)_{(n^r-1)/2}
			(-q^{3n};q^{4n})_{(n^{r-1}-1)/2}}
		\nonumber\\
		&\quad\equiv
		\frac{(-q^3;q^4)_{(n^j-1)/2}
			(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}}
		{(-q^5;q^4)_{(n^j-1)/2}
			(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}}
		\pmod{\Phi_{n^j}(q)^2}.
		\label{eq:plus-main}
	\end{align}
\end{lemma}

\begin{proof}
	For every odd positive integer $N$, put
	\[
	P_N(q)=\frac{(-q^3;q^4)_{(N-1)/2}}
	{(-q^5;q^4)_{(N-1)/2}},\qquad P_1(q)=1,
	\]
	Thus it suffices to prove
	$\dfrac{P_{n^r}(q)}{P_{n^{r-1}}(q^n)}\equiv \dfrac{P_{n^j}(q)}{P_{n^{j-1}}(q^n)}\pmod{\Phi_{n^j}(q)^2}$.
	
	We first establish the auxiliary congruence
	\begin{equation}\label{eq:auxiliary}
		\frac{P_{n^r}(q)}{P_{n^j}(q)}
		\equiv q^{-n^j(n^{r-j}-1)/2}\pmod{\Phi_{n^j}(q)^2}
	\end{equation}
	for all odd positive integers $n$, including $n=1$.
	If $\zeta$ is a primitive $n^j$-th root of unity, then
	$1+\zeta^a\ne0$ for every integer $a$: otherwise,
	$\zeta^a=-1$ would give $1=\zeta^{an^j}=(-1)^{n^j}=-1$.
	Consequently, all factors of the form $1+q^a$ occurring below are
	units in the localization at $\Phi_{n^j}(q)$, as is $q$.
	
	Since
	\begin{equation}\label{eq:pair-identity}
		(1+q^{mn^j-v})(1+q^{mn^j+v})
		=q^{mn^j}(1+q^{-v})(1+q^v)+(1-q^{mn^j})^2,
	\end{equation}
	holds for every positive integer $m$ and every integer $v$, we obtain
	\begin{equation}\label{eq:pair-congruence}
		(1+q^{mn^j-v})(1+q^{mn^j+v})
		\equiv q^{mn^j}(1+q^{-v})(1+q^v)
		\pmod{\Phi_{n^j}(q)^2}.
	\end{equation}
	In particular, for positive integers $a,b$,
	\begin{equation}\label{eq:pair-ratio}
		\frac{(1+q^{an^j-v})(1+q^{an^j+v})}
		{(1+q^{bn^j-v})(1+q^{bn^j+v})}
		\equiv q^{(a-b)n^j}\pmod{\Phi_{n^j}(q)^2}.
	\end{equation}

	Writing each additional index as $k=\frac{n^j-1}{2}+bn^j+s$, where
	$0\leq b<\frac{n^{r-j}-1}{2}$ and $0\leq s<n^j$, gives
	\begin{equation}\label{eq:block-decomposition}
		\frac{P_{n^r}(q)}{P_{n^j}(q)}=\prod_{b=0}^{\frac{n^{r-j}-1}{2}-1}\prod_{s=0}^{n^j-1}
		\frac{1+q^{(2+4b)n^j+1+4s}}
		{1+q^{(2+4b)n^j+3+4s}}.
	\end{equation}
	We claim that each block satisfies
	\begin{equation}\label{eq:block-congruence}
		\prod_{s=0}^{n^j-1}
		\frac{1+q^{(2+4b)n^j+1+4s}}
		{1+q^{(2+4b)n^j+3+4s}}\equiv q^{-n^j}\pmod{\Phi_{n^j}(q)^2}.
	\end{equation}
	
	Fix $b$. We reindex the product in the denominator of \eqref{eq:block-congruence} as follows.
	For $0\leq u\leq (n^j-1)/2$, set
	$s=u+(n^j-1)/2$. Then
	\[
	(2+4b)n^j+3+4s
	=(2+4b)n^j+1+4u+2n^j.
	\]
	For $(n^j+1)/2\leq u\leq n^j-1$, set
	$s=u-(n^j-1)/2-1$. Then
	\[
	(2+4b)n^j+3+4s
	=(2+4b)n^j+1+4u-2n^j.
	\]
	Hence the following factorization is exact:
	\begin{equation}\label{eq:FG-decomposition}
		\prod_{s=0}^{n^j-1}
		\frac{1+q^{(2+4b)n^j+1+4s}}
		{1+q^{(2+4b)n^j+3+4s}}=\prod_{u=0}^{\frac{n^j-1}{2}}\frac{1+q^{(2+4b)n^j+1+4u}}{1+q^{(2+4b)n^j+1+4u+2n^j}}\prod_{u=\frac{n^j+1}{2}}^{n^j-1}\frac{1+q^{(2+4b)n^j+1+4u}}{1+q^{(2+4b)n^j+1+4u-2n^j}}.
	\end{equation}
	
	Set
	$$F_u(q)=\frac{1+q^{(2+4b)n^j+1+4u}}{1+q^{(2+4b)n^j+1+4u+2n^j}},$$
	and $$G_u(q)=\frac{1+q^{(2+4b)n^j+1+4u}}{1+q^{(2+4b)n^j+1+4u-2n^j}}.$$
	The map $u\mapsto \frac{n^j-1}{2}-u$ permutes $\{0,\ldots,(n^j-1)/2\}$ and satisfies
	$1+4u+1+4((n^j-1)/2-u)=2n^j$. Then
	\begin{align}
		F_u(q)F_{\frac{n^j-1}{2}-u}(q)&=\frac{1+q^{(2+4b)n^j+1+4u}}{1+q^{(2+4b)n^j+1+4u+2n^j}}\times \frac{1+q^{(2+4b)n^j+1+4((n^j-1)/2-u)}}{1+q^{(2+4b)n^j+1+4((n^j-1)/2-u)+2n^j}}\notag\\
		&\quad=\frac{(1+q^{(3+4b)n^j-(1+4u-n^j)})(1+q^{(3+4b)n^j+(1+4u-n^j)})}
		{(1+q^{(5+4b)n^j-(1+4u-n^j)})(1+q^{(5+4b)n^j+(1+4u-n^j)})}
		\nonumber\\
		&\quad\equiv q^{-2n^j}\pmod{\Phi_{n^j}(q)^2},
		\label{eq:F-pair}
	\end{align}
	where the last congruence follows from \eqref{eq:pair-ratio}.
	
	Similarly, $u\mapsto \frac{n^j-1}{2}+n^j-u$ permutes $\{\frac{n^j+1}{2},\ldots,n^j-1\}$ and
	satisfies $1+4u+(1+4(\frac{n^j-1}{2}+n^j-u))=6n^j$.
	Then
	\begin{align}
		G_u(q)G_{\frac{n^j-1}{2}+n^j-u}(q)=&\frac{1+q^{(2+4b)n^j+1+4u}}{1+q^{(2+4b)n^j+1+4u-2n^j}}\times \frac{1+q^{(2+4b)n^j+1+4(\frac{n^j-1}{2}+n^j-u)}}{1+q^{(2+4b)n^j+1+4(\frac{n^j-1}{2}+n^j-u)-2n^j}}\notag\\
		&\quad=\frac{(1+q^{(5+4b)n^j-(1+4u-3n^j)})(1+q^{(5+4b)n^j+(1+4u-3n^j)})}
		{(1+q^{(3+4b)n^j-(1+4u-3n^j)})(1+q^{(3+4b)n^j+(1+4u-3n^j)})}
		\nonumber\\
		&\quad\equiv q^{2n^j}\pmod{\Phi_{n^j}(q)^2}.
		\label{eq:G-pair}
	\end{align}
	Since both maps are permutations of their respective index sets,
	\eqref{eq:FG-decomposition}--\eqref{eq:G-pair} imply
	\begin{equation}\label{eq:block-square}
		\begin{aligned}
			\left(\prod_{s=0}^{n^j-1}
			\frac{1+q^{(2+4b)n^j+1+4s}}
			{1+q^{(2+4b)n^j+3+4s}}\right)^2
			&=\prod_{u=0}^{\frac{n^j-1}{2}}\bigl(F_u(q)F_{\frac{n^j-1}{2}-u}(q)\bigr)
			\prod_{u=\frac{n^j+1}{2}}^{n^j-1}\bigl(G_u(q)G_{\frac{n^j-1}{2}+n^j-u}(q)\bigr)\\
			&\equiv q^{-2n^j\frac{n^j+1}{2}}q^{2n^j\frac{n^j-1}{2}}
			=q^{-2n^j}\pmod{\Phi_{n^j}(q)^2}.
		\end{aligned}
	\end{equation}

	To determine the sign in \eqref{eq:block-square}, put
	$$U_b(q)=q^{n^j}\prod_{s=0}^{n^j-1}
	\frac{1+q^{(2+4b)n^j+1+4s}}
	{1+q^{(2+4b)n^j+3+4s}}.$$ Then
	\[
	(U_b(q)-1)(U_b(q)+1)\equiv0\pmod{\Phi_{n^j}(q)^2}.
	\]
	For every primitive $n^j$-th root $\zeta$, the two lists
	$1+4s$ and $3+4s$, with $0\leq s<n^j$, each run through a complete
	residue system modulo $n^j$, since $\gcd(4,n^j)=1$.
	Thus the numerator and denominator of $B_b(\zeta)$ contain the
	same nonzero factors, so $U_b(\zeta)=1$.
	It follows that $U_b(\zeta)=1$ and $U_b(\zeta)+1=2\ne0$.
	Therefore $U_b+1$ is a unit at $\Phi_E$, and cancellation gives
	$U_b\equiv1\pmod{\Phi_{n^j}(q)^2}$, proving \eqref{eq:block-congruence}.

	Multiplying \eqref{eq:block-congruence} over $0\leq b<\frac{n^{r-j}-1}{2}$ gives
	\[
	\frac{P_{n^r}(q)}{P_{n^j}(q)}
	\equiv\prod_{b=0}^{\frac{n^{r-j}-1}{2}-1}q^{-n^j}
	=q^{-\frac{n^{r}-n^j}{2}}\pmod{\Phi_{n^j}(q)^2},
	\]
	which proves \eqref{eq:auxiliary}.

	If $\zeta$ is a primitive $n^j$-th root, then $\zeta^n$ has order
	$n^j/\gcd(n^j,n)=n^{j-1}$. Hence
	\[
	\Phi_{n^j}(q)\mid\Phi_{n^{j-1}}(q^n).
	\]
	Consequently,
	\begin{equation}\label{eq:lower-level}
		\frac{P_{n^{r-1}}(q^n)}{P_{n^{j-1}}(q^n)}
		\equiv q^{-n\frac{n^{r-1}-n^{j-1}}{2}}=q^{-\frac{n^{r}-n^{j}}{2}}\pmod{\Phi_{n^j}(q)^2}.
	\end{equation}
	
	Taking the quotient of these congruences gives
	\begin{equation}\label{eq:final-cancellation}
		\begin{aligned}
			\frac{P_{n^r}(q)}{P_{n^j}(q)}	\frac{P_{n^{j-1}}(q^n)}{P_{n^{r-1}}(q^n)}
			\equiv1\pmod{\Phi_{n^j}(q)^2}.
		\end{aligned}
	\end{equation}
	This completes the proof of
	Lemma~\ref{thm:plus-product-stability}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:intro-B3-q-congruence}]
Set 
$$E_{r,d}(q)=\sum_{k=0}^{(n^r-1)/d}
(-1)^k[4k+1]
\frac{(q^2;q^4)_k^3}{(q^4;q^4)_k^3}\,q^k,$$
and 
\begin{align}\label{eq:parametric-q-analogue-03}
	&X_{r,d}(q)=E_{r,d}(q)-
	\frac{
		[n]_{q^2}
		(-q^3;q^4)_{(n^r-1)/2}
		(-q^{5n};q^{4n})_{(n^{r-1}-1)/2}
	}{
		(-q^5;q^4)_{(n^r-1)/2}
		(-q^{3n};q^{4n})_{(n^{r-1}-1)/2}
	}
	(-q)^{(1-n)/2}E_{r-1,d}(q^n).
\end{align}

The known congruence \eqref{eq:parametric-q-analogue-01} establishes the case
$j=r$ and shows that $X_{r,d}(q)$ is divisible by $\Phi_{n^r}(q)^3$.
It remains to consider $1\leq j<r$.

Fix such a $j$. Theorem \ref{lem:parametric-q-analogue-02} gives
\[
E_{r,d}(q)-
\frac{
	[n]_{q^2}
	(-q^3;q^4)_{(n^j-1)/2}
	(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}
}{
	(-q^5;q^4)_{(n^j-1)/2}
	(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}
}
(-q)^{(1-n)/2}E_{r-1,d}(q^n)
\equiv 0 \pmod{\Phi_{n^j}(q)^3}.
\]
We write
\begin{align}\label{eq:parametric-q-analogue-04}
	X_{r,d}(q)
		={}&\Bigl(
		E_{r,d}(q)
		-\frac{
			[n]_{q^2}
			(-q^3;q^4)_{(n^j-1)/2}
			(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}
		}{
			(-q^5;q^4)_{(n^j-1)/2}
			(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}
		}
		(-q)^{(1-n)/2}E_{r-1,d}(q^n)
		\Bigr)\notag\\
		&\quad+[n]_{q^2}(-q)^{(1-n)/2}\Bigl(\frac{
			(-q^3;q^4)_{(n^j-1)/2}
			(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}
		}{
			(-q^5;q^4)_{(n^j-1)/2}
			(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}
		}\notag\\	&\quad-\frac{
		(-q^3;q^4)_{(n^r-1)/2}
		(-q^{5n};q^{4n})_{(n^{r-1}-1)/2}
		}{
		(-q^5;q^4)_{(n^r-1)/2}
		(-q^{3n};q^{4n})_{(n^{r-1}-1)/2}
		}\Bigr)
		E_{r-1,d}(q^n).
\end{align}
The first term on the right-hand side is therefore divisible by
$\Phi_{n^j}(q)^3$.
To treat the remaining term, we use \eqref{eq:plus-main}, which yields
	\begin{align*}
&[n]_{q^2}\Bigl(\frac{
	(-q^3;q^4)_{(n^j-1)/2}
	(-q^{5n};q^{4n})_{(n^{j-1}-1)/2}
}{
	(-q^5;q^4)_{(n^j-1)/2}
	(-q^{3n};q^{4n})_{(n^{j-1}-1)/2}
}\\&\quad-\frac{
	(-q^3;q^4)_{(n^r-1)/2}
	(-q^{5n};q^{4n})_{(n^{r-1}-1)/2}
}{
	(-q^5;q^4)_{(n^r-1)/2}
	(-q^{3n};q^{4n})_{(n^{r-1}-1)/2}
}\Bigr)
\equiv 0 \pmod{[n]_{q^2}\Phi_{n^j}(q)^2}.
	\end{align*}

When $j=1$, the factor $\Phi_n(q)$ in $[n]_{q^2}$ supplies the additional
cyclotomic factor needed for divisibility by $\Phi_n(q)^3$.
For $j\geq2$, applying Lemma \ref{lem:parametric-q-analogue} with
$n\mapsto n^{r-1}$, and replacing $q$ by $q^n$, gives
\[
E_{r-1,d}(q^n)
\equiv 0 \pmod{[n^{r-1}]_{q^{n}}}.
\]
Together with
\[
[n]_{q^2}[n^{r-1}]_{q^{n}}=\frac{1+q^n}{1+q}[n^r]_{q}
\qquad\text{and}\qquad
\Phi_{n^j}(q)\mid[n^r]_{q},
\]
this shows that the second term in \eqref{eq:parametric-q-analogue-04}
is also divisible by $\Phi_{n^j}(q)^3$.
Consequently,
$$
	X_{r,d}(q)\equiv0\pmod{\Phi_{n^j}(q)^3}
\qquad (1\leq j\leq r), 
$$ and 
$$	X_{r,d}(q)\equiv0\pmod{[n^r]_{q}}.$$

Finally, the cyclotomic factorization
\[
[n^r]_{q}
=\prod_{\substack{m\mid n^r\\m>1}}\Phi_m(q)
\]
contains each factor exactly once. Hence
\[
\operatorname{lcm}\!\left(
[n^r]_{q},\,
\Phi_n(q)^3,\ldots,\Phi_{n^r}(q)^3
\right)
=[n^r]_{q}\prod_{j=1}^r\Phi_{n^j}(q)^2.
\]
Combining the divisibility statements above proves
\eqref{eq:intro-B3-q-congruence}.
\end{proof}

\section{Proof of Theorem \ref{thm:intro-H3-q-congruence}}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}

The first lemma follows from Guo and Zudilin~\cite[Theorem~2.3]{GuoZudilin2020}
by setting $\ell=0$ and retaining the factors $(1-aq^{2n})(a-q^{2n})$
of the modulus.

For $k\ge0$, define
\begin{equation*}
F_k(a,q)=
\frac{1+q^{4k+1}}{1+q}\,
\frac{(aq^2,q^2/a,q^2;q^4)_k}
{(aq^4,q^4/a,q^4;q^4)_k}\,q^k,
\end{equation*}
and
$$	f_k(q)=F_k(1,q)
=\frac{1+q^{4k+1}}{1+q}
\left(\frac{(q^2;q^4)_k}{(q^4;q^4)_k}\right)^3q^k.
$$

\begin{lemma}\label{lemma:intro-H3-q-congruence01}
Let $n>1$ be an integer with $n\equiv1\pmod{4}$.
	Then modulo $(1-aq^{2n})(a-q^{2n})$,
	\begin{align}\label{lemma:intro-H3-q-congruence01-02}
				&\sum_{k=0}^{n-1}
				F_k(a,q)\equiv
				\frac{
					(1-q^{2n})
					(q^{3};q^4)_{(n-1)/2}
				}{
					(1-q^{2})
					(q^{5};q^4)_{(n-1)/2}
				}
				q^{(1-n)/2}
			\end{align}
\end{lemma}

\begin{lemma}\label{lemma:intro-H3-q-congruence02}
Let $n>1$ be an integer with $n\equiv1\pmod{4}$.
Then, for any positive integer $r$,  any integer $j$ with $1\leq j\leq r$,
any $d\in\{1,2\}$,
the following congruence holds modulo
$\Phi_{n^j}(q)^2$:
		\begin{align}\label{theorem-1-6-eq:intro-H3-q-congruence}
		&\sum_{k=0}^{(n^j-1)/d}
		f_k(q)\equiv
		\frac{
			[n]_{q^2}
			(q^3;q^4)_{(n^j-1)/2}
			(q^{5n};q^{4n})_{(n^{j-1}-1)/2}
		}{
			(q^5;q^4)_{(n^j-1)/2}
			(q^{3n};q^{4n})_{(n^{j-1}-1)/2}
		}
		q^{(1-n)/2}
		\sum_{k=0}^{(n^{j-1}-1)/d}
		f_k(q^n).
	\end{align}
	
\end{lemma}

\begin{proof}
	We first give the following parametric
	generalization of \eqref{theorem-1-6-eq:intro-H3-q-congruence}: modulo $(1-aq^{2n^j})(a-q^{2n^j})$,
	\begin{align}\label{theorem-1-6-eq:parametric-q-analogue-02}
		&\sum_{k=0}^{(n^j-1)/d}
		F_k(a,q)
		\equiv
		\frac{
			[n]_{q^2}
			(q^3;q^4)_{(n^j-1)/2}
			(q^{5n};q^{4n})_{(n^{j-1}-1)/2}
		}{
			(q^5;q^4)_{(n^j-1)/2}
			(q^{3n};q^{4n})_{(n^{j-1}-1)/2}
		}
		q^{(1-n)/2}
		\times
		\sum_{k=0}^{(n^{j-1}-1)/d}
		F_k(a,q^n).
	\end{align}
	For $a=q^{2n^j}$ or $a=q^{-2n^j}$, using \eqref{lemma:intro-H3-q-congruence01-02} in the case $n\mapsto n^j$, we find that the left-hand side of \eqref{theorem-1-6-eq:parametric-q-analogue-02} equals 
	\begin{align}
			\frac{
				[n^j]_{q^2}
				(q^{3};q^4)_{(n^j-1)/2}
			}{
				(q^{5};q^4)_{(n^j-1)/2}
			}
			q^{(1-n^j)/2},
	\end{align}
	where we have used the fact that
	$(q^{2-2n^j};q^4)_k=0$ for $k\geq(n^j+1)/2$. Similarly, we find that the right-hand side of \eqref{theorem-1-6-eq:parametric-q-analogue-02} is
	\begin{align*}
	&\frac{
		[n]_{q^2}
		(q^3;q^4)_{(n^j-1)/2}
		(q^{5n};q^{4n})_{(n^{j-1}-1)/2}
	}{
		(q^5;q^4)_{(n^j-1)/2}
		(q^{3n};q^{4n})_{(n^{j-1}-1)/2}
	}
	q^{(1-n)/2}\times \frac{
		[n^{j-1}]_{q^{2n}}
		(q^{3n};q^{4n})_{(n^{j-1}-1)/2}
	}{
		(q^{5n};q^{4n})_{(n^{j-1}-1)/2}
	}
	q^{(n-n^j)/2}\\
	&\quad=\frac{
		[n^j]_{q^2}
		(q^{3};q^4)_{(n^j-1)/2}
	}{
		(q^{5};q^4)_{(n^j-1)/2}
	}
	q^{(1-n^j)/2}.
	\end{align*}
Letting $a\to1$ in \eqref{theorem-1-6-eq:parametric-q-analogue-02}, we obtain the desired congruence modulo $\Phi_{n^j}(q)^2$.

\end{proof}

For $\ell\ge0$, define
$$
c_\ell=\frac{(1/2)_\ell}{\ell!}
=\prod_{v=0}^{\ell-1}\frac{2v+1}{2v+2},
\qquad c_0=1.
$$

\begin{lemma}\label{lem:block}
Let $n>1$ be an integer with $n\equiv 1\pmod{4}$.
For any positive integer $r$, any integer $j$ with $1\leq j\leq r$,
any $d\in\{1,2\}$, and any integer $\ell\geq 0$,
	\begin{equation}\label{eq:block-half}
		\sum_{s=0}^{(n^j-1)/d}f_{\ell n^j+s}(q)
		\equiv c_\ell^3\sum_{s=0}^{(n^j-1)/d}f_s(q)
		\pmod{\Phi_{n^j}(q)^2}.
	\end{equation}
\end{lemma}

\begin{proof}
	Fix a primitive $n^j$-th root of unity $\zeta$, and write
	$q=\zeta e^t$. All vanishing factors in the finite products
	are cancelled before evaluating at $t=0$. Set
	$$
	U_k(q)=\prod_{i=1}^k\frac{1-q^{4i-2}}{1-q^{4i}},
	$$
		In each block of $n^j$ consecutive factors in $U_{\ell n^j}$,
	there is exactly one numerator factor and one denominator
	factor whose exponents are divisible by $n^j$. In the block
	numbered $v=0,\ldots,\ell-1$, their quotient tends to
	$$
	\frac{4v+2}{4v+4}=\frac{2v+1}{2v+2}.
	$$
	After these two factors are removed, the remaining numerator
	and denominator exponents each run through all nonzero residue
	classes modulo $n^j$, since $\gcd(4,n^j)=1$. Their products
	cancel. Hence
	$$
	U_{\ell E}(\zeta)=c_\ell.
	$$
	For $0\le s\le (n^j-1)/2$, the next $s$ factors do not vanish at
	$\zeta$, and adding $4\ell E$ to their exponents does not
	change their values. Thus
	\[
	U_{\ell E+s}(\zeta)=c_\ell U_s(\zeta),
	\qquad
	f_{\ell E+s}(\zeta)=c_\ell^3f_s(\zeta).
	\]
	This proves equality of the constant terms in
	\eqref{eq:block-half}.

	For a function $V$ analytic and nonzero at $\zeta$, set
	\[
	\lambda(V)=
	\left.\frac{d}{dt}V(\zeta e^t)\right|_{t=0}\frac1{V(\zeta)}.
	\]
	Then
	\[
	\lambda(VW)=\lambda(V)+\lambda(W),\qquad
	\lambda(V/W)=\lambda(V)-\lambda(W).
	\]
	For $n^j\nmid u$, put
	$$
	\alpha_u=\frac{\zeta^u}{1-\zeta^u},
	\qquad
	\beta_u=\frac{\zeta^u}{1+\zeta^u}.
$$
	Direct differentiation gives
	\begin{equation}\label{eq:lambda-basic}
		\lambda(q^u)=u,\qquad
		\lambda(1-q^u)=-u\alpha_u,\qquad
		\lambda(1+q^u)=u\beta_u.
	\end{equation}
	For a quotient of cancelled vanishing factors, we use
	\[
	\frac{1-e^{uEt}}{1-e^{vEt}}
	=\frac uv\left(1+\frac{(u-v)n^j}{2}t+O(t^2)\right),
	\]
	whose logarithmic derivative is $\frac{(u-v)n^j}{2}$.
	
	For $0\le s\le (n^j-1)/2$, define
	$$
	H_s=\sum_{i=1}^s(\alpha_{4i}-\alpha_{4i-2}),
	\qquad b_s=\beta_{4s+1},\qquad H_0=0.
	$$
	
	We claim
	\begin{equation}\label{eq:lambda-complete}
		\lambda(U_{\ell n^j})=-\ell n^j(1+2H_h).
	\end{equation}
	For $\ell=1$, the quotient of the two vanishing factors
	in $U_{n^j}$ is $(1-q^{2n^j})/(1-q^{4n^j})$, contributing
	$-n^j$. For the remaining numerator exponents $4i-2$,
	use the two ranges
	$$
	1\le i\le (n^j-1)/2,\qquad (n^j-1)/2+2\le i\le n^j,
	$$
	together with
	$$
	4i-2=4(i+(n^j-1)/2)-2n^j\quad(1\le i\le (n^j-1)/2)),
	$$
	and
	$$
	4i-2=4(i-(n^j-1)/2-1)+2n^j\quad((n^j-1)/2+2\le i\le n^j).
$$
	Pairing with the denominator exponents and applying
	\eqref{eq:lambda-basic}, we get
	\[
	\lambda(U_{n^j})
	=-n^j+2n^j\sum_{u=(n^j+1)/2}^{n^j-1}\alpha_{4u}
	-2n^j\sum_{u=1}^{(n^j-1)/2}\alpha_{4u}.
	\]
	Since
	\[
	H_h=\sum_{u=1}^{(n^j-1)/2}\alpha_{4u}
	-\sum_{u=(n^j+1)/2}^{n^j-1}\alpha_{4u},
	\]
	this is $-n^j(1+2H_{(n^j-1)/2})$.
	
	For each later block, the nonzero exponents are shifted by
	a multiple of $4n^j$. The extra contribution is a multiple
	of the difference between the sums of $\alpha_u$ over two
	complete sets of nonzero residue classes modulo $n^j$, and
	therefore vanishes. The quotient of the vanishing factors in
	the $v$-th block contributes
	$$
	\frac{(4v+2)-(4v+4)}2n^j=-n^j.
	$$
	Thus every block contributes the same logarithmic derivative,
	proving \eqref{eq:lambda-complete}.

	For $0\le s\le (n^j-1)/2$, let
	$$
	V_{\ell,s}(q)=\frac{f_{\ell E+s}(q)}{c_\ell^3f_s(q)}.
	$$
Applying	\eqref{eq:lambda-basic} to the factors in $f_k$, and using
	\eqref{eq:lambda-complete}, yields
	\[
	\lambda(V_{\ell,s})=\ell n^j\Lambda_s,
	\qquad
	\Lambda_s=-2-6H_{(n^j-1)/2}+4b_s+12H_s.
	\]
	Consequently,
	\begin{equation}\label{eq:first-order}
		f_{\ell E+s}(\zeta e^t)
		=c_\ell^3 f_s(\zeta e^t)
		\left(1+\ell n^j\Lambda_s t+O(t^2)\right).
	\end{equation}

	The identities
	\[
	\alpha_{-u}=-1-\alpha_u,\qquad
	\beta_{-u}=1-\beta_u
	\]
	and the congruence
	$4((n^j-1)/2-s)+1\equiv-(4s+1)\pmod n^j$ imply
	$
	b_{(n^j-1)/2-s}=1-b_s.
	$
	Changing the summation index in $H_h-H_{h-s}$ gives
	$
	H_{(n^j-1)/2-s}=H_{(n^j-1)/2}-H_s.
	$
	It follows that
	\begin{equation}\label{eq:Lambda-antisym}
		\Lambda_{(n^j-1)/2-s}=-\Lambda_s.
	\end{equation}

	We claim that
	\begin{equation}\label{eq:f-reflection}
		f_{(n^j-1)/2-s}(\zeta)=f_s(\zeta).
	\end{equation}
	Reversing the order of the factors in $U_{(n^j-1)/2}(\zeta)$, and using
	$1-\zeta^u=-\zeta^u(1-\zeta^{-u})$, gives
	$
	U_h(\zeta)=(-1)^{\frac{n^j-1}{2}}\zeta^{\frac{(n^j-1)^2}{2}}.
	$
	The same reversal for the last $s$ factors yields
	$$
	U_{\frac{n^j-1}{2}-s}(\zeta)=U_{\frac{n^j-1}{2}}(\zeta)\zeta^{2s}U_s(\zeta).
	$$
	Also,
	$$
	1+\zeta^{4(\frac{n^j-1}{2}-s)+1}
	=\zeta^{-(4s+1)}(1+\zeta^{4s+1}).
	$$
	Substitution in the definition of $f_k$ gives
	$$
	\frac{f_{h-s}(\zeta)}{f_s(\zeta)}
	=(-1)^h\zeta^{6h^2+h-1}.
	$$
	Now
	$$
	6h^2+h-1=(3h-1)(2h+1)=(3h-1)n^j,
$$
	so the power of $\zeta$ is $1$. Since $n^j\equiv1\pmod4$,
	$h$ is even. Thus $(-1)^{\frac{n^j-1}{2}}=1$, proving
	\eqref{eq:f-reflection}.

	By \eqref{eq:Lambda-antisym} and \eqref{eq:f-reflection},
	$$
	f_s(\zeta)\Lambda_s+
	f_{h-s}(\zeta)\Lambda_{h-s}=0.
	$$
	If $s=h/2$, antisymmetry gives $\Lambda_s=0$.
	Therefore
	$$
	\sum_{s=0}^{\frac{n^j-1}{2}} f_s(\zeta)\Lambda_s=0.
	$$
	Summing \eqref{eq:first-order} over $s=0,\ldots,\frac{n^j-1}{2}$ gives
	$$
	\sum_{s=0}^{\frac{n^j-1}{2}} f_{\ell n^j+s}(\zeta e^t)
	-c_\ell^3\sum_{s=0}^{\frac{n^j-1}{2}} f_s(\zeta e^t)=O(t^2).
$$
	This holds at every primitive $n^j$-th root. All summands in
	the half-block are regular there, so the difference has a zero
	of order at least two at every primitive $n^j$-th root.
	It is therefore divisible by $\Phi_{n^j}(q)^2$, proving the $d=2$ case of 
	\eqref{eq:block-half}.
	
	Finally, since $(q^2;q^4)_s^3\equiv 0\pmod{\Phi_{n^j}(q)^2}$ for $\frac{n^j-1}{2}<s<n^j$, we obtain the $d=1$ case of \eqref{eq:block-half}.
\end{proof}

\begin{lemma}\label{lem:long-short}
	Under the same assumptions as in Lemma \ref{lem:block}, we have
	\begin{equation}\label{eq:long-short}
		\sum_{k=0}^{(n^{r}-1)/d}f_k(q)
		\equiv \sum_{\ell=0}^{(n^{r-j}-1)/d}c_\ell^3\sum_{s=0}^{(n^{j}-1)/d}f_s(q)
		\pmod{\Phi_{n^j}(q)^2},
	\end{equation}
and
\begin{equation}\label{eq:next-level}
	\sum_{k=0}^{(n^{r-1}-1)/d}f_k(q^n)
	\equiv \sum_{\ell=0}^{(n^{r-j}-1)/d}c_\ell^3\sum_{s=0}^{(n^{j-1}-1)/d}f_s(q^n)
	\pmod{\Phi_{n^j}(q)^2}.
\end{equation}
\end{lemma}

\begin{proof}
	For $d=1$, the interval $0\le k\le n^r-1$ consists of
	$n^{r-j}$ complete blocks. Applying \eqref{eq:block-half} to
	each block gives
	\[
	\sum_{k=0}^{n^r-1}f_k(q)
	\equiv
	\left(\sum_{\ell=0}^{n^{r-j}-1}c_\ell^3\right)
	\sum_{s=0}^{n^j-1}f_s(q)
	\pmod{\Phi_{n^j}(q)^2}.
	\]
It follows that
$$
\sum_{s=0}^{n^j-1}f_s(q)
\equiv \sum_{s=0}^{\frac{n^j-1}{2}}f_s(q)
\pmod{\Phi_E(q)^2}.
$$
This establishes the desired congruence for $d=1$.
	
	For $d=2$, since $n^{r-j}$ is odd,
	$$
	\frac{n^r-1}{2}=\frac{n^{r-j}-1}{2}n^j+\frac{n^j-1}{2}.
	$$
Thus, the sum consists of $\frac{n^{r-j}-1}{2}$ complete blocks
followed by one final half-block. Applying \eqref{eq:block-half}
to the latter establishes \eqref{eq:long-short}.

\rm{Case I: $j\geq 2$.} Apply \eqref{eq:long-short} with $n^{j-1}$ in place of $n^j$
and $q^n$ in place of $q$.
Moreover, since $\Phi_{n^{j-1}}(q^n)=\Phi_{n^j}(q)$, 
we obtain the $j\geq 2$ case of  \eqref{eq:next-level}.

\rm{Case II: $j=1$.} The finite products give
$$
U_k(q^{-1})=q^{2k}U_k(q),
\qquad
\frac{1+q^{-(4k+1)}}{1+q^{-1}}
=q^{-4k}\frac{1+q^{4k+1}}{1+q}.
$$
Combining these identities with the factor $q^{-k}$
and the cube of $U_k(q^{-1})$ yields
$$
f_k(q^{-1})=f_k(q).
$$
The function $f_k$ is regular at $q=1$, and
$$
f_k(1)
=\left(\prod_{i=1}^k\frac{4i-2}{4i}\right)^3
=c_k^3.
$$
Differentiating $f_k(q^{-1})=f_k(q)$ at $q=1$ gives
$f_k'(1)=0$. Hence
$$
f_k(q)=c_k^3+O((q-1)^2).
$$
If $\zeta$ is a primitive $n$-th root, then $q^n-1$
has a simple zero at $q=\zeta$. Therefore
$$
f_k(q^n)\equiv c_k^3\pmod{\Phi_n(q)^2}.
$$
Summing the preceding congruence over $0\le k\le(n^{r-1}-1)/d$ gives
\[
 \sum_{k=0}^{(n^{r-1}-1)/d}f_k(q^n)
 \equiv\sum_{k=0}^{(n^{r-1}-1)/d}c_k^3
 \pmod{\Phi_n(q)^2}.
\]
For $j=1$, the inner sum on the right-hand side of
\eqref{eq:next-level} reduces to $f_0(q^n)=1$, and the outer sum
ends at $(n^{r-1}-1)/d$. This proves \eqref{eq:next-level} for $j=1$.

\end{proof}

\begin{lemma}\label{lemma:intro-H3-q-congruence02-03}
	Under the same assumptions as in Lemma \ref{lem:block}, we have, modulo
	$\Phi_{n^j}(q)^2$,
	\begin{align}\label{theorem-1-6-eq:intro-H3-q-congruence-second}
		&\sum_{k=0}^{(n^r-1)/d}
		f_k(q)\equiv
		\frac{
			[n]_{q^2}
			(q^3;q^4)_{(n^j-1)/2}
			(q^{5n};q^{4n})_{(n^{j-1}-1)/2}
		}{
			(q^5;q^4)_{(n^j-1)/2}
			(q^{3n};q^{4n})_{(n^{j-1}-1)/2}
		}
		q^{(1-n)/2}
		\sum_{k=0}^{(n^{r-1}-1)/d}
		f_k(q^n).
	\end{align}
	
\end{lemma}
\begin{proof}

Set
\[
C_j(q)=\frac{
	[n]_{q^2}
	(q^3;q^4)_{(n^j-1)/2}
	(q^{5n};q^{4n})_{(n^{j-1}-1)/2}
}{
	(q^5;q^4)_{(n^j-1)/2}
	(q^{3n};q^{4n})_{(n^{j-1}-1)/2}
}
q^{(1-n)/2}.
\]

Use the exact decomposition
\begin{align}
	&\sum_{k=0}^{(n^r-1)/d}
	f_k(q)-C_j(q)\sum_{k=0}^{(n^{r-1}-1)/d}
	f_k(q^n)\nonumber\\
	&=\Bigl(\sum_{k=0}^{(n^r-1)/d}
	f_k(q)-\sum_{\ell=0}^{(n^{r-j}-1)/d}c_\ell^3\sum_{s=0}^{(n^{j}-1)/d}f_s(q)\Bigr)\label{eq:decomp}\\
	&\quad+\sum_{\ell=0}^{(n^{r-j}-1)/d}c_\ell^3\Bigl(\sum_{s=0}^{(n^{j}-1)/d}f_s(q)-C_j(q)\sum_{s=0}^{(n^{j-1}-1)/d}f_s(q^n)\Bigr)\nonumber\\
	&\quad+C_j(q)\Bigl(\sum_{\ell=0}^{(n^{r-j}-1)/d}c_\ell^3\sum_{s=0}^{(n^{j-1}-1)/d}f_s(q^n)-	\sum_{k=0}^{(n^{r-1}-1)/d}f_k(q^n)\Bigr).\nonumber
\end{align}
The first term is divisible by $\Phi_{n^j}(q)^2$ by
\eqref{eq:long-short}. The second term is divisible by
$\Phi_{n^j}(q)^2$ by Lemma \ref{lemma:intro-H3-q-congruence02}. For the third term,
use \eqref{eq:next-level}, which is divisible by $\Phi_{n^j}(q)^2$.
Thus every term on the right-hand side of \eqref{eq:decomp}
is divisible by $\Phi_{n^j}(q)^2$.

Since the number $\sum_{\ell=0}^{(n^{r-j}-1)/d}c_\ell^3$ is a rational constant, and $C_j(q)$
is a unit along $\Phi_{n^j}(q)$, 
we obtain \eqref{theorem-1-6-eq:intro-H3-q-congruence-second}.

\end{proof}

\begin{lemma}\label{thm:plus-product-stability-03}
	Let $n>1$ be an odd integer with $n\equiv 1\pmod{4}$ and let $r\geq j\geq1$ be integers. Then
	\begin{align}
		&[n]_{q^2}\frac{(q^3;q^4)_{(n^r-1)/2}
			(q^{5n};q^{4n})_{(n^{r-1}-1)/2}}
		{(q^5;q^4)_{(n^r-1)/2}
			(q^{3n};q^{4n})_{(n^{r-1}-1)/2}}
		\nonumber\\
		&\qquad\equiv
		[n]_{q^2}\frac{(q^3;q^4)_{(n^j-1)/2}
			(q^{5n};q^{4n})_{(n^{j-1}-1)/2}}
		{(q^5;q^4)_{(n^j-1)/2}
			(q^{3n};q^{4n})_{(n^{j-1}-1)/2}}
		\pmod{\Phi_{n^j}(q)^2}.
		\label{eq:plus-main-02}
	\end{align}
\end{lemma}
\begin{proof}
	For an odd positive integer $N$, set
	\[
	P_N(q)=\frac{(q^3;q^4)_{(N-1)/2}}
	{(q^5;q^4)_{(N-1)/2}},\qquad P_1(q)=1.
	\]
	It then suffices to show that
	\[
	[n]_{q^2}\frac{P_{n^r}(q)}{P_{n^{r-1}}(q^n)}\equiv[n]_{q^2}\frac{P_{n^j}(q)}{P_{n^{j-1}}(q^n)}\pmod{\Phi_{n^j}(q)^2}.
	\]
	The case $r=j$ is immediate. 
	
	For each positive odd integer $u$, define
	\[
	\chi(u)=(-1)^{(u+1)/2}
	=\begin{cases}
		-1,&u\equiv1\pmod4,\\
		1,&u\equiv3\pmod4.
	\end{cases}
	\]
	Then for any integer $s\geq 1$, we have
	\begin{equation}\label{eq:P-odd-product}
		P_{n^t}(q)=(1-q)
		\prod_{\substack{1\leq u\leq 2n^t-1\\u\ \mathrm{odd}}}
		(1-q^u)^{\chi(u)}.
	\end{equation}

	Because $n\equiv1\pmod4$, multiplication by $n$ preserves the residue
	class of an odd integer modulo $4$. Therefore
	\begin{equation}\label{eq:chi-multiple}
		\chi(nw)=\chi(w)\qquad(w\text{ odd}).
	\end{equation}
	The odd multiples of $n$ in $1\leq u\leq2n^t-1$ are exactly
	\[
	u=nw,\qquad 1\leq w\leq2n^{t-1}-1,\quad w\text{ odd}.
	\]
	Using \eqref{eq:P-odd-product}  gives
	\[
	\frac{P_{n^t}(q)}{P_{n^{t-1}}(q^n)}=\frac{1-q}{1-q^n}
	\frac{\displaystyle
		\prod_{\substack{1\leq u\leq2n^t-1\\u\ \mathrm{odd}}}
		(1-q^u)^{\chi(u)}}
	{\displaystyle
		\prod_{\substack{1\leq w\leq2n^{t-1}-1\\w\ \mathrm{odd}}}
		(1-q^{nw})^{\chi(w)}}.
	\]
	By \eqref{eq:chi-multiple}, the lower product cancels exactly those
	factors in the upper product whose indices are divisible by $n$.
	Consequently, if
	\begin{equation}\label{eq:J-T}
		J_t=\{u:1\leq u\leq2n^t-1,\ u\text{ odd},\ n\nmid u\},
	\end{equation}
	then 
	\begin{equation}\label{eq:cancellation}
		[n]_{q^2}\frac{P_{n^t}(q)}{P_{n^{t-1}}(q^n)}=\dfrac{(1+q^n)\prod_{u\in J_t}(1-q^u)^{\chi(u)}}{1+q}.
	\end{equation}
	
	Let $\zeta$ be a primitive $n^j$-th root of unity. If $u\in J_t$, then
	$n\nmid u$. Since $n\mid n^j$, this implies $n^j\nmid u$, and therefore
	\[
	1-\zeta^u\neq0.
	\]
	Thus every factor in $\prod_{u\in J_t}(1-q^u)^{\chi(u)}$ is a unit at $\Phi_{n^j}(q)$, regardless of whether
	it occurs in the numerator or the denominator.
	
	Also,  since $1+\zeta\neq0$, then $[n]_{q^2}\dfrac{P_{n^r}(q)}{P_{n^{r-1}}(q^n)}$ and $[n]_{q^2}\dfrac{P_{n^j}(q)}{P_{n^{j-1}}(q^n)}$ are units
	at $\Phi_{n^j}$. 
	\begin{equation}\label{eq:F-ratio-T}
		\dfrac{P_{n^r}(q)}{P_{n^{r-1}}(q^n)}\times \dfrac{P_{n^{j-1}}(q^n)}{P_{n^{j}}(q)}=\frac{\prod_{u\in J_r}(1-q^u)^{\chi(u)}}{\prod_{u\in J_j}(1-q^u)^{\chi(u)}}.
	\end{equation}

	Define
	\begin{equation}\label{eq:I-epsilon}
		I_j=\left\{v:1\leq v\leq\frac{n^j-1}{2},\ n\nmid v\right\},
		\qquad \epsilon_v=(-1)^{v+1}.
	\end{equation}
	Unlike the elements of $J_t$, the elements of $I_j$ may be either odd
	or even. We claim that
	\begin{equation}\label{eq:decomposition}
		J_r=\mathop{\dot\bigcup}_{m=0}^{n^{r-j}-1}
		\{(2m+1)n^j-2v,\ (2m+1)n^j+2v:v\in I_j\}.
	\end{equation}
	The dot above the union means that the sets are disjoint.

	Write $n^j=4h+1$. Then
	\[
	\frac{(2m+1)n^j\pm2v+1}{2}
	=2h(2m+1)+m+1\pm v.
	\]
	The first term is even, and $v$ and $-v$ have the same parity. Hence
	\begin{equation}\label{eq:pair-sign}
		\chi((2m+1)n^j-2v)=\chi((2m+1)n^j+2v)
		=(-1)^{m+v+1}=(-1)^m\epsilon_v.
	\end{equation}
	Consequently,
	\begin{equation}\label{eq:T-pairs}
		\prod_{u\in J_r}(1-q^u)^{\chi(u)}=\prod_{v\in I_j}\prod_{m=0}^{n^{r-j}-1}
		\bigl((1-q^{(2m+1)n^j-2v})(1-q^{(2m+1)n^j+2v})
		\bigr)^{(-1)^m\epsilon_v}.
	\end{equation}
	For $m=0$, the corresponding block consists of the odd integers from
	$1$ to $2E-1$ with multiples of $n$ removed. It is exactly $J_j$, with
	the correct signs from \eqref{eq:pair-sign}. Thus the $m=0$ subproduct
	in \eqref{eq:T-pairs} equals $T_j(q)$.
	Cancelling it in \eqref{eq:F-ratio-T}, we obtain
	\begin{equation}\label{eq:ratio-pairs}
		\frac{\prod_{u\in J_r}(1-q^u)^{\chi(u)}}{\prod_{u\in J_j}(1-q^u)^{\chi(u)}}
		=\prod_{v\in I_j}\prod_{m=1}^{n^{r-j}-1}
		\bigl((1-q^{(2m+1)n^j-2v})(1-q^{(2m+1)n^j+2v})
		\bigr)^{(-1)^m\epsilon_v}.
	\end{equation}
	
	Following a derivation analogous to those of \eqref{eq:pair-identity} and \eqref{eq:pair-congruence}, we obtain
	\begin{equation}\label{eq:pair-congruence-01}
		\begin{aligned}
			&(1-q^{(2m+1)n^j-2v})(1-q^{(2m+1)n^j+2v})\\
			&\qquad\equiv q^{(2m+1)n^j}(1-q^{-2v})(1-q^{2v})\pmod{\Phi_E(q)^2}.
		\end{aligned}
	\end{equation}

	Since $n^{r-j}$ is odd,
	\begin{equation}\label{eq:m-sum}
		\sum_{m=1}^{n^{r-j}-1}(-1)^m=0.
	\end{equation}
	However, the weighted sum does not vanish:
	\begin{equation}\label{eq:weighted-m-sum}
		\begin{aligned}
			\sum_{m=1}^{n^{r-j}-1}(2m+1)(-1)^m
			&=\sum_{h=1}^{\frac{n^{r-j}-1}{2}}\bigl(-(4h-1)+(4h+1)\bigr)\\
			&=n^{r-j}-1.
		\end{aligned}
	\end{equation}
	
	Moreover, we compute $\sum_{v\in I_j}\epsilon_v$.
	The identity
	\[
	\frac{n^j-1}{2}
	=n\frac{n^{j-1}-1}{2}+\frac{n-1}{2},
	\qquad 0\leq\frac{n-1}{2}<n,
	\]
	shows that the multiples of $n$ between $1$ and $(n^j-1)/2$ are
	exactly $nw$ with $1\leq w\leq(n^{j-1}-1)/2$. Therefore
	\begin{equation}\label{eq:v-sum}
		\begin{aligned}
			\sum_{v\in I_j}\epsilon_v
			&=\sum_{v=1}^{(n^j-1)/2}(-1)^{v+1}
			-\sum_{w=1}^{(n^{j-1}-1)/2}(-1)^{nw+1}\\
			&=\sum_{v=1}^{(n^j-1)/2}(-1)^{v+1}
			-\sum_{w=1}^{(n^{j-1}-1)/2}(-1)^{w+1}\\
			&=0.
		\end{aligned}
	\end{equation}
	For the second equality, use the fact that $n$ is odd. For the final
	equality, observe that both upper bounds are even because
	$n^j\equiv n^{j-1}\equiv1\pmod4$. 
	
	Substituting \eqref{eq:pair-congruence-01} into \eqref{eq:ratio-pairs},
	we obtain, modulo $\Phi_{n^j}(q)^2$,
	\begin{equation}\label{eq:collect}
		\begin{aligned}
			\frac{\prod_{u\in J_r}(1-q^u)^{\chi(u)}}{\prod_{u\in J_j}(1-q^u)^{\chi(u)}}
			&\equiv\prod_{v\in I_j}\prod_{m=1}^{n^{r-j}-1}
			\bigl(q^{(2m+1)n^j}(1-q^{-2v})(1-q^{2v})\bigr)^{(-1)^m\epsilon_v}\\
			&=q^{\displaystyle n^j
				\left(\sum_{m=1}^{n^{r-j}-1}(2m+1)(-1)^m\right)
				\left(\sum_{v\in I_j}\epsilon_v\right)}\\
&\quad\times\prod_{v\in I_j}\bigl((1-q^{-2v})(1-q^{2v})\bigr)^{\displaystyle
\epsilon_v\sum_{m=1}^{n^{r-j}-1}(-1)^m}\\
			&=q^{0}\prod_{v\in I_j}((1-q^{-2v})(1-q^{2v}))^0=1.
		\end{aligned}
	\end{equation}

	Finally,
	Since
	$	[n]_{q^2}\dfrac{P_{n^j}(q)}{P_{n^{j-1}}(q^n)}$ is regular at $\Phi_{n^j}$, then
	\[
		[n]_{q^2}\frac{P_{n^r}(q)}{P_{n^{r-1}}(q^n)}\equiv	[n]_{q^2}\frac{P_{n^j}(q)}{P_{n^{j-1}}(q^n)}\pmod{\Phi_{n^j}(q)^2}.
	\]
	This completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:intro-H3-q-congruence}]

Using Lemma \ref{lemma:intro-H3-q-congruence02-03} and Lemma \ref{thm:plus-product-stability-03}, we obtain
\begin{align}\label{thm1.6-j-r}
	\sum_{k=0}^{(n^r-1)/d}
	f_k(q)&\equiv
	\frac{
		[n]_{q^2}
		(q^3;q^4)_{(n^r-1)/2}
		(q^{5n};q^{4n})_{(n^{r-1}-1)/2}
	}{
		(q^5;q^4)_{(n^r-1)/2}
		(q^{3n};q^{4n})_{(n^{r-1}-1)/2}
	}
	q^{(1-n)/2}\notag\\
	&\quad\times\sum_{k=0}^{(n^{r-1}-1)/d}
	f_k(q^n)\pmod{\Phi_{n^j}(q)^2}.
\end{align}

Since $j$ was arbitrary, \eqref{thm1.6-j-r} holds for every
$j=1,2,\ldots,r$.  The polynomials
\[
\Phi_n(q),\ \Phi_{n^2}(q),\ \ldots,\ \Phi_{n^r}(q)
\]
are pairwise coprime: they are distinct cyclotomic polynomials.  Hence
their squares are pairwise coprime as well.  Consequently, a rational
function which is congruent to zero modulo each
$\Phi_{n^j}(q)^2$ is congruent to zero modulo their product.  Applying
this observation to \eqref{thm1.6-j-r} proves
\begin{align}\label{thm1.6-j-r-2}
	\sum_{k=0}^{(n^r-1)/d}
	f_k(q)&\equiv
	\frac{
		[n]_{q^2}
		(q^3;q^4)_{(n^r-1)/2}
		(q^{5n};q^{4n})_{(n^{r-1}-1)/2}
	}{
		(q^5;q^4)_{(n^r-1)/2}
		(q^{3n};q^{4n})_{(n^{r-1}-1)/2}
	}
	q^{(1-n)/2}\notag\\
	&\quad\times\sum_{k=0}^{(n^{r-1}-1)/d}
	f_k(q^n)\pmod{\prod_{j=1}^r\Phi_{n^j}(q)^2}.
\end{align}

We have completed the proof of Theorem \ref{thm:intro-H3-q-congruence}.

\end{proof}

\section{concluding remarks}
\setcounter{lemma}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\setcounter{conjecture}{0}
\setcounter{remark}{0}
\setcounter{corollary}{0}

The method presented in this paper can be used to prove many similar results. Below, we provide proofs of some of these results.

Guo~\cite[Conjecture~6.4]{GuoLucas2025} proposed the following congruence.

\begin{theorem}\label{Guo-conjecture-01}
	Let $n>1$ satisfy $n\equiv1\pmod4$, and let $r>s\geq1$ be integers.
	Then
	\begin{align}
		&\frac{(q;q^2)_{(n^r-1)/4}(q^{2n};q^{2n})_{(n^{r-1}-1)/4}}
		{(q^2;q^2)_{(n^r-1)/4}(q^n;q^{2n})_{(n^{r-1}-1)/4}}
		\nonumber\\
		&\qquad\equiv
		\frac{(q;q^2)_{(n^s-1)/4}(q^{2n};q^{2n})_{(n^{s-1}-1)/4}}
		{(q^2;q^2)_{(n^s-1)/4}(q^n;q^{2n})_{(n^{s-1}-1)/4}}
		\pmod{\Phi_{n^s}(q)^2}.
		\label{eq:expanded-main}
	\end{align}
\end{theorem}

\begin{proof}
Put $I_s=\{1\leq u\leq(n^s-1)/2:n\nmid u\}$ and
$\epsilon_u=(-1)^{u+1}$. Cancelling the factors with indices divisible
by $n$ gives 
$$\frac{(q;q^2)_{(n^s-1)/4}(q^{2n};q^{2n})_{(n^{s-1}-1)/4}}
{(q^2;q^2)_{(n^s-1)/4}(q^n;q^{2n})_{(n^{s-1}-1)/4}}
=\prod_{u\in I_s}(1-q^u)^{\epsilon_u}.$$

Moreover, since 
\begin{equation}\label{eq:decomposition-second}
	I_r=I_s\,\dot\cup\,
	\{mn^s-v,mn^s+v:1\leq m\leq (n^{r-s}-1)/2,\ v\in I_s\},
\end{equation}
we have
\begin{align*}
&\frac{(q;q^2)_{(n^r-1)/4}(q^{2n};q^{2n})_{(n^{r-1}-1)/4}}
{(q^2;q^2)_{(n^r-1)/4}(q^n;q^{2n})_{(n^{r-1}-1)/4}}\times \frac{(q^2;q^2)_{(n^s-1)/4}(q^n;q^{2n})_{(n^{s-1}-1)/4}}
{(q;q^2)_{(n^s-1)/4}(q^{2n};q^{2n})_{(n^{s-1}-1)/4}}\\
&\quad=
\prod_{v\in I_s}\prod_{m=1}^{(n^{r-s}-1)/2}
\bigl((1-q^{mn^s-v})(1-q^{mn^s+v})\bigr)^{(-1)^m\epsilon_v}.
\end{align*}
All factors are units modulo $\Phi_{n^s}(q)$, and
\[
(1-q^{mn^s-v})(1-q^{mn^s+v})
\equiv q^{mn^s}(1-q^{-v})(1-q^v)\pmod{\Phi_{n^s}(q)^2},
\]
Since $(n^{r-s}-1)/2$ is even and
$$\sum_{v\in I_s}\epsilon_v=\sum_{v=1}^{(n^s-1)/2}\epsilon_v
-\sum_{w=1}^{(n^{s-1}-1)/2}\epsilon_w=0,\qquad \sum_{m=1}^{(n^{r-s}-1)/2}(-1)^m=0,$$ 
then, modulo $\Phi_{n^s}(q)^2$,
\begin{align}
	&\prod_{v\in I_s}\prod_{m=1}^{(n^{r-s}-1)/2}
	\bigl(q^{mn^s}(1-q^{-v})(1-q^v)\bigr)^{(-1)^m\epsilon_v}\nonumber\\
	&\quad\equiv
	q^{\displaystyle n^s\left(\sum_{m=1}^{(n^{r-s}-1)/2}m(-1)^m\right)
		\left(\sum_{v\in I_s}\epsilon_v\right)}
	\prod_{v\in I_s}\bigl((1-q^{-v})(1-q^v)\bigr)^{\displaystyle\epsilon_v\sum_{m=1}^{(n^{r-s}-1)/2}(-1)^m}
	=1.\label{eq:finish}
\end{align}

 Therefore
 \begin{align*}
 	\frac{(q;q^2)_{(n^r-1)/4}(q^{2n};q^{2n})_{(n^{r-1}-1)/4}}
 	{(q^2;q^2)_{(n^r-1)/4}(q^n;q^{2n})_{(n^{r-1}-1)/4}}\times \frac{(q^2;q^2)_{(n^s-1)/4}(q^n;q^{2n})_{(n^{s-1}-1)/4}}
 	{(q;q^2)_{(n^s-1)/4}(q^{2n};q^{2n})_{(n^{s-1}-1)/4}}\equiv1\pmod{\Phi_{n^s}(q)^2}.
 \end{align*}

This completes the proof of Theorem~\ref{Guo-conjecture-01}.

\end{proof}

\end{document}